\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[a4paper,left=2cm,right=2cm,top=1.25cm,bottom=2cm,footskip=1cm]{geometry}
\usepackage{xcolor,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
 bookmarksnumbered=true,
 pdftitle={Spectral multipliers and the wave equation on step-two Carnot groups},
 pdfauthor={Sheng-Chen Mao and Ye Zhang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\cL}{\mathcal L}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\HH}{\mathbb H}

\newcommand{\G}{\mathcal G}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\addctmk}[1]{\phantomsection\addcontentsline{toc}{section}{#1}}
\title{Spectral multipliers and the wave equation\\ on step-two Carnot groups}
\author{Sheng-Chen Mao, Ye Zhang}
\date{}
\begin{document}
\maketitle
\vspace{-1cm}
\bigskip

\noindent{\bfseries Abstract.}
In this work, we study the sharp order of differentiability in the spectral multiplier theorem for sub-Laplacians on step-two Carnot groups. Let $d$ and $m$ denote respectively the topological dimension of the group and the dimension of the second layer. We show that, for $m\leq 4$, the condition $s>d/2$ in terms of the local $L^2$-Sobolev norm is sufficient, with a constant independent of the group and the sub-Laplacian once $d$, $s$ and the cut-off function are fixed. Moreover, the weak type $(1,1)$ estimate fails at $s=d/2$ on every step-two Carnot group. On the other hand, for each $m\geq 5$, we give examples for which the sharp order is strictly larger than $d/2$. In particular, it equals $6$ on the free step-two Carnot group with $4$ generators.

We also investigate the corresponding problem for the wave equation. More precisely, when the first layer is of dimension $4$ and $4\leq m\leq6$, we show that the sharp orders in the spectral multiplier theorem and in the estimate for the spectrally localized half-wave propagator on $L^1$ are both equal to $m$. In particular, for $m=4$ these two orders coincide with $d/2$, which gives a negative answer to a question of Martini and M\"uller. Furthermore, we determine the sharp orders on a class of direct products by establishing precise estimates for the heat kernels at complex time.



\medskip
\tableofcontents
\medskip

\section{Introduction}\label{intro}

Let $G$ be a step-two Carnot group, namely, a connected and simply connected Lie group whose Lie algebra $\mathfrak g$ admits a stratification
\[
 \mathfrak g=V_1\oplus V_2,\qquad [V_1,V_1]=V_2\ne\{0\},
 \qquad [V_1,V_2]=\{0\}.
\]
We shall use $n$ and $m$ to denote the dimensions of $V_1$ and $V_2$, respectively. Recall that the topological dimension $d$ and the homogeneous dimension $Q$ of $G$ are given by
\[
 d=n+m,\qquad Q=n+2m=d+m.
\]
We identify $G$ with $\mathfrak g$ via the exponential mapping and fix a Haar measure $dg$, i.e., the lift of a Lebesgue measure on $\mathfrak g$ via the exponential mapping. In these coordinates the group law and the dilations are given respectively by
\[
 (x,z)(x',z')=\left(x+x',z+z'+\frac12[x,x']\right),
 \qquad \delta_r(x,z)=(rx,r^2z),\quad r>0.
\]
Given a scalar product on $V_1$, we choose an orthonormal basis and denote by $X_1,\ldots,X_n$ the associated left-invariant vector fields. We consider the nonnegative sub-Laplacian
\[
 \cL=-\sum_{j=1}^n X_j^2.
\]
Here and in the sequel we use the same notation for its self-adjoint realization on $L^2(G)$. We denote by $|g|$ the Carnot--Carath\'eodory distance from the identity $o$ to $g\in G$ associated with $X_1,\ldots,X_n$.

Let $F$ be a bounded Borel function on $\R$. By the spectral theorem, $F(\cL)$ is bounded on $L^2(G)$. A natural problem is to find a sharp condition on $F$ which ensures that $F(\cL)$ is of weak type $(1,1)$ and bounded on $L^p(G)$ for every $1<p<\infty$. More precisely, we fix a non-trivial function $\eta\in C_c^\infty((0,+\infty))$ and set
\begin{equation}\label{localsob}
 \mathcal S_s(F):=\sup_{a>0}\|\eta F(a\,\cdot)\|_{H^s(\R)},\qquad s\geq 0,
\end{equation}
where $H^s(\R)$ denotes the usual $L^2$-Sobolev space of order $s$. Different choices of $\eta$ give rise to equivalent quantities. Indeed, it suffices to cover the support of one cut-off function by finitely many dilates of an interval on which the other one does not vanish.

By a celebrated result of Christ \cite{Christ}, and independently of Mauceri and Meda \cite{MauceriMeda}, for $s>Q/2$ we have
\begin{equation}\label{weakmain}
 \|F(\cL)\|_{L^1(G)\to L^{1,\infty}(G)}\leq C\,\mathcal S_s(F).
\end{equation}
As a consequence, $F(\cL)$ is bounded on $L^p(G)$ for all $1<p<\infty$ whenever the right-hand side of \eqref{weakmain} is finite. Notice that in the Euclidean case, the sharp order of differentiability in the corresponding result for the Laplacian on $\R^d$ is $d/2$.

It turns out that one can replace $Q$ by $d$ in the above condition in a number of interesting cases. We refer to M\"uller and Stein \cite{MS} and Hebisch \cite{Hebisch} for the first results in this direction on the Heisenberg group and related groups, and to Martini \cite{Martini} for Heisenberg--Reiter groups. In particular, the dimension of the second layer can be arbitrarily large in the latter case. On the other hand, without any further assumption on the Lie bracket, Martini and M\"uller \cite{MM2} established \eqref{weakmain} for $s>d/2$ provided that $m\leq 2$ or $d\leq 7$. See also Niedorf \cite{Niedorf} for estimates depending on $p$ on certain classes of step-two Carnot groups.

Following \cite{MM}, we put
\[
 \varsigma(\cL):=\inf\big\{s\geq0:\ \mbox{\eqref{weakmain}}
       \text{ holds for all bounded Borel functions }F\big\}.
\]
It follows from \cite{MM} that
\begin{equation}\label{MMbounds}
 \frac d2\leq\varsigma(\cL)<\frac Q2 .
\end{equation}
For the lower bound we refer also to \cite[Theorem~1.1]{MMNG}.

In view of the above results, it is natural to ask whether $\varsigma(\cL)=d/2$ on every step-two Carnot group. One of the main purposes of this work is to give a negative answer to this question. To explain the role played by $m$, let us consider the free step-two Carnot group $N_{4,2}$ with $4$ generators, as well as its quotients by connected central subgroups of dimension $1$ and $2$. We have, for any choice of the scalar product on the first layer,
\[
\begin{array}{c|ccc}
 m&4&5&6\\ \hline
 d/2&4&9/2&5\\
 \varsigma(\cL)&4&5&6
\end{array}
\]
(cf. Theorem~\ref{wavefour} below). In particular, when we pass from $m=4$ to $m=5$, the lower bound in \eqref{MMbounds} becomes strict. We shall see that $4$ is the largest integer $m_0$ such that $\varsigma(\cL)=d/2$ on all step-two Carnot groups with $m\leq m_0$, whatever the dimension of the first layer is. Moreover, in this case we can choose the constant in \eqref{weakmain}, for $s>d/2$, depending only on $d$, $s$ and $\eta$.

Another purpose of this work is to study the regularity of the solution to the Cauchy problem
\begin{equation}\label{cauchy}
 \partial_t^2 u+\cL u=0,\qquad u(0,\cdot)=f,\qquad \partial_t u(0,\cdot)=g .
\end{equation}
Recall that on $\R^d$ the sharp order for the spectrally localized half-wave propagator on $L^1$ is $(d-1)/2$. In the introduction of \cite{Wave}, Martini and M\"uller raised the question whether the same conclusion holds at least when the sharp order in the corresponding multiplier estimate is $d/2$. They gave an affirmative answer on M\'etivier groups. It is worthwhile to point out that already on the above quotients with $m=4$, the sharp orders in both problems are equal to $4$, whereas $(d-1)/2=7/2$. We refer to Subsection~\ref{waveintro} for the precise formulations of these two problems.

\subsection{Notation}

Throughout this work $G$ denotes a step-two Carnot group. We allow Euclidean spaces as direct factors, endowed with the nonnegative Laplacian. In particular, when we write $G_0\times H$, the additional factor $H$ may be a step-two Carnot group, a Euclidean space or the trivial group. We always endow the first layer of a direct product with the orthogonal sum of the given scalar products. Accordingly, $\cL_{G_0\times H}=\cL_{G_0}+\cL_H$, where we omit the identity operators on the other factors.

By the sharp order in an estimate we mean the infimum of the admissible orders. The validity of the estimate at the infimum will be discussed separately.

We write $K_F$ for the convolution kernel of $F(\cL)$, i.e.,
\[
 F(\cL)f(g)=f*K_F(g)=\int_G f(g_*)\,K_F(g_*^{-1}g)\,dg_*
\]
whenever the integral makes sense. For $1\leq p\leq\infty$, $p'$ denotes the conjugate exponent of $p$, and we put
\[
 \Delta_p:=\left|\frac1p-\frac12\right|,\qquad
 \|f\|_{1,\infty}:=\sup_{\lambda>0}\lambda\,|\{g\in G:|f(g)|>\lambda\}|.
\]
The notation $\|\cdot\|_{p\to q}$ has the usual meaning. We use $C$ and $c$ to denote positive constants which may vary from one line to another. Given two nonnegative functions $A$ and $B$, we write $A\lesssim B$ (resp. $A\gtrsim B$) if $A\leq CB$ (resp. $A\geq cB$), and $A\sim B$ if both inequalities hold. When necessary, we indicate the dependence of the implicit constants by subscripts.

\section{Description of the setting and statements of results}\label{results}

\subsection{The sharp order in the spectral multiplier theorem}

Our first result reads as follows.
\begin{theorem}\label{main}
Let $G$ be a step-two Carnot group. Then the following assertions hold.
\begin{enumerate}
 \item[(i)] If $m\leq 4$, we have $\varsigma(\cL)=d/2$. More precisely, for every $s>d/2$,
 \[
  \|F(\cL)\|_{L^1(G)\to L^{1,\infty}(G)}
   \leq C(d,s,\eta)\,\mathcal S_s(F).
 \]
 The above estimate fails at $s=d/2$ for each such group and each sub-Laplacian.
 \item[(ii)] For any integer $m\geq5$, there exists a step-two Carnot group with $\dim V_2=m$ such that $\varsigma(\cL)=d/2+1/2$. Moreover, for any integer $m\geq6$, there exists one with $\varsigma(\cL)=d/2+1$. In both cases we can require that the center of $\mathfrak g$ coincide with $V_2$.
\end{enumerate}
\end{theorem}

\begin{remark}
Notice that in general $V_2$ is contained in the center of $\mathfrak g$ and the inclusion may be strict. The dimension occurring in Theorem~\ref{main} is that of $V_2$. Also, by the example of Heisenberg--Reiter groups mentioned above, the assumption $m\geq5$ alone does not imply that $\varsigma(\cL)>d/2$.
\end{remark}

We first give the explicit examples in Theorem~\ref{main}~(ii). Let $\HH$ be the algebra of quaternions endowed with the usual Euclidean structure. Fix a $(j-3)$-dimensional subspace of $\operatorname{Im}\HH$ which we identify with $\R^{j-3}$, $j=4,5,6$. We denote by $\G_j$ the step-two Carnot group with $V_1=\HH$ and $V_2^*=\operatorname{Im}\HH\oplus\R^{j-3}$ whose Lie bracket is determined by
\begin{equation}\label{quat}
 \langle(u,v),[X,X']\rangle=\langle uX+Xv,X'\rangle,
 \quad X,X'\in\HH,\quad (u,v)\in V_2^* .
\end{equation}
In particular, $\G_6=N_{4,2}$, and $\G_5$ (resp. $\G_4$) is a quotient of $\G_6$ by a connected central subgroup of dimension $1$ (resp. $2$). Let $\mathbf H$ denote the Heisenberg group of dimension $3$. The following table gives the examples we shall use.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Group & Range & $d$ & $\varsigma(\cL)$\\
\midrule
$\G_5\times\mathbf H^{\,m-5}$ & $m\ge5$ & $3m-6$ & $(3m-5)/2$\\
$\G_6\times\mathbf H^{\,m-6}$ & $m\ge6$ & $3m-8$ & $(3m-6)/2$\\
\bottomrule
\end{tabular}
\end{center}

To establish the above equalities, we shall prove two more general results. The first one is concerned with the lower bound.

\begin{theorem}\label{lower}
Let $k\ge1$, $j_i\in\{5,6\}$, $k_6=\#\{i:j_i=6\}$, and set
\[
 G=\G_{j_1}\times\cdots\times\G_{j_k}\times H .
\]
Here $H$ is an arbitrary step-two Carnot group with layers of dimensions $a$ and $b$, or $\R^a$ with $b=0$, where we allow $a=0$ in the latter case. Put
\[
 L=k+b,\qquad \gamma=\frac d2+\frac{1+k_6}{2}.
\]
There exist a fixed Schwartz function $f$ on $G$ and multipliers $F_R\in C_c^\infty((1/2,2))$ for $R$ sufficiently large such that
\begin{align}
 \|F_R^{(l)}\|_\infty&\lesssim_l R^l\quad(l\in\mathbb N_0),\qquad
 \mathcal S_s(F_R)\lesssim_s R^s,\label{symb}\\
 \|F_R(\cL)f\|_{1,\infty}&\gtrsim R^\gamma/\log R,\label{weaklow}\\
 \|F_R(\cL)f\|_p&\gtrsim R^{\gamma-(2\gamma+L)/p'}\quad (1\le p\le2).\label{stronglow}
\end{align}
In particular $\varsigma(\cL)\ge\gamma$.
\end{theorem}

In particular, for $m=6k+\ell$, $k\geq1$ and $0\leq\ell<6$, by taking $G=\G_6^k\times\mathbf H^\ell$ we obtain
\[
 \varsigma(\cL)-\frac d2\geq\frac{k+1}{2}.
\]
Thus the difference on the left-hand side can be arbitrarily large. We shall see below that equality holds for these groups.

\subsection{A uniform weighted estimate for the convolution kernel}
We now suppose that $G=G_1\times\cdots\times G_N$ is a direct product of step-two Carnot groups and Euclidean spaces with the product metric. Denote by $m_i$ the dimension of the second layer of $G_i$, with the convention that $m_i=0$ if $G_i$ is Euclidean. We set
\begin{equation}\label{order}
 s_{\rm prod}:=\frac d2+\frac12\sum_{i=1}^N(m_i-4)_+,\qquad x_+:=\max\{x,0\}.
\end{equation}
In particular, we are allowed to take $N=1$, in which case $s_{\rm prod}=\max\{d/2,Q/2-2\}$.

\begin{theorem}\label{thm}
Let $s>s_{\rm prod}$ and let $I$ be a compact subinterval of $(0,+\infty)$. Then there exists $\alpha>0$ such that
\begin{equation}\label{weighted}
 \int_G(1+|g|)^\alpha |K_F(g)|\,dg
 \le C_{d,s,I}\|F\|_{H^s(\R)},\qquad \supp F\subset I .
\end{equation}
Consequently, \eqref{weakmain} holds with $C=C(d,s,\eta)$, and the corresponding $L^p$ estimate holds with $C=C(d,s,\eta,p)$ for any $1<p<\infty$. In particular, the constants are independent of the Lie brackets and of the scalar products on the first layers.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{main}]
For $m\leq4$, by taking $N=1$ in Theorem~\ref{thm} and using \eqref{MMbounds}, we get $\varsigma(\cL)=d/2$. The assertion at the critical order follows from Theorem~\ref{weakcrit} below.

As for (ii), we apply Theorem~\ref{lower} with $k=1$ to the two examples in the table above. On applying Theorem~\ref{thm} to the same groups, with each copy of $\mathbf H$ considered as a separate factor, we get $s_{\rm prod}=\gamma$, which implies the desired equalities. Finally, for $u\neq0$ the left multiplication by $u$ on $\HH$ is invertible. It follows from \eqref{quat} that no nonzero element of the first layer of $\G_j$ belongs to the center, and the same is true for $\mathbf H$. This finishes the proof.
\end{proof}

\begin{remark}
For each admissible pair $(n,m)$ with $m\leq6$, the infimum of the orders for which \eqref{weakmain} holds uniformly is $d/2+(m-4)_+/2$. Indeed, it remains only to observe that $n\geq4$ for $m=5,6$, and to consider $\G_m\times\R^{n-4}$. For $m>6$, we do not know whether the above upper bound with $N=1$ is sharp for each pair $(n,m)$.
\end{remark}

\subsection{On the wave equation}\label{waveintro}

Let us recall the two indices introduced in \cite[(1.3)--(1.4)]{Wave}. We denote by $\varsigma_{\rm mult}=\varsigma_{\rm mult}(\cL)$ the infimum of all $s\geq0$ such that
\begin{equation}\label{mmdef}
 \sup_{a>0}\|F(a\cL)\|_{1\to1}\lesssim_{s,I}
 \|(1-\partial_\lambda^2)^{s/2}F\|_\infty,\qquad
 \supp F\subset I\Subset(0,\infty),
\end{equation}
for any compact interval $I$ as above. Here the norm on the right-hand side is the $L^\infty_s$-Bessel potential norm. Similarly, we denote by $\varsigma_{\rm w}=\varsigma_{\rm w}(\cL)$ the infimum of all $s\geq0$ such that for any $\theta\in C_c^\infty((0,+\infty))$ and $t\in\R$,
\begin{equation}\label{wavedef}
 \|\theta(\cL)e^{it\sqrt{\cL}}\|_{1\to1}\le C_{\theta,s}(1+|t|)^s .
\end{equation}
Indeed, for $t\neq0$ and $\lambda>0$, the change of variables given by the group dilations shows that
\[
 \big\|e^{it\sqrt{\cL}}\chi(|t|\sqrt{\cL}/\lambda)\big\|_{1\to1}
 =\big\|e^{i\,{\rm sgn}(t)\lambda\sqrt{\cL}}\theta(\cL)\big\|_{1\to1},
 \qquad \theta(u)=\chi(\sqrt u).
\]
Thus \eqref{wavedef} is equivalent to the estimate in \cite[(1.3)]{Wave}. We point out that the two multiplier estimates \eqref{weakmain} and \eqref{mmdef} are formulated with different norms, both on the operator and on the multiplier.

In view of the inequalities $\varsigma_{\rm w}\leq\varsigma_{\rm mult}\leq\varsigma_{\rm w}+1/2$, Martini and M\"uller suggested in \cite{Wave} that one might have
\begin{equation}\label{question}
 \varsigma_{\rm mult}=d/2 \qquad\Longrightarrow\qquad
 \varsigma_{\rm w}=(d-1)/2 .
\end{equation}
Our next result shows that \eqref{question} fails already in dimension $8$.

\begin{theorem}\label{wavefour}
Let $G$ be a step-two Carnot group with $n=4$ and $4\leq m\leq6$. Then, for any scalar product on the first layer, we have
\begin{equation}\label{sharpm}
 \varsigma(\cL)=\varsigma_{\rm mult}(\cL)=\varsigma_{\rm w}(\cL)=m .
\end{equation}
Moreover, let $t_0\neq0$ and $1\leq p\leq\infty$. For each of the following two estimates on Schwartz functions,
\begin{align}
 \|\cos(t_0\sqrt{\cL})f\|_p
   &\lesssim \|(I+\cL)^{s/2}f\|_p,\label{cosC}\\
 \|\cL^{-1/2}\sin(t_0\sqrt{\cL})g\|_p
   &\lesssim \|(I+\cL)^{(s-1)/2}g\|_p,\label{sinC}
\end{align}
a necessary condition is
\[
 s\geq\max\{(m+3)\Delta_p,(2m+1)\Delta_p-1/2\},
\]
and a sufficient condition is $s>2m\Delta_p$, with the implicit constant depending only on $t_0$, $m$, $p$ and $s$. For $p=1$ or $\infty$, each of \eqref{cosC} and \eqref{sinC} holds if and only if $s>m$.

In the case where $m=4$, the infimum of the admissible $s$ in either estimate, uniformly w.r.t.\ the group and the sub-Laplacian, is $8\Delta_p$. For each fixed group with $m=4$ the infimum is also $8\Delta_p$ whenever the Pfaffian of the Lie bracket is a product of two linearly independent real linear forms.
\end{theorem}

\begin{remark}
\leavevmode
\begin{enumerate}
 \item[(i)] Taking $m=4$ in \eqref{sharpm}, we get $\varsigma_{\rm mult}=4=d/2$ and $\varsigma_{\rm w}=4>7/2$. Recall that a step-two Carnot group is said to be a M\'etivier group if, for any $\mu\in V_2^*\setminus\{0\}$, the skew-symmetric mapping $J_\mu$ defined by
 \[
 \langle J_\mu x,x'\rangle=\mu([x,x']),\qquad x,x'\in V_1,
 \]
 is invertible. When $n=4$, the quadratic form $J\mapsto\operatorname{Pf}J$ on $\mathfrak{so}(4)$ has signature $(3,3)$. Thus its restriction to any subspace of dimension at least $4$ has a non-trivial zero. In particular, none of the groups in Theorem~\ref{wavefour} is a M\'etivier group.
 \item[(ii)] The left-hand sides of \eqref{cosC} and \eqref{sinC} are precisely the $L^p$ norms of the solutions of \eqref{cauchy} at time $t_0$ with $g=0$ and $f=0$, respectively. The failure at $s=m$ for $p=1,\infty$ will be established in Proposition~\ref{waveend}. The validity of \eqref{wavedef} at $s=\varsigma_{\rm w}$ is a different problem.
\end{enumerate}
\end{remark}

\subsection{Spectral multipliers and the wave equation on direct products}

In order to study \eqref{wavedef} on direct products, we need a counterpart of Theorem~\ref{lower} with the oscillatory factor in the multiplier prescribed in advance. We have the following result.

\begin{theorem}\label{alllower}
Let $G=\G_{j_1}\times\cdots\times\G_{j_k}\times H$, where $k\geq1$, $j_i\in\{4,5,6\}$ and $H$ is as in Theorem~\ref{lower}. Set
\[
 \Gamma=\sum_i j_i+\frac{\dim H}{2}-\frac{k-1}{2}.
\]
Then there exist $\psi\in C_c^\infty((1/2,2))$ and $a_0>0$ such that, for $F_R(\lambda)=\psi(\lambda)\exp(i a_0 R\sqrt{\lambda})$ and $R$ sufficiently large, we have
\begin{align}
 \|F_R(\cL)\|_{1\to1,\infty}&\gtrsim R^\Gamma,\label{genweak}\\
 \|F_R(\cL)\|_{p\to p}&\gtrsim_p R^{\Gamma-(2\Gamma+k)/p'}
 \qquad(1\le p\le2).\label{genstrong}
\end{align}
In particular, $\varsigma(\cL),\varsigma_{\rm w}(\cL)\geq\Gamma$.
\end{theorem}

Notice that if all $j_i\geq5$, then $\Gamma=\gamma$ in Theorem~\ref{lower}. In \eqref{genweak} the factor $1/\log R$ in \eqref{weaklow} disappears. However, the function $f$ in Theorem~\ref{lower} is independent of $R$, while the functions used in the proof of Theorem~\ref{alllower} may depend on $R$.

Combining Theorem~\ref{thm} with the extension of Theorem~\ref{alllower} in Proposition~\ref{dataproduct} below, we obtain the following corollary.

\begin{corollary}\label{exactwave}
Let $G_j$ be any step-two Carnot group with layers of dimensions $4$ and $j$ respectively, $j=4,5,6$. Suppose that $H$ is a direct product of step-two Carnot groups whose second layers are of dimension at most $4$, possibly with a Euclidean factor. Here $H$ may also be Euclidean or trivial. Then
\[
 \varsigma_{\rm w}(\cL_{G_j\times H})
 =\varsigma_{\rm mult}(\cL_{G_j\times H})
 =\varsigma(\cL_{G_j\times H})=j+\frac{\dim H}{2}.
\]
In particular, for $j=4$, taking $H=\R^{d-8}$ we obtain a counterexample to \eqref{question} in every dimension $d\geq8$.
\end{corollary}

Indeed, applying \eqref{weighted} to $F(\lambda)=\theta(\lambda)e^{it\sqrt{\lambda}}$, we obtain \eqref{wavedef} for $s>j+\dim H/2$. As for \eqref{mmdef}, we refer to Section~\ref{finalsec} for the comparison of the two Sobolev norms.

It is natural to ask what happens if we replace one of the factors of $H$ by another copy of $N_{4,2}$. For this purpose, we shall establish the following result.

\begin{theorem}\label{powerfront}
Let $H$ be as in Corollary~\ref{exactwave}, $k\geq1$ be an integer and $G=\G_6^k\times H$. Then
\[
 \varsigma(\cL_G)=\varsigma_{\rm mult}(\cL_G)=\varsigma_{\rm w}(\cL_G)
 =\frac{11k+1+\dim H}{2}=\frac d2+\frac{k+1}{2}.
\]
\end{theorem}

Notice that for $k>1$ we have
\[
 \varsigma(\cL_{\G_6^k})=6k-\frac{k-1}{2}<k\,\varsigma(\cL_{\G_6}).
\]
The situation is somewhat more complicated in the presence of $\G_5$. More precisely, for the groups endowed with the scalar products in \eqref{quat}, we denote by $\sigma(a,b)$ the common value of the above three indices on $\G_5^a\times\G_6^b$. By Theorems~\ref{powerfront} and \ref{mixedsharp}, for nonnegative integers $a,b$ with $a+b>0$, we have
\begin{equation}\label{mixedfront}
 \sigma(a,b)=\frac{19a}{4}+
 \begin{cases}
 1/4,& b=0,\\
 (11b+1)/2,& b\ge1 .
 \end{cases}
\end{equation}
The corresponding value on $\G_5^a\times\G_6^b\times H$ with $H$ as in Corollary~\ref{exactwave} is $\sigma(a,b)+\dim H/2$. For example, Theorems~\ref{alllower} and \ref{thm} give $19/2\leq\varsigma(\cL_{\G_5^2})\leq10$, whereas \eqref{mixedfront} gives the precise value $39/4$.

We end this subsection by pointing out that, in Corollary~\ref{exactwave} and \eqref{mixedfront}, both \eqref{weakmain} and \eqref{mmdef} fail at the corresponding critical order, also in the presence of the additional factor $H$. See Theorem~\ref{weakcrit} below.

\subsection{Idea of the proof}\label{idea}

Let us start with the simplest example for which $\varsigma(\cL)>d/2$, namely $\G_5$. By taking the partial Fourier transform w.r.t.\ the second variable, the two frequencies of the harmonic oscillator associated to \eqref{quat} are given by
\[
 r=|u|+|v|,\qquad |b|=\big||u|-|v|\big|.
\]
In particular, one of them vanishes on the cone $|u|=|v|$. In order to see how this affects the lower bound, we choose $r$ close to $1$ and $b=|u|-|v|$ of order $R^{-1}$, where $R$ tends to $+\infty$. In the first plane we take the ground state of the harmonic oscillator. In the second one, it follows from Mehler's formula that we have to consider points at distance comparable to $R$ from the origin. In other words, the two components of the horizontal variable have quite different orders of magnitude.

A difficulty arises here. The above restriction on $b$ depends on $R$, while in Theorem~\ref{lower} we want to take a fixed function $f$. For this reason, we introduce an auxiliary function $T_R$ and make the restriction on its partial Fourier transform, cf.\ \eqref{test}. More precisely, we shall show that
\[
 |\langle F_R(\cL)f,T_R\rangle|\gtrsim R^{-1},
 \qquad \|T_R\|_\infty\lesssim R^{-6}.
\]
Consequently $\|F_R(\cL)f\|_1\gtrsim R^5$, and, using also the $L^2$ estimate for $T_R$, we obtain \eqref{stronglow} and \eqref{weaklow}. We point out that the second estimate above involves the integration w.r.t.\ the two angular variables on $S^2$ and $S^1$. In the case of $\G_6$, the second sphere is also $S^2$, which accounts for an additional factor $R^{-1}$ in the estimate of the uniform norm. The details can be found in Section~\ref{counter}.

To explain the upper bound, let us return to an arbitrary step-two Carnot group. We would like to differentiate the kernel of the harmonic oscillator w.r.t.\ the central frequency $\mu$. However, the multiplicities of the eigenvalues of $-J_\mu^2$ may vary, and even a positive eigenvalue may tend to $0$. Furthermore, in order to get the uniformity in Theorem~\ref{thm}, we have to allow the Lie bracket to vary as well. In Sections~\ref{normal}--\ref{evolsec} we shall first decompose the sphere in $V_2^*$ and then choose, on each of the resulting pieces, suitable directions of differentiation. One of the main points is that we can estimate the sum of the corresponding determinants by means of the area formula. Combining this with the estimate for the moments in a two-dimensional subspace of $V_1$, we obtain in \eqref{capcost} the factor
\[
 \delta^{(4-m)/2},
\]
where $\delta$ is the angular scale. This explains the occurrence of the number $4$ in Theorem~\ref{main}. The proof of Theorem~\ref{thm} is completed in Section~\ref{sum}.

As for the wave equation, we explain in Section~\ref{anylower} how to choose the phase in the preceding argument in order to obtain precisely the half-wave propagator. For a general group with $4$ generators the two angular variables need no longer vary independently. In Section~\ref{waveclass} we shall see that, in addition to the stationary phase condition, one has to make use of the restriction on the first component of the horizontal variable mentioned above.

Finally, let us say a few words about direct products. If $h_\zeta$ denotes the heat kernel at complex time $\zeta$, $\Re\zeta>0$, then
\[
 h_\zeta^{G_1\times G_2}(g_1,g_2)=h_\zeta^{G_1}(g_1)\,h_\zeta^{G_2}(g_2).
\]
Thus, for $F\in C_c^\infty((0,+\infty))$ and $B(\lambda)=e^\lambda F(\lambda)$, we have
\[
 K_F(g_1,g_2)=\frac1{2\pi}\int_{\R}\widehat B(t)\,
 h_{1-it}^{G_1}(g_1)\,h_{1-it}^{G_2}(g_2)\,dt .
\]
Notice that there is only one integration w.r.t.\ $t$, whatever the number of factors is. This leads us to study the precise behaviour of the $L^1$ norm of $h_{1-it}$ as $|t|\to+\infty$. In Sections~\ref{heatpower} and \ref{mixedsection} we obtain, with $R=2+|t|$,
\[
 \|h_{1-it}^{\G_5}\|_1\sim R^{19/4},\qquad
 \|h_{1-it}^{\G_6}\|_1\sim R^{11/2}\log R .
\]
In particular, in the case of $\G_5$ it is necessary to consider also the region where $r$ is of order $R^{-1/2}$ and $|b|$ of order $R^{-1}$. We refer to Section~\ref{mixedsection} for the role played by this region in the proof of \eqref{mixedfront}. The last two sections are devoted to the critical orders and some further consequences of our results.

\section{Proof of Theorem~\ref{lower}}\label{counter}
We begin with some elementary observations which will be used repeatedly in the sequel. In this section the group in Theorem~\ref{lower} is fixed, and the implicit constants are allowed to depend on it. Recall that, in exponential coordinates, the group law is given by $(x,z)(y,w)=(x+y,z+w+[x,y]/2)$. Taking the partial Fourier transform w.r.t.\ $z$ with phase $-iz\cdot\mu$, and setting
$\langle J_\mu x,y\rangle=\mu([x,y])$, we see by a direct computation that the sub-Laplacian takes the form
\begin{equation}\label{mag}
 H_\mu-i\langle J_\mu x,\nabla_x\rangle,\qquad H_\mu=-\Delta_x+|J_\mu x|^2/4.
\end{equation}
Notice that the second term in \eqref{mag} commutes with $H_\mu$. Moreover, it vanishes on the functions invariant under $e^{sJ_\mu}$. This simple fact will allow us to reduce the calculation of the Schr\"odinger propagator on suitably chosen functions to that for the harmonic oscillator.

\subsection{Some properties of the quaternionic groups}
Let us first explain how the exponent $6$ in the estimate of $\|T_R\|_\infty$ on $\G_5$ in Subsection~\ref{idea} arises. Recall that the localization to a neighborhood of thickness $R^{-1}$ of the cone $|u|=|v|$ is made in the partial Fourier transform of $T_R$. In this way we can dispense with an estimate, uniform in $R$, for the $L^1$ operator norm of the corresponding Fourier multiplier.

More precisely, the angular variables associated to $u$ and $v$ belong to $S^2$ and $S^1$, respectively. When the lengths of the corresponding central variables are of order $R^2$, the integrations on the two spheres give the factors $R^{-2}$ and $R^{-1}$, respectively. The integrations in the direction transversal to the cone and w.r.t.\ time give two more factors, namely $R^{-1/2}$ and $R^{-1}$, respectively. Taking into account the factor $R^{-3/2}$ in the Fourier inversion formula, we thus obtain the desired bound $R^{-6}$ for $|T_R|$. We shall give the details for the full product of the groups under consideration.

We denote by $X_i\in\HH$ and $(u_i,v_i)$ the horizontal variable and the dual variable of the second layer of the $i$-th quaternionic factor, respectively. Recall that the endomorphisms in \eqref{quat} are skew-symmetric. Furthermore, if $uX+Xv=0$ for every $X\in\HH$, taking $X=1$ we get $v=-u$. It follows that $u$ commutes with all the quaternions and hence $u=0$, since $u$ is purely imaginary. This shows that the brackets generate the second layer. In particular, by considering the dimensions, we see that $\G_6$ is the free step-two Carnot group with $4$ generators and $\G_5$ is its quotient by a central line.

In the sequel, for $u_i,v_i\ne0$, we set
\[
 r_i=|u_i|+|v_i|,\quad b_i=|u_i|-|v_i|,\quad
 \omega_i=u_i/|u_i|,\quad\theta_i=v_i/|v_i|.
\]
We recall the decomposition in \cite[Proposition~25]{MM2} in terms of quaternions (cf.\ also \cite[Section~7]{MM2} for the localization near the Pfaffian cone). In fact, the left multiplication $L_{\omega_i}$ and the right multiplication $R_{\theta_i}$ commute and their squares are both equal to $-I$. Hence $L_{\omega_i}R_{\theta_i}$ is a symmetric involution. Its trace vanishes, as is easily seen by taking the left multiplication by a unit imaginary quaternion orthogonal to $\omega_i$, which anticommutes with $L_{\omega_i}R_{\theta_i}$. As a consequence,
\[
 P_i=(I-L_{\omega_i}R_{\theta_i})/2,\qquad P_i^\perp=I-P_i
\]
are two orthogonal projections of rank $2$ depending smoothly on the angular variables, and we have
\[
 -J_{u_i,v_i}^2=r_i^2P_i+b_i^2P_i^\perp.
\]
On $P_i\HH$ we shall use the first eigenfunction $g_{r_i}(W)=\exp(-r_i|W|^2/4)$ of the harmonic oscillator, with the corresponding eigenvalue $r_i$. As for the other plane $P_i^\perp\HH$, we recall that the heat kernel of the corresponding oscillator with pole at the origin is given, for $\Re z>0$, by Mehler's formula
\begin{equation}\label{mehler2}
 p_z^{b_i}(W)=\frac{b_i}{4\pi\sinh(b_i z)}
 \exp\big(-b_i\coth(b_i z)|W|^2/4\big)
\end{equation}
Here the value at $b_i=0$ is understood by continuity. Notice that the expression in \eqref{mehler2} is even w.r.t.\ $b_i$, which allows us to use $b_i$ with its sign in what follows.

\subsection{A property of the phase function associated to \texorpdfstring{$H$}{H}}
Let $Y\in\R^a$ and $\nu\in\R^b$ denote the horizontal variable and the dual variable of the second layer of $H$, respectively. We write $A_\nu=iJ^H_\nu$, which is Hermitian. For $y\in\R^a$ and $\xi\in\R^b$ we introduce the function
\[
 D(t,\xi,y)=-\frac14\langle A_\xi\cot(t A_\xi)y,y\rangle .
\]
Here the value of $\lambda\cot(t\lambda)$ at $\lambda=0$ is taken to be $1/t$. We shall only consider $t$ close to $1$ and $\|A_\xi\|$ sufficiently small. In the case where $b=0$ we have $D=-|y|^2/(4t)$, with $D=0$ if $H$ is trivial.

The following lemma is a variant of the nondegeneracy property in \cite[Proposition~6 and Lemma~10]{MM}. For the argument below we refer also to \cite[Lemma~5.2 and Propositions~5.1--5.2]{Li}.
\begin{lemma}\label{regularH}
If $b>0$, there exist arbitrarily small $\xi_*$ and arbitrarily small nonzero real $y_*$ such that $D_{\xi\xi}(1,\xi_*,y_*)$ is positive definite.
\end{lemma}
\begin{proof}
We take $\xi_*$ such that the number of distinct eigenvalues of $A=A_{\xi_*}$ is maximal among all the $A_\xi$ with $\xi\in\R^b$. By homogeneity, we may assume that $\xi_*$ is arbitrarily small and $\|A\|<\pi/4$. We choose $y_*\in\R^a$ such that its projection onto each of the distinct complex eigenspaces of $A$ is nonzero. Such a choice is possible, since we only have to exclude finitely many proper real subspaces, and $|y_*|$ can be taken arbitrarily small as well.

Recall that the expansion
\[
 1-z\cot z=\sum_{\ell=1}^\infty
 \left(\frac{\ell\pi}{\ell\pi-z}+\frac{\ell\pi}{\ell\pi+z}-2\right)
\]
converges locally uniformly in $|z|<\pi$, together with its first two derivatives. By using the corresponding power series, the same calculation applies to the matrices considered here. More precisely, letting $B=A_\zeta$ and $S=(\ell\pi I\pm A)^{-1}$, we find that the contribution of each resolvent to the second directional derivative of $D(1,\cdot,y_*)$ at $\xi_*$ along $\zeta$ is a positive multiple of
$\langle S B S B S y_*,y_*\rangle=\|S^{1/2}B S y_*\|^2$
since $S$ is positive definite. Consequently, if the second directional derivative vanishes, we get $B(\ell\pi I-A)^{-1}y_*=0$ for every $\ell\ge1$. By analyticity w.r.t.\ $(\ell\pi)^{-1}$ at the origin, it follows that $BA^j y_*=0$ for all $j\ge0$.

Now, for each eigenvalue of $A$, the associated spectral projection is a polynomial in $A$. Thus the projection of $y_*$ onto the corresponding eigenspace is a nonzero eigenvector of $A+\tau B$ with the same eigenvalue for every real $\tau$. By the choice of $A$, there can be no other distinct eigenvalues of $A+\tau B$. Moreover, their multiplicities remain unchanged for $|\tau|$ small by continuity. Hence $\operatorname{tr}((A+\tau B)^2)$ is constant in a neighborhood of $0$, which implies $\operatorname{tr}B^2=0$. Recalling that $B$ is Hermitian and that $\zeta\mapsto A_\zeta$ is injective, we obtain successively $B=0$ and $\zeta=0$. This completes the proof of the lemma.
\end{proof}
To see how the above function $D$ occurs, recall that the partial Fourier transform of the heat kernel on $H$ w.r.t.\ the second layer has the expression
\begin{equation}\label{mehlerH}
 q_z^\nu(Y)=(4\pi)^{-a/2}
 \det\nolimits^{1/2}\!\left(\frac{A_\nu}{\sinh(zA_\nu)}\right)
 \exp\left(-\tfrac14Y^T A_\nu\coth(zA_\nu)Y\right).
\end{equation}
Here and in the sequel the square root is obtained by analytic continuation from the positive real axis. Notice also that the scalar functions of the eigenvalues in \eqref{mehlerH} are even. Taking $Y=Ry$, $\nu=\xi/R$ and $z=1-iRt$, we can write the above formula as
\begin{equation}\label{scaledH}
 q_{1-iRt}^{\xi/R}(Ry)=R^{-a/2}e^{iR D(t,\xi,y)}c_R(t,\xi,y).
\end{equation}
We claim that $c_R$ converges, together with its derivatives of any fixed order, to a smooth function which does not vanish on the small compact neighborhoods under consideration. In fact, denoting by $\lambda$ an eigenvalue of $A_\xi$, we have
\[
 \lambda\coth((R^{-1}-it)\lambda)
 =i\lambda\cot(t\lambda)+R^{-1}\lambda^2\csc^2(t\lambda)+O(R^{-2}).
\]
Notice that the singularities at the origin in this expansion are removable. Similarly, $\lambda/\sinh((R^{-1}-it)\lambda)$ is analytic and nonvanishing in a neighborhood of $\lambda=0$, uniformly for $R$ large and $t$ close to $1$. Applying the power series to $A_\xi$ in \eqref{mehlerH} we get the claim, including the case of multiple eigenvalues.

\subsection{Choice of the function \texorpdfstring{$f$}{f} and the multipliers \texorpdfstring{$F_R$}{FR}}
We write $x=(X_1,\ldots,X_k,Y)$, $\mu=((u_i,v_i)_{i=1}^k,\nu)$ and $r=(r_1,\ldots,r_k)$. We take a smooth function $\zeta$ of $(r,b_1,\ldots,b_k,\nu)$ with compact support, equal to $1$ in a neighborhood of
$r_i=1/k$, $b_i=0$, $\nu=0$. The support is chosen so small that $|u_i|,|v_i|$ are bounded from below by a positive constant. We define $f$ by
\begin{equation}\label{input}
 \widehat f(x,\mu)=\zeta\,q_1^\nu(Y)
 \prod_{i=1}^k g_{r_i}(P_i X_i)\,p_1^{b_i}(P_i^\perp X_i).
\end{equation}
It follows from \eqref{mehler2} and \eqref{mehlerH} that the right-hand side of \eqref{input} is smooth even when some $b_i$ vanish. Moreover, all its derivatives are bounded by a Gaussian in $x$ multiplied by a polynomial in $|x|$, uniformly on the support of $\zeta$. Hence $f$ is a Schwartz function, independent of $R$. Recalling the observation following \eqref{mag} and using the fact that the sub-Laplacians on the different factors commute, we obtain
\begin{equation}\label{prop}
 \widehat{e^{iRt\cL} f}
 =\zeta\, e^{iRt\sum_i r_i}q_{1-iRt}^{\nu}(Y)
 \prod_{i=1}^k g_{r_i}(P_i X_i)\,p_{1-iRt}^{b_i}(P_i^\perp X_i).
\end{equation}

We set $s_i=Rb_i$, $\xi=R\nu$, $A_i=|X_i|^2/R^2$, $y=Y/R$ and $C_i=|P_i X_i|^2$. Let $s_0>0$ be sufficiently small and $(\xi_*,y_*)$ be as in Lemma~\ref{regularH}. When $b=0$, we simply take $(\xi_*,y_*)=0$. We put
\begin{gather}
 E=1+\frac{s_0^2}{4\sin^2 s_0}+D_t(1,\xi_*,y_*),
 \qquad \phi(t)=-Et+(t-1)^2/2, \notag\\
 \Phi=t\sum_i r_i+\phi(t)-\frac14\sum_i A_i s_i\cot(ts_i)+D(t,\xi,y).
 \label{phase}
\end{gather}
The reason for the above choice of $E$ and $\phi$ is the following. At the point
\begin{equation}\label{base}
 t=1,\quad r_i=A_i=1/k,\quad s_i=s_0,\quad
 \xi=\xi_*,\quad y=y_*,\quad C_i=0
\end{equation}
we have $\Phi_t=0$ and
\[
 \Phi_{tt}=1-\tfrac12 s_0^3\csc^2(s_0)\cot(s_0)+D_{tt}(1,\xi_*,y_*).
\]
As $s_0\downarrow0$, the sum of the first two terms tends to $1/2$, while the last term is $O(|y_*|^2)$. On the other hand, by Lemma~\ref{regularH} and the expansion $s\cot(ts)=1/t-ts^2/3+O(s^4)$, the Hessian of $\Phi$ w.r.t.\ $w=(s_1,\ldots,s_k,\xi)\in\R^L$ is positive definite at \eqref{base}, and $\Phi_{s_i}>0$ there. Hence, fixing $s_0>0$ sufficiently small and taking $|y_*|$ small enough, we have
\begin{equation}\label{convex}
 \Phi_{tt}\ge c,\qquad \Phi_{s_i}\ge c,\qquad \Phi_{ww}\ge cI
\end{equation}
for some $c>0$ in a fixed product neighborhood of \eqref{base}. We may assume that the neighborhood in the $w$-variable is convex.

We are now in a position to define the required multipliers. Let $0\le\chi\in C_c^\infty$ be supported in the above interval of $t$ and strictly positive near $1$. We set
\begin{equation}\label{mult}
 M_R(\lambda)=R^{1/2}\int\chi(t)e^{iR(t\lambda+\phi(t))}\,dt,
 \qquad F_R=\psi M_R ,
\end{equation}
where $\psi\in C_c^\infty((1/2,2))$ is equal to $1$ in a neighborhood of $-\phi'(\supp\chi)$. Such a choice is possible by the definition of $E$ and the smallness of $\supp\chi$. Since $\phi''(t)=1$, it follows from the van der Corput lemma that $\|\partial_\lambda^l M_R\|_\infty\lesssim_l R^l$ for all $l\ge0$. Taking into account the compact support of $\psi$, we get \eqref{symb} by interpolation. Indeed, only a compact range of dilations needs to be considered in the definition of $\mathcal S_s$. Furthermore, on the support of $1-\psi$ we can integrate by parts repeatedly w.r.t.\ $t$, whence $\|F_R-M_R\|_\infty=O_N(R^{-N})$ for every $N$. In particular, by the spectral theorem,
\[
 U_R=M_R(\cL)f,\qquad H_R=F_R(\cL)f
 \quad\text{satisfy}\quad
 \|U_R-H_R\|_2=O_N(R^{-N}),\qquad\|H_R\|_2\lesssim1 .
\]

\subsection{An auxiliary function and its \texorpdfstring{$L^2$}{L2} norm}
Let $a_R$ be the function obtained by evaluating a fixed smooth cut-off, taking values in $[0,1]$, at $(r,w,A,y,C)$, where $A=(A_i)_{i=1}^k$ and $C=(C_i)_{i=1}^k$. This cut-off is equal to $1$ near the point in \eqref{base} and supported in the neighborhood specified in \eqref{convex}. By \eqref{convex} and the implicit function theorem, shrinking its support if necessary after fixing $\chi$, we may assume that the unique critical point of $\Phi$ w.r.t.\ $t$ in the above interval belongs to a fixed compact subinterval on which $\chi>0$. Notice that $\zeta=1$ on the support of $a_R$ for all sufficiently large $R$. We define the auxiliary function $T_R$ by
\begin{equation}\label{test}
 \widehat T_R=a_R\widehat U_R.
\end{equation}
We point out again that it is in the definition of $T_R$ that we restrict the variables $b_i$ to intervals of length comparable to $R^{-1}$. In particular, in estimating the norm of $f$ there is no need to study the $L^1$ boundedness of such a localization near the cone.

For simplicity, we write $\Omega=((\omega_i,\theta_i))_{i=1}^k$. It follows from \eqref{prop}--\eqref{test} that
\begin{equation}\label{phaseform}
 \widehat T_R=R^{1/2-k-a/2}\int e^{iR\Phi}\,
 \mathfrak a_R(t,r,w,\Omega;x)\,dt .
\end{equation}
We shall need the following observation about $\mathfrak a_R$. Its derivatives of any fixed order w.r.t.\ $t,r,w$ are uniformly bounded. If we differentiate in addition $j$ times w.r.t.\ the angular variables, the resulting derivatives are $O(R^j)$. In fact, in view of \eqref{scaledH}, it suffices to consider the factors in \eqref{prop} corresponding to $\G_{j_i}$. For $b_i=s_i/R$, a direct computation gives
\begin{align*}
 \frac{b_i}{\sinh(b_i(1-iRt))}
 &=R^{-1}\left(\frac{is_i}{\sin(ts_i)}+O(R^{-1})\right),\\
 b_i\coth(b_i(1-iRt))
 &=iR^{-1}s_i\cot(ts_i)+R^{-2}s_i^2\csc^2(ts_i)+O(R^{-3}).
\end{align*}
Both expansions hold together with all their derivatives on the compact sets under consideration. Recalling that $|P_i^\perp X_i|^2=R^2A_i-C_i$, we include the term involving $C_i$ in the amplitude. In this way, for each fixed $x$, the phase function $\Phi$ is independent of $\Omega$. Moreover, the amplitude is a smooth function of $(t,r,w,A,y,C,1/R)$ up to $1/R=0$ on its support. Since $|P_iX_i|$ is bounded there, while the derivatives of $P_iX_i$ of positive order w.r.t.\ the angular variables are $O(R)$, the above assertion follows.

Notice also that, in a smaller box about \eqref{base}, the modulus of the limiting amplitude at the critical point is bounded from below by a positive constant. Indeed, apart from the cut-offs and the nonvanishing scalar factors, it suffices to consider the limit of $c_R$ in \eqref{scaledH} and the function
\[
 \prod_i\exp\!\left(-r_i C_i/4-A_i s_i^2\csc^2(ts_i)/4\right).
\]
Applying the method of stationary phase w.r.t.\ $t$ with uniform remainder in the smaller box, and using the lower bound of $\Phi_{tt}$ on the whole support, we obtain
\[
 |\widehat T_R|\lesssim R^{-k-a/2},
 \qquad |\widehat T_R|\gtrsim R^{-k-a/2}\quad\text{on the smaller box}.
\]
For fixed $\Omega$, the volume in the $x$-variable of either of the above boxes is comparable to $R^{2k+a}$. In fact, for each $i$, the component $P_i X_i$ is bounded and $P_i^\perp X_i$ ranges over an annulus of area comparable to $R^2$, while $Y$ varies in a set of volume comparable to $R^a$. On the other hand, a change of variables gives
\begin{equation}\label{density}
 d\mu=R^{-L}\prod_{i=1}^k\left[\frac12
 \left(\frac{r_i+s_i/R}{2}\right)^2
 \left(\frac{r_i-s_i/R}{2}\right)^{j_i-4}\right]dr\,dw\,d\Omega .
\end{equation}
Each factor in the square brackets is comparable to $1$. Thus, using Plancherel's formula w.r.t.\ the central variables, together with $a_R^2\le a_R$ and the estimate for $\|U_R-H_R\|_2$ above, we get
\begin{equation}\label{pair}
 \|T_R\|_2^2\sim R^{-L},\qquad
 |\langle H_R,T_R\rangle|
 \ge \|T_R\|_2^2-O_N(R^{-N})\gtrsim R^{-L}.
\end{equation}

\subsection{Two auxiliary lemmas}
In order to invert the partial Fourier transform in \eqref{phaseform} and estimate $T_R$, we shall use two elementary facts concerning oscillatory integrals. For the sake of completeness we give the details, paying particular attention to the dependence on the parameters. In both lemmas the implicit constants depend only on finitely many of the indicated derivative bounds and the prescribed lower bounds.
\begin{lemma}\label{sphere}
Let $\Lambda\ge c_0R^2$, $e\in S^j$ and $c(p)$ be a smooth function bounded from above and below by positive constants, with bounded derivatives on a compact set of parameters. Assume that
$|\partial_p^\alpha\nabla_\omega^l A(p,\omega)|\le C_{\alpha,l} R^l$ in local coordinates on the sphere. Then we have
\[
 \int_{S^j}e^{ic(p)\Lambda e\cdot\omega}A(p,\omega)\,d\omega
 =\sum_{\pm} e^{\pm ic(p)\Lambda} A_\pm(p),
 \qquad |\partial_p^\alpha A_\pm|\lesssim_\alpha\Lambda^{-j/2}.
\]
Moreover, if $A$ depends on some additional parameters and each differentiation w.r.t.\ these parameters introduces at most a factor $R$ in the hypothesis, the same assertion holds for $A_\pm$.
\end{lemma}
\begin{proof}
By a rotation we may assume that $e$ is the north pole. In a neighborhood of each of the two poles we choose smooth coordinates $v$ such that $e\cdot\omega=\pm(1-|v|^2/2)$, respectively. Factoring out $e^{\pm ic(p)\Lambda}$ and making the change of variables $p'=\sqrt{\Lambda}\,v$, we get the factor $\Lambda^{-j/2}$ from the Jacobian. Notice that all the derivatives of the new amplitude w.r.t.\ $p'$ are uniformly bounded since $R/\sqrt{\Lambda}\lesssim1$. Furthermore, by differentiating the remaining quadratic exponential w.r.t.\ $p$ we obtain, apart from the exponential itself, polynomials in $p'$ of degree at most $2|\alpha|$.

For $|p'|\le2$ the assertion follows immediately by taking absolute values. On each of the annuli $|p'|\sim D\ge1$ of a smooth dyadic decomposition, we integrate by parts $N$ times using the vector field proportional to $|p'|^{-2}p'\cdot\nabla_{p'}$. The resulting integral, apart from the Jacobian factor, is bounded by $C_N D^{j+2|\alpha|-N}$. Summing over $D$ we obtain the desired estimate for $N$ sufficiently large.

It remains to consider the integral away from both poles. In this case, each integration by parts on the sphere gives at least a factor $\Lambda^{-1/2}$, in view of the assumption on the angular derivatives of $A$. Thus, after factoring out either of the two exponentials, any fixed power of $\Lambda$ arising from differentiation w.r.t.\ $p$ can be absorbed by further integrations by parts. The same argument applies to the derivatives w.r.t.\ the additional parameters.
\end{proof}

\begin{lemma}\label{convexlemma}
Let $g$ be a smooth function with bounded derivatives on a bounded open ball in $\R^L$ and let $a$ be smooth with compact support in this ball. Assume that $g''\ge cI$ there for some $c>0$. Then, uniformly in $\lambda\in\R^L$, we have
\[
 \left|\int e^{iR(g(w)+\lambda\cdot w)}a(w)\,dw\right|
 \lesssim R^{-L/2}\|a\|_{C^N}
\]
for $N$ sufficiently large, where the implicit constant can be taken uniform under the above bounds.
\end{lemma}
\begin{proof}
We put $u=\nabla g+\lambda$. By the assumption on the Hessian of $g$ we have $|u(w)-u(w')|\ge c|w-w'|$, which implies $|\{|u|\le h\}|\lesssim h^L$. In particular, the contribution of the part where $|u|\le2R^{-1/2}$ is bounded by the desired quantity.

For the remaining part we first consider a smooth dyadic decomposition according to $|u|\sim h$, $R^{-1/2}\le h\le1$. Notice that the derivatives of order $j$ of the cut-off and of $u/|u|^2$ are $O(h^{-j})$ and $O(h^{-1-j})$, respectively. Hence, integrating by parts $N$ times, we get $O(h^L(Rh^2)^{-N}\|a\|_{C^N})$. The sum over $h$ gives the required estimate provided $2N>L$. Finally, on the part where $|u|\gtrsim1$ we use a single smooth cut-off and obtain arbitrary decay by the same argument.
\end{proof}

\subsection{Estimate of the \texorpdfstring{$L^\infty$}{uniform} norm of \texorpdfstring{$T_R$}{TR}}
\begin{proposition}\label{sup}
 We have $\|T_R\|_\infty\lesssim R^{-(\gamma+L)}$.
\end{proposition}
\begin{proof}
We denote by $z_i^+,z_i^-$ the variables dual to $u_i,v_i$, respectively, and by $z_H$ the central variable of $H$. For convenience we put $U_i=\omega_i\cdot z_i^+$, $V_i=\theta_i\cdot z_i^-$. It follows from \eqref{phaseform}, \eqref{density} and the Fourier inversion formula that, up to a constant, $T_R$ is equal to $R^{1/2-k-a/2-L}$ times an oscillatory integral with phase
\begin{equation}\label{full}
 R\Phi+\sum_{i=1}^k\left(\frac{r_i}{2}(U_i+V_i)
 +\frac{s_i}{2R}(U_i-V_i)\right)+\frac{\xi\cdot z_H}{R}.
\end{equation}
Clearly the factors in the square brackets in \eqref{density} do not affect the estimates for the derivatives of the amplitude. Setting $D_\Omega=\sum_i(j_i-2)=3k+k_6$, i.e.\ the total dimension of the angular variables, we shall show that the above integral is $O(R^{-D_\Omega-L/2-1})$. For this purpose we divide the proof into three steps.

{\em Step 1. Reduction to the case where $|z_i^\pm|\ge cR^2/8$ for all $i$.}
Here $c$ is the constant in \eqref{convex}. Assume that $\min(|z_i^+|,|z_i^-|)<cR^2/8$ for some $i$. For fixed angular variables, if $|U_i+V_i|\ge cR^2/4$, the absolute value of the derivative of \eqref{full} w.r.t.\ $r_i$ is $\gtrsim R^2$ for $R$ sufficiently large. Otherwise, we have $|U_i-V_i|\le cR^2/2$, and it follows from \eqref{convex} that the absolute value of the derivative w.r.t.\ $s_i$ is $\gtrsim R$. Notice that the above distinction depends only on the angular variables and $z$, and all the derivatives of order at least two w.r.t.\ the corresponding variable are $O(R)$. Hence in either case we obtain arbitrary decay by repeated integration by parts.

{\em Step 2. Integration w.r.t.\ the angular variables.}
In the sequel we assume that $\Lambda_i^\pm=|z_i^\pm|\ge cR^2/8$ for all $i$. It is convenient to carry out the angular integrations for fixed $x$ before the integration w.r.t.\ $w$. In fact, the dependence of the horizontal cut-offs on the angles is then entirely contained in the amplitude, and we do not need to differentiate a critical point depending on parameters.

Recall that $R\Phi$ and $\xi\cdot z_H/R$ are independent of the angular variables and that $(r_i\pm s_i/R)/2$ are bounded from below by a positive constant. In view of the estimates following \eqref{phaseform}, we may apply Lemma~\ref{sphere} successively on $S^2$ and $S^{j_i-4}$ for each $i$. As a result, we get a finite sum of oscillatory integrals whose phases are given by \eqref{full} with $U_i,V_i$ replaced by $\pm\Lambda_i^+,\pm\Lambda_i^-$, respectively. The corresponding amplitudes, denoted for simplicity by $A_\pm(t,r,w)$, satisfy for every fixed $N$
\[
 \|A_\pm\|_{C^N}\lesssim_N
 \prod_i(\Lambda_i^+)^{-1}(\Lambda_i^-)^{-(j_i-4)/2}
 \lesssim_N R^{-D_\Omega}.
\]

{\em Step 3. Integration w.r.t.\ $r,w$ and $t$.}
For each choice of signs we denote by $c_i$ and $e_i$ the half-sum and the half-difference of the two signed radii, respectively. Integrating first w.r.t.\ $r$, and keeping outside the integral the exponential factors independent of $r$, we are led to consider
\[
 B_\pm(t,w)=\int_{\R^k} e^{i\sum_i r_i(Rt+c_i)}A_\pm(t,r,w)\,dr .
\]
By taking absolute values when $|Rt+c_1|\le1$ and integrating by parts twice w.r.t.\ $r_1$ otherwise, we obtain
\[
 \|B_\pm(t,\cdot)\|_{C^N_w}
 \lesssim_N R^{-D_\Omega}(1+|Rt+c_1|)^{-2}.
\]
We point out that no derivative w.r.t.\ $t$ is involved in the last estimate. The remaining phase, divided by $R$, is given by
\[
 \phi(t)-\tfrac14\sum_i A_i s_i\cot(ts_i)+D(t,\xi,y)
 +R^{-2}\left(\sum_i e_i s_i+\xi\cdot z_H\right).
\]
Since the last term is linear in $w$, we may apply Lemma~\ref{convexlemma} by \eqref{convex}, taking the support in $w$ in a sufficiently small ball. Thus the integral w.r.t.\ $w$ is bounded by a constant times $R^{-D_\Omega-L/2}(1+|Rt+c_1|)^{-2}$, uniformly in the central variables. Finally, by integrating w.r.t.\ $t$ we get the additional factor $R^{-1}$. Notice that this factor occurs only once, independently of the number of groups in the product. Taking into account the factor in front of the oscillatory integral, the desired estimate follows from the identity
\[
 k+a/2+L-1/2+D_\Omega+L/2+1
 =\gamma+L,\qquad d=9k+k_6+a+b,\quad L=k+b .
\]
\end{proof}

\subsection{End of the proof of Theorem~\ref{lower}}
We are now in a position to complete the proof. By interpolation between the estimate in Proposition~\ref{sup} and the first one in \eqref{pair}, we have
\[
 \|T_R\|_{p'}\lesssim R^{-(\gamma+L)+(2\gamma+L)/p'},
 \qquad 1\le p\le2.
\]
Combining this with H\"older's inequality and the second estimate in \eqref{pair}, we obtain \eqref{stronglow}, with the implicit constant independent of $p$ in the above range.

It remains to prove \eqref{weaklow}. We set $W_R=\|H_R\|_{1,\infty}$. Notice that $W_R>0$ by \eqref{pair}, and $W_R<+\infty$ by \cite{H} since $f$ is a Schwartz function. For $u>0$ the distribution function of $|H_R|$ is bounded by
$\min(W_R/u,\|H_R\|_2^2/u^2)$. Hence, splitting the integral in the distribution formula for $\|H_R\|_p^p$ at $\|H_R\|_2^2/W_R$, we get for $1<p\le3/2$
\[
 \|H_R\|_p^p\lesssim (p-1)^{-1}W_R^{2-p}\|H_R\|_2^{2p-2}.
\]
We take $p=1+1/\log R$. Recalling that $p\gamma-(2\gamma+L)(p-1)=\gamma-(\gamma+L)(p-1)$, we deduce from \eqref{stronglow} that $\|H_R\|_p^p\gtrsim R^\gamma$. Since $\|H_R\|_2\lesssim1$, it follows that $W_R^{2-p}\gtrsim R^\gamma/\log R$, which gives \eqref{weaklow} for $R$ sufficiently large. This finishes the proof of Theorem~\ref{lower}.

\paragraph{A remark on the choice of $p$.}
We point out that, if we are only interested in the lower bound for the multiplier threshold, we can also take $p$ fixed. Indeed, suppose that the weak type estimate holds for some $s<\gamma$. By \eqref{symb} and the spectral theorem, the weak $(1,1)$ and strong $(2,2)$ norms of $F_R(\cL)$ are $O(R^s)$ and $O(1)$, respectively. Then, for any fixed $1<p<2$, by interpolation we obtain
\[
 \|F_R(\cL)f\|_p\lesssim_p R^{s(1-2/p')}\|f\|_p .
\]
Taking $p'>2+L/(\gamma-s)$, we see that the exponent on the right-hand side is strictly smaller than $\gamma-(2\gamma+L)/p'$, which contradicts \eqref{stronglow}.

\paragraph{The cases of $\G_5$ and $\G_6$.}
For the convenience of the reader, we list below the different factors occurring in the proof of Proposition~\ref{sup} when $k=1$ and $H$ is trivial.
\begin{center}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Group & Prefactor & Angles & Transverse & Time & $\|T_R\|_\infty$ bound & $\|T_R\|_2^2$ order\\
\midrule
$\G_5$ & $R^{-3/2}$ & $R^{-3}$ & $R^{-1/2}$ & $R^{-1}$ & $R^{-6}$ & $R^{-1}$\\
$\G_6$ & $R^{-3/2}$ & $R^{-4}$ & $R^{-1/2}$ & $R^{-1}$ & $R^{-7}$ & $R^{-1}$\\
\bottomrule
\end{tabular}
\end{center}
As we have seen, the factor $R^{-1}$ arising from the integration w.r.t.\ $t$ is the same for a product of several quaternionic groups. Moreover, each time we take the direct product with the $3$-dimensional Heisenberg group, $L$ and $\gamma$ increase by $1$ and $3/2$, respectively. This follows from the nondegeneracy of the phase associated to the Heisenberg group at frequencies of order $R^{-1}$. Finally, we remark that, for each quaternionic factor, $ts_i$ stays close to a fixed small positive number, away from the zeros of $\sin(ts_i)$. It is precisely the curvature of the cone $|u_i|=|v_i|$ that we have used in the angular integrations.

\section{Preliminaries for the proof of Theorem~\ref{thm}}\label{normal}

From now on we turn to the proof of Theorem~\ref{thm}. We first make a normalization and give an elementary estimate for the partial Fourier transform of $K_F$ which will be used in Section~\ref{sum}. In this part of the proof, $s$ stands for the order of differentiability of the multiplier.

Recall that $\la J_\mu x,y\ra=\mu([x,y])$. Since the linear mapping $\mu\mapsto J_\mu$ is injective, we may choose the coordinates in the dual of the second layer in such a way that $\|J_\mu\|_{\rm HS}^2=2|\mu|^2$. In the case of a direct product, we make the above choice for each non-Euclidean factor separately. We shall take as Haar measure the Lebesgue measure in the corresponding exponential coordinates. Notice that the left-hand side of \eqref{weighted} is independent of the normalization of the Haar measure.

Here and in the sequel, all the estimates in the proof of Theorem~\ref{thm} will be uniform w.r.t.\ the family of matrices so obtained. In particular, we have
\begin{equation}\label{first}
 c_n|\mu|\le\|J_\mu\|_{\rm op}\le |\mu|,\qquad
 |(x,z)|\sim_n |x|+|z|^{1/2}.
\end{equation}
In fact, the first assertion follows immediately from the skew-symmetry of $J_\mu$ and our normalization. To see the second one, let $\mathcal B:\bigwedge^2\R^n\longrightarrow\R^m$ be the linear mapping induced by the Lie bracket. Then $\mathcal B\mathcal B^*=I$. Writing $\mathcal B^*z$ in the standard basis of $\bigwedge^2\R^n$, we can realize the contribution of each coefficient $c_{ij}$ to $z$ by a horizontal lift of a rectangle in the $(i,j)$-plane of perimeter $4|c_{ij}|^{1/2}$. Thus we can join the origin to $(0,z)$ by a horizontal curve of length $\lesssim_n |z|^{1/2}$. This, together with the line segment joining $(0,z)$ to $(x,z)$, gives the desired upper bound. The reverse inequality follows by integrating $\dot z=[x,\dot x]/2$ along any horizontal curve issuing from the origin. Recall also that the doubling constant of the Carnot--Carath\'eodory balls is $2^Q$.

Let $F\in C_c^\infty(\R)$. By \cite{H}, $K_F$ is a Schwartz function. Taking the partial Fourier transform w.r.t.\ $z$ with phase $-iz\cdot\mu$, we have
\begin{equation}\label{osc}
 \widehat K_F(x,\mu)=F(H_\mu)\delta_0(x),\qquad
 H_\mu=-\Delta+\tfrac14|J_\mu x|^2 .
\end{equation}
Indeed, the infinitesimal rotation in \eqref{mag} commutes with $H_\mu$ and annihilates $\delta_0$, as is readily seen by approximating $\delta_0$ by rotation-invariant Gaussians.

We point out that \eqref{osc} holds for \emph{every} $\mu$. This fact will be useful in passing to a quotient in Section~\ref{sum}. To justify it, we consider first the heat kernel at a positive time. The required identity follows by solving the heat equation after the partial Fourier transform, with initial datum $\delta_0$. By analyticity the same identity holds for complex time with positive real part. Now write $F(\lambda)=e^{-\lambda}v(\lambda)$ with $v\in C_c^\infty(\R)$ and apply the Fourier inversion formula to $v$. By Mehler's formula, $e^{itH_\mu}e^{-H_\mu}\delta_0$ depends continuously on $\mu$ in $L^2(\R^n)$ for each fixed $t$, even when some eigenvalues vanish. Its $L^2$-norm is bounded uniformly in $t$ and in $\mu$ on bounded sets. Hence \eqref{osc} follows by continuity.

Moreover, it follows from \eqref{first} that $\inf\operatorname{spec}H_\mu\ge c_n|\mu|$, even if $\ker J_\mu\ne\{0\}$. Consequently, for $\supp F\subset I\Subset(0,\infty)$, the right-hand side of \eqref{osc} vanishes whenever $|\mu|>C_I$.

\begin{lemma}\label{mass}
Let $I\Subset(0,\infty)$ and $F\in C_c^\infty(\R)$ with $\supp F\subset I$. Given a bounded open set $\mathcal P$ in the dual of the second layer, put $\mathcal P^*=\bigcup_{1\le u\le2}u^{-1}\mathcal P$. Then
\begin{equation}\label{massint}
 \int_{\mathcal P}\|\widehat K_F(\cdot,\mu)\|_2^2\,d\mu
 \lesssim_{n,m,I}|\mathcal P^*|\|F\|_2^2 .
\end{equation}
\end{lemma}
\begin{proof}
Let $\nu_\mu$ be the spectral measure of $H_\mu$ at the origin, i.e.,
\[
 \|v(H_\mu)\delta_0\|_2^2=\int|v(\lambda)|^2\,d\nu_\mu(\lambda),
 \qquad v\in C_c^\infty(\R).
\]
More precisely, $d\nu_\mu$ is obtained by multiplying the spectral measure associated with $e^{-H_\mu}\delta_0$ by $e^{2\lambda}$. Since the heat kernel of $H_\mu$ is dominated by the Euclidean one, we get, for all $A>0$,
\[
 \nu_\mu([0,A])\le e\int e^{-\lambda/A}\,d\nu_\mu(\lambda)
 = e\,\big\|e^{-H_\mu/(2A)}\delta_0\big\|_2^2\lesssim_n A^{n/2}.
\]
On the other hand, setting $g(\mu)=\|\widehat K_F(\cdot,\mu)\|_2^2$, we obtain by \eqref{osc} and a change of scale in $x$ that
\[
 g(u\mu)=u^{n/2}\int |F(u\lambda)|^2\,d\nu_\mu(\lambda).
\]
Notice that for $1\le u\le2$ the integral on the right-hand side can be restricted to a fixed compact subset of $(0,\infty)$ depending only on $I$. Integrating first w.r.t.\ $u$ and using the above estimate for $\nu_\mu$, we have $\sup_\mu\int_1^2 g(u\mu)\,du\lesssim_I\|F\|_2^2$. This implies \eqref{massint} since
\[
 \int_{\mathcal P}g(\mu)\,d\mu
 =\int_1^2 u^m\int_{\mathcal P/u}g(u\nu)\,d\nu\,du
 \le 2^m\int_{\mathcal P^*}\int_1^2g(u\nu)\,du\,d\nu .
\]
\end{proof}

For the case of a single cap, see also \cite[Theorem~3.1, $p=1$]{Niedorf}. In our application, $\mathcal P$ will be a product of truncated cones and balls. Although we have only one dilation parameter $u$ for all the factors, $\mathcal P^*$ is clearly contained in the product of the corresponding enlarged sets. This simple observation allows us to apply Lemma~\ref{mass} directly to the sub-Laplacian on the product.

As a by-product, the spectral resolution of $\cL$ is absolutely continuous. In fact, taking $\mathcal P$ to be a sufficiently large ball in \eqref{massint}, we have, by Plancherel's formula and Young's inequality,
\[
 \|F(\cL)h\|_2\lesssim_I\|F\|_2\|h\|_1,\qquad h\in L^1\cap L^2.
\]
Given a compact subset of $(0,\infty)$ of Lebesgue measure zero, we choose a sequence of smooth functions supported in a fixed compact subinterval of $(0,\infty)$, equal to one on the given set and tending to zero in $L^2(\R)$. By the last inequality, the spectral theorem and a density argument, the associated spectral projection vanishes. The assertion on $(0,\infty)$ follows by the regularity of the scalar spectral measures. Finally, if $h\in\ker\cL$, all its horizontal derivatives vanish. Hence $h$ is constant by the bracket generating condition, which implies $h=0$ since $h\in L^2$.

In Sections~\ref{angularsec}--\ref{evolsec} we shall restrict our attention to a single non-Euclidean factor, and $n,m$ will stand for the dimensions of its first and second layers, respectively. Let $R\ge2$ be the common dyadic parameter in the Fourier decomposition w.r.t.\ the spectral variable (cf. Section~\ref{sum}). We shall consider separately the cases $|\mu|\lesssim R^{-1}$ and $|\mu|\sim\rho$ with $R^{-1}\le\rho\le C_I$. For any given $s$, only finitely many derivatives will be involved.

\section{A uniform decomposition of the unit sphere in the dual of the second layer}\label{angularsec}

In view of \eqref{osc}, it is natural to diagonalize $J_\mu^*J_\mu$. However, even for $|\mu|=1$, its positive eigenvalues may be arbitrarily small and their multiplicities may vary with $\mu$. The point of the following lemma is that, except on the smallest caps, we can estimate the derivatives of each positive singular value in terms of \emph{the singular value itself}. Moreover, we need to control the number of caps of a given size uniformly w.r.t.\ the group.

\begin{lemma}\label{ang}
Let $N\ge1$ be an integer and $0<h\le1$. Suppose that $m\ge2$. There exists a smooth partition of unity on the unit sphere, subordinate to caps of dyadic sizes $\delta$ down to $\delta\sim h$, such that the derivatives of order $k\le N$ of the associated cut-offs are bounded by $C_N\delta^{-k}$. For each $\delta$, the number of caps of size $\delta$ is at most $C_N\delta^{-(m-2)}$.

Except for certain caps of size comparable to $h$, called terminal caps in the sequel, one can choose on a neighborhood of the support of each cut-off a smooth orthogonal matrix $O$ diagonalizing $J_\omega^*J_\omega$. Each of the ordered singular values $b_i$ of $J_\omega$, counted with multiplicity, is either positive or identically zero there. Furthermore, in smooth local coordinates on the sphere we have
\begin{equation}\label{jet}
 |\partial^\beta O|\lesssim_N\delta^{-|\beta|},\qquad
 |\partial^\beta b_i|\lesssim_N b_i\delta^{-|\beta|}
 \quad(1\le|\beta|\le N).
\end{equation}
All the constants depend only on $n,m$ and $N$. For $m=1$, we regard the two points of the unit sphere as regular caps of size one.
\end{lemma}

\begin{proof}
We may assume that $m\ge2$. By means of a fixed partition of unity, it suffices to consider the local coordinates $\omega=w/|w|$, where one of the coordinates of $w$ is $1$ or $-1$, and the others, denoted by $y$, belong to a bounded open box in $\R^q$ with $q=m-1$. The cut-offs are supported in the interior of the corresponding boxes. We consider first $B=J_w^*J_w$.

Let us explain how to choose the exceptional set. We shall use the quantifier elimination theorem over the reals and the uniform finiteness of the number of connected components of the one-dimensional sections of a semialgebraic family (cf. \cite{BCR}). For the latter, it suffices to write a quantifier-free formula and count the real zeros of the polynomials of one variable occurring in it, omitting those which vanish identically. We emphasize that the entries of the matrices defining the Lie bracket are regarded as parameters throughout the proof.

There exists a dense open semialgebraic subset $U$ of the box on which the rank of $B$ and the multiplicities of its eigenvalues are locally constant, and on which the ordered eigenvalues and a suitable choice of orthonormal eigenvectors are smooth. Indeed, we first decompose the box according to the multiplicities and the rank. On each of the resulting sets, the orthogonal projections onto the eigenspaces are given by Lagrange interpolation at the distinct eigenvalues. Projecting the standard basis onto each eigenspace and applying the Gram--Schmidt procedure, we further decompose the set according to the successive choices of linearly independent vectors. For each fixed family of matrices, let $U$ be the union of the interiors of all the pieces so obtained. Its complement has measure zero since it is contained in a finite union of semialgebraic boundaries. Locally on $U$, the smoothness of the spectral projections follows from the resolvent formula, and that of each eigenvalue from the trace of $B$ restricted to the corresponding eigenspace. Notice that the above argument applies also to eigenvalues of constant multiplicity greater than one. Moreover, the functions so obtained, together with their derivatives of any given finite order, form semialgebraic families, as follows from the definition of a derivative by means of limits.

For each $1\le k\le N$, we fix a finite number of unit vectors $v$ such that the $v^{\otimes k}$ span the space of symmetric tensors of order $k$. On every line parallel to such a $v$ we add to the complement of $U$ and the boundary of the box the following points.
\begin{itemize}
\item For each entry $f$ of $O$ and for each singular value $f$ of $J_w$, we take the relative boundaries in the open section of $U$ of the three sets where $D_v^{k+1}f$ is positive, negative or zero.
\item Let $e_j(B)$ denote the $j$th elementary symmetric function of the eigenvalues of $B$. We take the real parts of all the complex roots of the restriction of $e_j(B)$ to the line, provided that this restriction does not vanish identically.
\end{itemize}
For each of the above directions the number of points thus added on each parallel line is uniformly bounded. The second construction is also semialgebraic, as is seen by taking the real and imaginary parts of a polynomial. It follows from Fubini's theorem that the set of points added has measure zero. Let $S$ denote the closure in the closed box of the union of these sets, the complement of $U$ in the box and its boundary. Here the closure is taken for each fixed value of the parameters. By semialgebraicity, $S$ is still of measure zero and the family so obtained is semialgebraic.

We claim that the measure of the $r$-neighborhood of $S$ is $O(r)$, uniformly for $0<r\le1$. In fact, we enlarge $S$ successively by the segment $[-r,r]$ in each coordinate direction. At each stage, the sections parallel to the corresponding coordinate axis have a uniformly bounded number of connected components, since the enlarged sets still form a semialgebraic family with one additional parameter $r$. Thus the length of each section increases by at most $Cr$. Integrating over a bounded projection, we get the desired estimate.

We now prove \eqref{jet} with $\delta$ replaced by $a=\min(1,\operatorname{dist}(y,S))$, $y\notin S$. On the segment $y+tv$, $|t|\le a/2$, each $e_j(B)$ which is nonzero at $y$ is comparable to its value at $y$. Indeed, we factor the polynomial in $t$ over $\mathbb C$. By the second construction above and the inclusion of the boundary of the box in $S$, the real part of each root has absolute value at least $a$. Hence the modulus of each factor divided by its value in modulus at $t=0$ lies in $[1/2,3/2]$. Denoting the eigenvalues of $B$ in decreasing order by $\lambda_i$, we have
\[
 \lambda_1\cdots\lambda_j\le e_j\le \binom{n}{j}\lambda_1\cdots\lambda_j .
\]
It follows by taking successive quotients that the same comparability holds for every positive singular value $\sqrt{\lambda_j}$. As for the entries of $O$, they are bounded in modulus by one.

On the other hand, by the first construction above, $D_v^k f$ is monotone on the same segment. Notice that if the $k$th derivative of a function is monotone on $[-a/2,a/2]$, then its value at zero lies between the two normalized differences of order $k$ with mesh $a/(2k)$ on $[-a/2,0]$ and $[0,a/2]$, respectively. This follows immediately by writing each normalized difference as the average of the $k$th derivative over a $k$-dimensional cube. Consequently,
\[
 |D_v^kf(y)|\le C_k a^{-k}\sup_{|t|\le a/2}|f(y+tv)|.
\]
Combining this with the preceding estimates, we obtain the required bounds for the mixed derivatives by polarization. Finally, the passage from $J_w$ to $J_\omega$ follows from $b_i=\sqrt{\lambda_i}/|w|$.

It remains to construct the partition of unity. We subdivide the box dyadically until either the distance of a cube to $S$ exceeds ten times its diameter, or its side length first reaches $h$ up to a fixed constant. In the first case we call the cube regular, and in the remaining case terminal. The preceding estimates hold on a slight enlargement of each regular cube with $a\gtrsim\delta$, where $\delta$ denotes its side length. Except for cubes of the initial size, the parent cube has failed the first stopping condition. Hence all cubes of side length $\delta$ are contained in the $C\delta$-neighborhood of $S$. By the above estimate for the measure of this neighborhood, their number is $O(\delta^{1-q})$. Moreover, two cubes whose slight enlargements intersect have comparable side lengths by the Lipschitz continuity of the distance to $S$ and the common lower cut-off. We thus obtain the desired partition by normalizing smooth functions equal to one on the corresponding cubes and supported on their slight enlargements, and multiplying by the fixed cut-offs of the charts.
\end{proof}

\section{Choice of the directions of differentiation and an application of the area formula}\label{sec:area}

We begin by explaining why a further choice of directions is needed. If we apply \eqref{jet} in each of the $m-1$ angular variables, we lose a factor $\delta^{-1}$ for each differentiation, regardless of the direction. However, on a given cap the singular values and the associated orthonormal bases need not vary rapidly in all directions. We shall choose the directions of differentiation on each of the smaller cubes defined below and estimate the sum of the corresponding products $D_B$ by means of the area formula. It is this sum that occurs in \eqref{capcost}.

Let $q=m-1\ge1$. In the local coordinates of Lemma~\ref{ang}, we write $w(y)=w(0)+Ey$, where $E$ denotes the canonical inclusion into the corresponding coordinate subspace. Set $A(y)=J_{w(y)}$. On the open set $U$ in the proof of Lemma~\ref{ang}, we consider a real singular value decomposition
\[
 A(y)=P(y)\operatorname{diag}(\sigma_i(y))O(y)^T ,
\]
where $\sigma_i=|w|b_i$. We may assume that the estimates in \eqref{jet} for $O$ hold also for $P$. In fact, for each positive singular value, the associated column of $P$ is obtained by applying $A$ to the corresponding column of $O$ and normalizing the resulting vector. We complete this family by an orthonormal basis of $\ker A^T$ by means of the Gram--Schmidt procedure. It suffices then to include the successive choices in this procedure in the decomposition defining $U$, and the entries of $P$ in the construction of $S$. In the sequel all the derivatives in this section are taken w.r.t.\ the variables $y$.

Let $R\ge2$, $R^{-1}\le\rho\le C_I$ and put $h=(R\rho)^{-1}$, $\tau=R^{-\varepsilon}$, where $\varepsilon>0$ is sufficiently small. We fix an integer $K$ such that $\varepsilon K>1$. Let $N$ denote the order of the moments to be estimated below. We apply Lemma~\ref{ang} up to order $\max(N,K+1)$, and subdivide each cube of side length $\delta$ into equal subcubes $B$ of side length comparable to $\ell=\tau\delta$.

More precisely, we multiply the cut-off associated with the original cube by a smooth partition of unity on its slight enlargement, obtained by normalizing translates of a fixed smooth function at scale $\ell$. Thus the derivatives of order $j$ of the new cut-offs are $O_j(\ell^{-j})$. In the regular case, we choose the enlargements so that each subcube and the support of the associated cut-off lie in a common convex neighborhood on which \eqref{jet} holds at scale $\delta$. In the terminal case no such estimates are required. The centers and the points $y_B$ chosen below may lie in the slightly enlarged original cubes. By Lemma~\ref{ang}, for each fixed $\delta$ we have
\begin{equation}\label{count}
 \#\{B\}\lesssim \tau^{-q}\delta^{1-q},
 \qquad \sum_B {\bf1}_{B}\lesssim1
\end{equation}
and the last estimate remains valid for the slight enlargements of the $B$'s.

\begin{lemma}\label{area}
For each $B$ as above, one can find an orthonormal basis $\{v_1,\ldots,v_q\}$ of $\R^q$ and $q$ positive numbers $1\le a_i\lesssim\delta^{-1}$ such that, writing $D_B=\prod_i a_i$, we have
\begin{equation}\label{sumdet}
 \sum_{B\text{ at }\delta} D_B
 \lesssim_{\varepsilon,n,m,K,N,I}\ell^{-q}(1+\log R)^q .
\end{equation}
Moreover, for $v=v_i/a_i$, $1\le i\le q$, and every $y$ in the enlarged support, there exist two skew-symmetric matrices $S,T$ and a matrix $C$, all of norm $O(1)$, such that
\begin{equation}\label{comp}
 J_{Ev}= S A(y)+ A(y) T+C A(y)+O(h).
\end{equation}
All the implicit constants are independent of the Lie bracket. No regularity w.r.t.\ $y$ is required of the matrices $S,T$ and $C$.
\end{lemma}

\begin{proof}
We first give a simple consequence of the area formula. Let the components of $f$ be bounded smooth semialgebraic functions or logarithms of positive smooth semialgebraic functions, all chosen from fixed families. Suppose that, on a measurable subset of the domain of smoothness in our bounded chart, the range of each component, including each logarithm, is contained in an interval of length $O(1+\log R)$. Then, integrating over the above subset, we have
\begin{equation}\label{graph}
 \int \sqrt{\det(I+(Df)^T Df)}\,dy\lesssim(1+\log R)^q.
\end{equation}
Notice that the bound is independent of the positions of the intervals.

Indeed, by the Cauchy--Binet formula, the integrand in \eqref{graph} is bounded by the sum of the absolute values of the minors of order $q$ of $D(y,f)$. For each of these minors, we apply the area formula (cf. \cite{EG}) to the mapping consisting of the corresponding $q$ coordinates of $(y,f(y))$, decomposing its domain into countably many Lipschitz pieces if necessary. We may restrict ourselves to the points where the minor does not vanish. By the inverse function theorem, each of these points is isolated in the corresponding fiber in the open domain of smoothness. Exponentiating the prescribed values of the logarithmic coordinates, we see that the fibers form a semialgebraic family. Thus the number of their isolated points is uniformly bounded by semialgebraic cell decomposition with parameters. Alternatively, one can apply quantifier elimination to the condition of being an isolated point and count the points in each coordinate projection. Since the image is contained in a box of volume $O((1+\log R)^q)$, we get \eqref{graph}. Here the subset over which we integrate need not be semialgebraic.

We shall distinguish the following two cases.

\medskip
\noindent\emph{Case 1. The original cube is regular.}
Let $f_0$ consist of the entries of $P,O$ and the $\log\sigma_i$ corresponding to the positive singular values. For fixed $\delta$, we apply \eqref{graph} to
\begin{equation}\label{jetmap}
 f=\left(f_0,\,(\delta^{|\gamma|}\partial^\gamma f_0)_{1\le|\gamma|\le K-1}\right).
\end{equation}
By \eqref{jet}, all the components involving derivatives of positive order are bounded and their first derivatives are $O(\delta^{-1})$. These components are semialgebraic since the logarithms disappear upon differentiation.

Let us verify the required bound for the range of $\log\sigma_i$. Some care is needed here since a positive singular value may tend to zero as the Lie bracket varies. Let $y$ belong to a regular cube or its slight enlargement. For $j$ not exceeding the rank of $A$, the values of $e_j(A^TA)$ on the ball $B(y,c\delta)$ are comparable to its value at $y$, by integrating the relative first derivative estimate in \eqref{jet}. Here $c>0$ is a sufficiently small constant and we may slightly extend the chart as in the construction above. On the other hand, for any polynomial $p$ of degree at most $D$ on the fixed box, we have
\[
 \sup_{\rm box}|p|\lesssim_D \delta^{-D}\sup_{B(y,c\delta)}|p|,
\]
as follows immediately from the equivalence of norms on the space of polynomials of degree at most $D$ after rescaling the ball. Applying this to $p=e_j(A^TA)$, we see that its value at $y$ lies between $c'\delta^{2j}$ times its supremum on the box and this supremum. Taking successive quotients as in the proof of Lemma~\ref{ang}, we obtain that each $\log\sigma_j$ belongs to an interval of length $O(1+|\log\delta|)$, whose position may depend on the Lie bracket. There are only finitely many possibilities for the rank and for the choices in the Gram--Schmidt procedure. Considering them separately and recalling that $\delta\gtrsim R^{-1}$, we can apply \eqref{graph} to \eqref{jetmap} on the union of the corresponding regular subcubes of the given size.

Set $J_f=\sqrt{\det(I+Df^TDf)}$. For each $B$, we choose $y_B\in B$ such that $J_f(y_B)$ is at most twice the average of $J_f$ over $B$. Let $v_i$ be an orthonormal basis of eigenvectors of $I+Df(y_B)^TDf(y_B)$ with the corresponding eigenvalues $a_i^2$. Clearly, $1\le a_i\lesssim\delta^{-1}$ and $D_B=J_f(y_B)$. Denoting by $\mathcal U$ the union of the subcubes for each of the above choices, we have
\[
 \ell^q\sum_B D_B
 \lesssim \sum_B |B|J_f(y_B)
 \le 2\sum_B \int_B J_f(y)\,dy
 \lesssim \int_{\mathcal U}J_f(y)\,dy
 \lesssim (1+\log R)^q,
\]
where we have used \eqref{count} and \eqref{graph} in the last two inequalities. Summing over the finitely many choices, we get \eqref{sumdet} in this case.

It remains to prove \eqref{comp}. By our choice of $v_i$ and $a_i$, $|D_v f(y_B)|\le1$ for $v=v_i/a_i$. In particular, by \eqref{jetmap},
\[
 |\partial^\gamma D_v f_0(y_B)|\le \delta^{-|\gamma|},\qquad 0\le|\gamma|<K .
\]
Hence, by Taylor's formula of order $K-1$ at $y_B$ and \eqref{jet}, we obtain on the enlarged support
\[
 |D_v f_0(y)|\lesssim_K 1+\ell^K\delta^{-K-1}
 \lesssim 1+\tau^K/\delta\lesssim1 .
\]
In the last inequality we have used $\delta\gtrsim R^{-1}$ and $\varepsilon K>1$. This explains why we have included the derivatives of $f_0$ in \eqref{jetmap}. Differentiating the singular value decomposition of $A$, we get \eqref{comp} with zero remainder by taking
\[
 S=(D_vP)P^T,\qquad T=O(D_vO)^T,\qquad
 C=P\operatorname{diag}(D_v\log\sigma_i)P^T,
\]
where the diagonal entry in the last matrix is understood to be zero if $\sigma_i=0$.

\medskip
\noindent\emph{Case 2. The original cube is terminal.}
In this case $\delta\sim h$ and we consider on the dense open set $U$ only the mapping
\[
 f=(P,O,(\log(h+\sigma_i))_{i=1}^n).
\]
Clearly the range of each component is contained in an interval of length $O(1+\log R)$. Since the complement of $U$ has measure zero, we may choose $y_B\in B\cap U$ as in Case 1. We take the same orthonormal basis of eigenvectors as above and replace each square root of the corresponding eigenvalue by its minimum with $h^{-1}$. This only decreases their product, so \eqref{sumdet} follows as before.

If the square root has been reduced to $h^{-1}$, then $|v|=h$ and \eqref{comp} follows at once with $S=T=C=0$. Otherwise we differentiate the singular value decomposition at $y_B$ as in Case 1, replacing $D_v\log\sigma_i$ in $C$ by $D_v\log(h+\sigma_i)$. The error in each diagonal entry is $h D_v\log(h+\sigma_i)=O(h)$. Hence \eqref{comp} holds at $y_B$. Since $J_{Ev}$ is independent of $y$ and $|A(y)-A(y_B)|\lesssim h$, the same matrices give \eqref{comp} on the whole enlarged support, even if the rank of $A$ varies there. This completes the proof of the lemma.
\end{proof}

We conclude this section by expressing \eqref{comp} in the original frequency variables. On the part of the shell under consideration, write $\mu=\rho r w(y)$, where $r$ is bounded above and below by fixed positive constants, the sign being included in the choice of the chart. Set
\[
 u_0=w(y_B),\qquad u_i=Ev_i,\quad 1\le i\le q,\qquad a_0=1 .
\]
It is easy to see that $\{u_0,\ldots,u_q\}$ is a basis whose determinant has absolute value one, and that both the corresponding matrix and its inverse are uniformly bounded. Letting $V_i=\rho u_i/a_i$, $0\le i\le q$, we get from Lemma~\ref{area} that
\begin{equation}\label{physical}
 J_{V_i}=S J_\mu+J_\mu T+C J_\mu+E_0,
 \qquad |S|+|T|+|C|\lesssim1,\quad |E_0|\lesssim R^{-1}.
\end{equation}
In fact, for $i\ge1$ it suffices to multiply \eqref{comp} by $\rho$, absorb $r^{-1}$ into the matrices and recall that $\rho h=R^{-1}$. For $i=0$, we write $w(y_B)=w(y)+E(y_B-y)$. The contribution of $w(y)$ is $r^{-1}J_\mu$, and $E(y_B-y)$ is a linear combination of the $Ev_i/a_i$ with bounded coefficients since $\ell a_i\lesssim1$.

In the case $m=1$, we take $u_0=\pm1$ on the two half-lines, respectively, and put $a_0=\delta=D_B=1$ without any further subdivision. Finally, in the ball $|\mu|\lesssim R^{-1}$ we simply take $V_i=R^{-1}e_i$, in which case \eqref{physical} holds with $S=T=C=0$.

\section{Uniform estimates for the derivatives of the harmonic oscillator propagator}\label{evolsec}
In order to apply the preceding lemma to the kernel in \eqref{osc}, we have to estimate the derivatives of the solution of the Schr\"odinger equation associated with $H_\mu$ w.r.t.\ $\mu$. The main difficulty lies in the fact that some of the eigenvalues of $-J_\mu^2$ may vanish. We shall see that, for derivatives of an arbitrary given order, it suffices to use \eqref{physical} at the point under consideration.

We begin with some simple observations. In the sequel, we write $D=-i\nabla_x$, $U_\mu(t)=e^{itH_\mu}$ and $g_\mu=e^{-H_\mu}\delta_0$. Recall that, putting $B=J_\mu^*J_\mu$, we have by Mehler's formula
\[
 g_\mu(x)=(4\pi)^{-n/2}
 \det\nolimits^{1/2}\left(\frac{\sqrt B}{\sinh\sqrt B}\right)
 \exp\left(-\tfrac14\la \sqrt B\coth\sqrt B\,x,x\ra\right).
\]
Notice that both $\sqrt{\lambda}/\sinh\sqrt{\lambda}$ and $\sqrt{\lambda}\coth\sqrt{\lambda}$ admit analytic extensions to a neighborhood of any compact subinterval of $[0,+\infty)$, with value one at the origin. Moreover, $\sqrt B\coth\sqrt B\ge I$. It follows that $g_\mu$, as well as all its derivatives w.r.t.\ $\mu$, belongs to a bounded subset of $\mathcal S(\R^n)$ whenever $|\mu|$ is bounded. Clearly, the same assertion holds in diagonal coordinates when the frequencies vary independently in a bounded set.

Let $R\ge2$, $L=1+|t|$ and $M=1+L/R$. With the notation of Section~\ref{sec:area}, we set $Z_i=V_i\cdot\nabla_\mu$. For $|\mu|\sim\rho$, let $\omega_0=w(y_B)/|w(y_B)|$ on the support of the cut-off corresponding to $B$ (resp. $\omega_0=\pm1$ on the two half-lines if $m=1$). We have the following lemma.
\begin{lemma}\label{evol}
On each of the supports specified in Section~\ref{sec:area}, it holds for $0\le k\le N$ that
\begin{equation}\label{deriv}
 \norm{Z_i^k(U_\mu(t)g_\mu)}_2
 \le C_N L^k M^{2k}.
\end{equation}
Furthermore, for any unit vector $v\in\R^n$ and $0\le k\le N$, we have
\[
 \norm{(v\cdot x)^k U_\mu(t)g_\mu}_2\le C_k L^k .
\]
In the case where $|\mu|\sim\rho$, there exists a two-dimensional subspace $P$ of $\R^n$, independent of $\mu$ on the cap under consideration, such that, for every unit vector $v\in P$,
\begin{equation}\label{plane}
 \norm{(v\cdot x)^k U_\mu(t)g_\mu}_2
 \le C_k(\rho^{-1}+\delta L)^k .
\end{equation}
\end{lemma}

\begin{proof}
We divide the proof into three steps.

\paragraph{Step 1. Estimates for the moments w.r.t.\ $x$.}
First of all, for each fixed $\mu$, $U_\mu(s)$ leaves $\mathcal S(\R^n)$ invariant. Indeed, after diagonalizing $B$, it suffices to use the Hermite expansion in the variables corresponding to the positive eigenvalues and the Fourier transform in the remaining ones. To obtain the uniform estimates, we put
\[
 x(s)=U_\mu(s)xU_\mu(-s),\qquad D(s)=U_\mu(s)DU_\mu(-s).
\]
A direct calculation gives $x'(s)=2D(s)$ and $D'(s)=-Bx(s)/2$. Hence $x(s)$ and $D(s)$ are given respectively by
\[
 \cos(s\sqrt B)x+2\,\frac{\sin(s\sqrt B)}{\sqrt B}D,\qquad
 -\tfrac12\sqrt B\sin(s\sqrt B)x+\cos(s\sqrt B)D,
\]
where the quotient at the origin is understood by continuity. In particular, for $|s|\le |t|$, the coefficients of $x(s)$, as a linear combination of the components of $x$ and $D$, are $O(L)$, while those of $D(s)$ and $J_\mu x(s)$ are $O(1)$. For the last assertion, it suffices to observe that
\[
 \left|J_\mu\frac{\sin(s\sqrt B)}{\sqrt B}\xi\right|
 =|\sin(s\sqrt B)\xi|\le|\xi|,\qquad \forall\,\xi\in\R^n.
\]
By unitarity, $\|(v\cdot x)^k U_\mu(t)g_\mu\|_2=\|(v\cdot x(-t))^kg_\mu\|_2$. Expanding the latter product, keeping the order of the factors, we obtain the desired bound $C_kL^k$ by the above observation on $g_\mu$.

To show \eqref{plane}, we choose for $P$ a plane on which $J_{\omega_0}$ acts by a rotation through a right angle followed by multiplication by $\|J_{\omega_0}\|_{\rm op}$. It follows from \eqref{first} that for any unit vector $v\in P$ there exists a vector $u$ such that $v=J_{\omega_0}^*u$ and $|u|\le C_n$. Writing
\[
 v\cdot x(s)=|\mu|^{-1}u\cdot J_\mu x(s)
       +u\cdot\big(J_{\omega_0}-|\mu|^{-1}J_\mu\big)x(s)
\]
and noticing that $\|J_{\omega_0}-J_\mu/|\mu|\|\lesssim\delta$, we obtain \eqref{plane} by the same argument. We point out that the choice of $P$ is made only at $\omega_0$.

\paragraph{Step 2. Differentiation w.r.t.\ a parameter.}
Let $H(a)$ be a smooth one-parameter family of the above quadratic Hamiltonians and $g(a)$ a smooth family of Schwartz functions. For the sake of simplicity, we write $U(s)=U_a(s)=e^{isH(a)}$. By successive applications of Duhamel's formula, the $k$th derivative of $U_a(t)g(a)$ w.r.t.\ $a$ is a linear combination, with coefficients bounded in terms of $k$, of expressions of the form
\[
 U(t)\int_{0<s_1<\cdots<s_p<|t|}
 V_{j_p}(s_p)\cdots V_{j_1}(s_1)g^{(l)}(a)\,ds,
 \qquad l+\sum j_i=k,\quad j_i\ge1 ,
\]
where $\sigma=\operatorname{sgn}t$ and $V_j(s)=U(-\sigma s)H^{(j)}(a)U(\sigma s)$. Here, as usual, the term with $p=0$ is $U(t)g^{(k)}(a)$.

For completeness, we give the justification of this differentiation. By Step~1 and unitarity, each Schwartz seminorm of $U_a(s)v$ is bounded by a finite sum of Schwartz seminorms of $v$, locally uniformly in $(s,a)$. In fact, we may use the equivalent family of seminorms $\|x^\alpha D^\beta v\|_2$ by Sobolev embedding. On the other hand, differentiating $U_{a+h}(t-s)U_a(s)v$ w.r.t.\ $s$ and integrating, we get, for $v\in\mathcal S(\R^n)$,
\[
 \frac{U_{a+h}(t)-U_a(t)}h v
 = i\int_0^t U_{a+h}(t-s)
     \frac{H(a+h)-H(a)}h U_a(s)v\,ds.
\]
As the right-hand side is locally bounded in each seminorm for $h$ near zero, we obtain first the continuity of $U_a(t)v$ w.r.t.\ $a$. Observing that the coefficients of the middle factor tend to those of $H'(a)$, we get the first derivative by dominated convergence. Repeating this argument, we obtain the above expression for the $k$th derivative.

\paragraph{Step 3. Proof of \eqref{deriv}.}
Let us fix $\mu$ and $V=V_i$. The key point is to make use of the two skew-symmetric matrices $S$ and $T$ in \eqref{physical} before taking derivatives. More precisely, keeping $S,T,C$ fixed at $\mu$, we introduce along the line $\mu+aV$ the matrix
\[
 B(a)=e^{-aS}(J_\mu+aJ_V)e^{-aT}.
\]
Here $B(a)$ denotes the matrix in the potential before taking its squared norm. Clearly, its derivatives of any given order are uniformly bounded for $a$ near zero. Moreover, by \eqref{physical},
\[
 B(0)=J_\mu,\qquad B'(0)=C J_\mu+E_0 .
\]
Since the two exponentials are orthogonal, the operator $-\Delta+|B(a)x|^2/4$ is obtained from $H_{\mu+aV}$ by the change of variables $x\mapsto e^{-aT}x$. The same change of variables applies to the heat kernel with pole at the origin. In particular, no regularity of the choice of $S,T,C$ w.r.t.\ $\mu$ is required.

We apply Step~2 to this new family at $a=0$. Recall that $|E_0|\lesssim R^{-1}$. It follows from Step~1 and the expression of $B'(0)$ that the coefficients of $B^{(j)}(0)x(s)$, for $|s|\le |t|$, are bounded respectively by
\[
 C,\qquad C M,\qquad C_j L \quad (j=0,\ j=1,\ j\ge2).
\]
Taking the $j$th derivative of $|B(a)x|^2/4$ w.r.t.\ $a$ at zero and conjugating as in Step~2, we get a sum of products of two such factors whose orders add up to $j$. We claim that for $j\ge1$ the coefficients of these products are bounded by $C_j L^{j-1} M^2$. Indeed, when $j=1$ the orders are $0$ and $1$, and when $j=2$ they are $0$ and $2$, or $1$ and $1$, up to a permutation. For $j\ge3$ the assertion follows immediately from the above bounds. Also, by Mehler's formula applied to $B(a)^TB(a)$, all the derivatives of the transformed heat kernel at time one are uniformly bounded in $\mathcal S(\R^n)$.

Inserting these estimates into the expression obtained in Step~2 and using the fact that the volume of the simplex of integration is bounded by $L^p$, we see that the $L^2$ norm of each term is bounded, up to a constant, by
\[
 L^{p+\sum_{\nu=1}^p(j_\nu-1)} M^{2p}
 = L^{k-l} M^{2p}.
\]
It remains to invert the change of variables. If $j$ of the $k$ derivatives fall on this change of variables, we obtain a sum of products containing at most $j$ multiplications by spatial coordinates and $j$ differentiations, with bounded coefficients. Moving these products past $U(t)$ by Step~1 introduces a factor at most $C_jL^j$. Applying the preceding estimate with $k$ replaced by $k-j$ and using Leibniz's rule, we conclude that \eqref{deriv} holds. This finishes the proof of the lemma.
\end{proof}

\section{Proof of Theorem~\ref{thm}}\label{sum}
\subsection{A decomposition of the multiplier}
We now turn to the proof of \eqref{weighted}. We may assume for the moment that $F$ is smooth and supported in $I$. Recall that on a direct product the sub-Laplacian is the sum of the sub-Laplacians on the factors. Accordingly, we shall decompose $F$ w.r.t.\ a single spectral variable, whereas the decompositions w.r.t.\ the central Fourier variables will be made separately on each factor.

More precisely, let $\{P_R\}_{R\ge2}$ be a smooth inhomogeneous dyadic partition in the Fourier variable $t$ dual to $\lambda$, where $R$ runs over the dyadic numbers. The first term includes a neighborhood of the origin and $\supp\widehat{P_Ru}\subset\{|t|\lesssim R\}$. We fix $\chi\in C_c^\infty(0,\infty)$ equal to one on a neighborhood of $I$, and put
\[
 u=e^\lambda F(\lambda),\quad B_R=\|P_Ru\|_2,\qquad
 F_R(\lambda)=e^{-\lambda}\chi(\lambda)P_Ru(\lambda).
\]
Clearly, $F=\sum_R F_R$, $\|F_R\|_2\lesssim B_R$ and
$\sum_R R^{2s}B_R^2\lesssim_{s,I}\|F\|_{H^s}^2$. Moreover, writing $\widehat{\chi P_Ru}$ as a convolution and applying the Cauchy--Schwarz inequality to $\widehat{P_Ru}$, we get for all $k\ge0$
\begin{equation}\label{time}
 \int |\widehat{\chi P_Ru}(t)|(1+|t|/R)^k\,dt
 \lesssim_k R^{1/2}B_R .
\end{equation}
In the sequel we shall use \eqref{time} only for the estimates of the moments of high order. For the $L^2$ norm of the kernel itself, Lemma~\ref{mass} allows us to avoid the factor $R^{1/2}$.

\subsection{Weighted \texorpdfstring{$L^2$}{L2} estimates for the localized kernels}
Let $n_i$ and $m_i$ denote the dimensions of the first and second layers of the $i$th factor, respectively. It follows from \eqref{osc} and the observation following it that it suffices to consider $|\mu_i|\lesssim C_{\supp\chi}$ for $m_i>0$. In each such factor, we take a smooth partition into a ball centered at the origin of radius comparable to $R^{-1}$ and dyadic annuli $|\mu_i|\sim\rho$ with $\rho\ge R^{-1}$. On each annulus we use the decomposition given in Sections~\ref{angularsec} and~\ref{sec:area}. There is no such decomposition for a Euclidean factor. We shall first describe the corresponding lengths in a single factor, omitting the index $i$ whenever there is no ambiguity.

For a piece $B$ in one of the annuli, we put $q=m_i-1$ and $D_0(B)=\rho^{m_i/2}\ell^{q/2}$. In the case $m_i=1$, we set $\ell=1$ and consider the two half-lines separately. By the chain rule, the derivatives of order $j$ of the cut-off (including the radial and the coordinate cut-offs) w.r.t.\ any $Z_l$ are $O_j(\ell^{-j})\lesssim_j(R/\tau)^j$. We choose orthonormal coordinates in the first layer with the first two vectors spanning $P$ in \eqref{plane}, and use the coordinates $z\cdot u_l$ in the second layer. To these coordinates we associate, respectively, the lengths
\begin{equation}\label{sizes}
 \underbrace{R\delta,R\delta}_{\text{two-plane}},\qquad
 \underbrace{R,\ldots,R}_{n_i-2},\qquad
 \left(\frac{R a_l}{\rho\tau}\right)_{0\le l\le q}.
\end{equation}
In the ball about the origin we take $D_0(B)=R^{-m_i/2}$, with lengths $R$ in the first layer and $R^2$ in the second one. For a Euclidean factor we put $D_0(B)=1$ and take all lengths equal to $R$. In all cases we denote by $V(B)$ the product of the corresponding lengths.

Now let $\mathbf B=(B_i)_i$ be an element of the product decomposition. We set $V=\prod_i V(B_i)$, $D_0=\prod_i D_0(B_i)$, and denote by $W$ the sum of one and the absolute values of the above coordinates divided by their respective lengths. Let $K_{\mathbf B}$ be obtained from $K_{F_R}$ by multiplying its partial Fourier transform w.r.t.\ the second layer by the product of the cut-offs associated with the $B_i$. We claim that
\begin{equation}\label{two}
 \|K_{\mathbf B}\|_2\lesssim D_0 B_R,\qquad
 \|W^N K_{\mathbf B}\|_2\lesssim_N D_0 R^{1/2} B_R .
\end{equation}
Indeed, let $\mathcal P$ be the product of slight enlargements of the supports of these cut-offs. Recalling the definition of $\mathcal P^*$ in Lemma~\ref{mass}, we have $|\mathcal P^*|\lesssim D_0^2$, since the dilation preserves the angular variables and changes the radii by at most a factor of two. Thus the first estimate in \eqref{two} follows from \eqref{massint} and Plancherel's formula.

To show the second estimate in \eqref{two}, it suffices to consider the $N$th power of each normalized coordinate separately. Observe that, up to a power of $i$, multiplication by the $N$th power of a normalized coordinate in the second layer amounts on the Fourier side to applying $(\tau/R)^N Z_l^N$ on an annulus and $R^{-N}Z_l^N$ on the ball about the origin. As for the first two coordinates in \eqref{sizes}, we shall use $\rho^{-1}\lesssim R\delta$ together with \eqref{plane}. By the Fourier inversion formula in $\lambda$, we have, up to a normalization constant,
\[
 F_R(H_\mu)\delta_0=\int \widehat{\chi P_Ru}(t)
 \bigotimes_i \left(e^{itH_{\mu_i}}e^{-H_{\mu_i}}\delta_0\right)\,dt ,
\]
where for a Euclidean factor we take $H_{\mu_i}$ to be the ordinary positive Laplacian. Notice that each of the above moments involves only one factor, to which we apply Lemma~\ref{evol} and the estimates for the derivatives of the cut-off. In the Euclidean case it suffices to put $J=0$ in Step~1 of the proof of Lemma~\ref{evol}. For all the remaining factors the $L^2$ norms are uniformly bounded by unitarity and the estimates for $g_{\mu_i}$. Hence the $L^2_x$ norm of the integrand, after taking any one of the normalized moments, is bounded by $C_N|\widehat{\chi P_Ru}(t)|(1+|t|/R)^{3N}$. Using \eqref{time} and then integrating the square of the resulting bound over a set of measure $O(D_0^2)$ in the $\mu$-space, we obtain the second estimate in \eqref{two}.

\subsection{Summation over the caps and proof of the weighted estimate}
Let $0<\alpha<1$, $b>d/2+\alpha$ and $N>b$. Recall that $a_l\lesssim\delta^{-1}\lesssim R\rho$, so that the lengths corresponding to the second layer are at most $C R^2/\tau$. As the norms of the changes of coordinates and of their inverses are uniformly bounded, we obtain by \eqref{first} that $1+|g|\lesssim R\tau^{-1/2}W$. Thus, using the Cauchy--Schwarz inequality and interpolating the two estimates in \eqref{two}, we get
\begin{equation}\label{onepatch}
 \|(1+|g|)^\alpha K_{\mathbf B}\|_1
 \lesssim_N R^{\alpha+b/(2N)}\tau^{-\alpha/2} V^{1/2}D_0 B_R .
\end{equation}
Here we have used the fact that $\int W^{-2(b-\alpha)}\lesssim V$, which follows by a change of variables since the absolute value of the coordinate determinant is one and $2(b-\alpha)>d$. Notice in particular that the factor $R^{1/2}$ in the second estimate of \eqref{two} gives rise only to $R^{b/(2N)}$ in \eqref{onepatch}.

In order to sum \eqref{onepatch} over $\mathbf B$, it remains to estimate $\sum_{\mathbf B} V^{1/2}D_0$, which is the product of the corresponding sums over the individual factors. We put $d_i=n_i+m_i$. For the ball about the origin or for a Euclidean factor, we have $V(B)^{1/2}D_0(B)=R^{d_i/2}$. On an annulus, it follows from \eqref{sizes} that
\[
 V(B)^{1/2}D_0(B)=R^{d_i/2}\tau^{-m_i/2}\delta\,\ell^{q/2}D_B^{1/2}.
\]
When $q=m_i-1\ge1$, applying the Cauchy--Schwarz inequality to the sum over $B$ of a given size and using \eqref{count} and \eqref{sumdet}, we deduce that
\begin{align}
 \sum_{B\text{ at }\delta}\delta\,\ell^{q/2}D_B^{1/2}
 &\le \delta\,\ell^{q/2}
 (\#\{B\})^{1/2}\left(\sum_B D_B\right)^{1/2}\notag\\
 &\lesssim \tau^{-q/2}\delta^{(3-q)/2}(1+\log R)^{q/2}.
 \label{capcost}
\end{align}
We point out that the exponent of $\delta$ in the last inequality equals $(4-m_i)/2$. Hence it is positive for $m_i=2,3$ and vanishes for $m_i=4$. For $m_i=1$ we have only two half-lines to consider, while for $m_i>4$ the inequality $\delta\gtrsim R^{-1}$ gives $\delta^{(4-m_i)/2}\lesssim R^{(m_i-4)/2}$. Since for each factor there are at most $O(1+\log R)$ choices of $\rho$ and, for a given $\rho$, at most $O(1+\log R)$ choices of $\delta$, we obtain, by observing that $\sum_i (m_i+(m_i-1)_+)/2\le m$,
\[
 \sum_{\mathbf B}V^{1/2}D_0\lesssim
 R^{s_{\rm prod}}\tau^{-m}(1+\log R)^{3d}.
\]
Combining this with \eqref{onepatch} and recalling that $\tau=R^{-\varepsilon}$, we have by the triangle inequality
\begin{equation}\label{dyad}
 \|(1+|g|)^\alpha K_{F_R}\|_1
 \lesssim R^{s_{\rm prod}+\alpha+b/(2N)+\varepsilon(m+\alpha/2)}
 (1+\log R)^{3d}B_R.
\end{equation}
Since $s>s_{\rm prod}$, we may choose first $\alpha>0$ sufficiently small, then $b>d/2+\alpha$ and $N$ sufficiently large compared with $b$, and finally $\varepsilon>0$ sufficiently small, so that the exponent of $R$ in \eqref{dyad} is strictly less than $s$. We take $K>1/\varepsilon$ as in Section~\ref{sec:area}. Summing \eqref{dyad} in $R$ by the Cauchy--Schwarz inequality, we get \eqref{weighted} for smooth $F$.

For the general case, we approximate $F$ in $H^s$ by smooth functions supported in a slightly larger compact subinterval of $(0,+\infty)$. The corresponding kernels converge in the weighted $L^1$ space by what we have just proved. Moreover, the operators converge in the $L^2$ operator norm by Sobolev embedding, taking the continuous representatives. The assertion for bounded Borel multipliers follows from the absolute continuity established after Lemma~\ref{mass}. We remark that for a given $d$ there are only finitely many possible lists of dimensions of the nontrivial factors. Hence the constants in \eqref{weighted} may be taken independent of this choice.

\subsection{The weak type \texorpdfstring{$(1,1)$}{(1,1)} estimate}
For the reader's convenience, we give the details of the passage from \eqref{weighted} to the weak type $(1,1)$ estimate, paying particular attention to the uniformity of the constants. Let $\{\psi(2^{-2j}\lambda)\}_{j\in\mathbb Z}$ be a smooth partition of unity on $(0,+\infty)$, with $\psi\in C_c^\infty(0,+\infty)$, and put $M=\mathcal S_s(F)$. Covering $\supp\psi$ by finitely many dilates of an interval on which $\eta$ does not vanish, we obtain $\|\psi F(2^{2j}\cdot)\|_{H^s}\lesssim M$. In particular, $\|F\|_{L^\infty(0,\infty)}\lesssim M$ in the essential sense. Denoting by $K_j$ the kernel of $\psi(2^{-2j}\cL)F(\cL)$, we get from \eqref{weighted} and the dilation property that
\[
 \|K_j\|_1\lesssim M,\qquad
 \int_{|g|>r}|K_j(g)|\,dg\lesssim M(2^jr)^{-\alpha}.
\]

Let $\varphi\in C_c^\infty(0,+\infty)$ be fixed and equal to one on $\supp\psi$. We claim that the $L^1$ norms of the right-invariant horizontal derivatives of $K_\varphi$ are uniformly bounded. Indeed, $G$ is the quotient of the free step-two Carnot group with $n$ generators by a central subgroup. Denote by $\pi$ the quotient mapping which preserves the horizontal generators. Then $K_\varphi$ is the image under $\pi$ of the corresponding Schwartz kernel on the free group (cf. \cite{H}). To see this, it suffices to take the partial Fourier transform w.r.t.\ the second layer. The image under $\pi$ amounts to restriction to $\pi^*\mu$ on the Fourier side, and $J^{\rm free}_{\pi^*\mu}=J_\mu$ in \eqref{osc}, which holds pointwise by continuity. As the image under $\pi$ commutes with the corresponding right-invariant derivatives in the sense of distributions and decreases the total variation, the claim follows immediately, since there are only finitely many choices of $n$ for fixed $d$.

Recalling our convention $F(\cL)h=h*K_F$, we have $K_j=K_{\varphi(2^{-2j}\cL)}*K_j$. Integrating the first factor along horizontal curves and using the dilation property once more, we get
\[
 \|K_j(h^{-1}\cdot)-K_j\|_1\lesssim M\,2^j|h|.
\]
For $2^j|h|\le1$ we sum this estimate in $j$. For the remaining $j$, we integrate over $|g|>2|h|$ and apply the preceding tail estimate, observing that $|h^{-1}g|>|h|$ there. Consequently, for every finite subset $J$ of $\mathbb Z$ we have
\[
 \int_{|g|>2|h|}\left|\sum_{j\in J}
       \big(K_j(h^{-1}g)-K_j(g)\big)\right|\,dg\lesssim M.
\]
Furthermore, the $L^2$ operator norm of the corresponding sum is bounded by $CM$, by finite overlap and the absolute continuity of the spectral resolution.

To finish the proof, we may suppose that $M=1$ by homogeneity. We apply the Calder\'on--Zygmund decomposition at height $\lambda>0$ to $f\in L^1\cap L^2$ (cf. \cite{FS}). The square of the $L^2$ norm of the good part is bounded by $C\lambda\|f\|_1$. The bad parts have integral zero and the sum of their $L^1$ norms is bounded by $C\|f\|_1$. Moreover, if we double the radii of the supporting balls, their union has measure at most $C\|f\|_1/\lambda$. The constants in this decomposition depend only on the doubling constant, which is $2^Q$ in our setting. For the good part we apply Chebyshev's inequality. Outside the doubled balls, subtracting the value of the kernel at the center of each ball in the integration variable, we obtain the desired estimate for the bad parts by the above H\"ormander condition. This proves the weak type $(1,1)$ estimate uniformly in $J$. Passing to the limit by $L^2$ convergence and choosing a subsequence converging almost everywhere, we obtain the assertion on $L^1\cap L^2$, hence on $L^1$ by density. Finally, interpolation and duality, applying the same argument to $\overline F$, give the strong $L^p$ estimates for $1<p<\infty$. This completes the proof of Theorem~\ref{thm}.

\section{Proof of Theorem~\ref{alllower}}\label{anylower}
Recall that in Theorem~\ref{lower} we have chosen $f$ independent of $R$, whereas the multiplier $F_R$ is given by \eqref{mult}. In the present section, we shall consider the half-wave propagator itself, with a suitable spectral localization. Moreover, by allowing the function on the additional factor $H$ to depend on $R$, we shall get \eqref{genweak} without the logarithmic loss in \eqref{weaklow}. In what follows, $H$ is a step-two Carnot group or a Euclidean space, possibly reduced to a point.

\subsection{A preliminary lemma concerning the Schr\"odinger equation}
In the sequel, we put $D:=\dim H$ and $h:=R^{-1}$. By means of the dilation on $H$ alone, we may replace the sub-Laplacian on the product by
\[
   \mathcal A_h:=\mathcal L_0+h^2\mathcal L_H,
\]
where $\mathcal L_0$ denotes the sum of the sub-Laplacians on the quaternionic factors. In fact, both norms in the quotient defining the $L^p$ operator norm acquire the same factor under this change of variables. The same observation applies to the weak type $(1,1)$ estimate. As usual, we identify $H$ with $\R^D$ via the exponential map and use Lebesgue measure as Haar measure. Let $Y_j$ denote the left-invariant vector fields associated with an orthonormal basis of the first layer of $H$.

We shall need the following lemma in which the dependence of the phase on $t$ is of particular importance.

\begin{lemma}\label{packet}
Let $M>0$ be given. Then there exist a family of functions $v_h$ on $H$ satisfying $\|v_h\|_p\lesssim h^{-D/p'}$ for $1\le p\le2$, a point $y_*\in H$ and a smooth real-valued function $P_*$ defined in a neighborhood of $y_*$, such that $P_*(y_*)\ge0$ can be taken arbitrarily small and, for $(t,y)$ in a neighborhood of $(1,y_*)$, we have
\begin{equation}\label{packetform}
 e^{ith\mathcal L_H}v_h(y)
 = h^{-D/2} e^{-iP_*(y)/(th)}c_h(t,y)+E_h(t,y).
\end{equation}
Here $c_h$ converges, together with its derivatives of any given order, to a smooth function which does not vanish near $(1,y_*)$. Furthermore, $\|E_h(t,\cdot)\|_{L^2(U)}=O(h^M)$ uniformly for $t$ close to $1$, where $U$ is a fixed neighborhood of $y_*$.
\end{lemma}
\begin{proof}
The case where $H$ is reduced to a point is clear by setting $v_h=c_h=1$ and $P_*=E_h=0$. Suppose in the sequel that $D\ge1$. We set
\[
 P(y,\eta):=\sum_j\langle\eta,Y_j(y)\rangle^2,
\]
and denote by $(X(t;y_0,\eta),\Xi(t;y_0,\eta))$ the Hamiltonian flow of $-P$ starting from $(y_0,\eta)$. Notice that the coefficients of the $Y_j$ are real analytic. Hence by \cite[Lemma~4.8]{MMNG} and left invariance, we can choose $\eta_*$ arbitrarily close to $0$ such that $\partial_\eta X(1;0,\eta_*)$ is invertible. Here the change of sign of the Hamiltonian amounts to replacing the initial covector by its opposite in the formula for $X$. We put $y_*:=X(1;0,\eta_*)$.

Observe that, as $\eta$ tends to $0$, the mapping $y_0\mapsto X(t;y_0,\eta)$ converges to the identity in $C^1$ on a fixed small ball, uniformly for $0\le t\le2$. Therefore, restricting ourselves to a smaller ball if necessary, we can define $S$ by
\[
 S(t,X(t;y_0,\eta),\eta)=y_0\cdot\eta-tP(y_0,\eta).
\]
Indeed, it follows from the homogeneity of $P$ w.r.t.\ the second variable and the conservation of energy that $\Xi\cdot\dot X+P(X,\Xi)=-P(y_0,\eta)$. Thus the first variation formula yields
\[
 S_t=P(y,S_y),\qquad S_\eta=y_0,\qquad S_y=\Xi.
\]
In particular, $S_{\eta\eta}=-(X_{y_0})^{-1}X_\eta$ is invertible at $(1,y_*,\eta_*)$. Let $\eta_1(y)$ be the local solution of $X(1;0,\eta_1(y))=y$ with $\eta_1(y_*)=\eta_*$. Since $X(t;0,\eta)=X(1;0,t\eta)$, we see that, for $(t,y)$ close to $(1,y_*)$, the critical point of $S(t,y,\cdot)$ near $\eta_*$ and the corresponding critical value are respectively
\[
 \frac{\eta_1(y)}{t},\qquad -\frac{P_*(y)}t,\qquad
 \mbox{where}\quad P_*(y):=P(0,\eta_1(y)).
\]

Now let $b$ be a smooth function supported in a sufficiently small neighborhood of $\eta_*$ with $b(\eta_*)>0$, and $\chi_0$ a smooth function supported in the smaller ball above and equal to $1$ near $0$. We set
\[
 v_h(y)=(2\pi h)^{-D}\chi_0(y)\int e^{iy\cdot\eta/h}b(\eta)\,d\eta.
\]
Then a change of variables gives immediately the required estimate for $\|v_h\|_p$. To study $e^{ith\mathcal L_H}v_h$, we consider, for some sufficiently large $J\in\mathbb N$,
\[
 u_h(t,y)=(2\pi h)^{-D}\int e^{iS(t,y,\eta)/h}
                  \sum_{\ell=0}^J h^\ell a_\ell(t,y,\eta)\,d\eta .
\]
More precisely, setting
\[
 \mathcal T:=\partial_t-2\sum_j(Y_j S)Y_j-\sum_j Y_j^2S,
\]
we determine the $a_\ell$ successively by
\[
 \begin{aligned}
 \mathcal T a_0&=0, &a_0(0,y,\eta)&=\chi_0(y)b(\eta),\\
 \mathcal T a_\ell&=i\mathcal L_H a_{\ell-1}, &a_\ell(0,y,\eta)&=0,\qquad 1\le\ell\le J .
 \end{aligned}
\]
These are linear ordinary differential equations along the above trajectories. By taking the supports of $\chi_0$ and $b$ sufficiently small, all the $a_\ell$ are supported in the region where $S$ is defined and can be extended by zero. Moreover, $a_0$ does not vanish along the trajectory starting from $(0,\eta_*)$. Using the equation for $S$, a direct computation gives
\[
 \|(\partial_t-ih\mathcal L_H)u_h\|_2=O(h^{J+1-D}),\qquad 0\le t\le2,
\]
where we have estimated the integral in $\eta$ by its absolute integral. Since $u_h(0,\cdot)=v_h$, it follows from Duhamel's formula and the unitarity of $e^{ith\mathcal L_H}$ that $\|e^{ith\mathcal L_H}v_h-u_h(t,\cdot)\|_2=O(h^{J+1-D})$. We choose $J$ so that $J+1-D\ge M$.

It remains to apply the method of stationary phase w.r.t.\ $\eta$. In fact, by our choice of the neighborhoods, the only critical point on the support is $\eta_1(y)/t$, where the Hessian is uniformly non-degenerate. Hence, putting
\[
 c_h(t,y):=h^{D/2}e^{iP_*(y)/(th)}u_h(t,y),
\]
we get \eqref{packetform} with the desired properties of $c_h$. Here the estimates for the derivatives follow as well by applying the Morse lemma with parameters near the critical point and integrating by parts away from it.
\end{proof}

\subsection{Choice of the multiplier and the test function}
We denote by $f_0$ the function given by \eqref{input} with the factor $H$ omitted. Notice that in the case $j_i=4$ the variable $\theta_i$ belongs to $S^0$ equipped with the counting measure, and $j_i-4=0$ in \eqref{density}. Accordingly, the corresponding spherical integral in the proof of Proposition~\ref{sup} is simply the sum of two terms. For convenience, we put
\[
 D_\Omega=\sum_i(j_i-2),\quad
 \Gamma_0=\sum_i j_i-(k-1)/2,\qquad \Gamma=\Gamma_0+D/2.
\]
With $r_i,b_i,s_i,A_i,C_i$ as in Section~\ref{counter}, we fix a sufficiently small $s_0>0$ and set
\[
 E=1+\frac{s_0^2}{4\sin^2s_0}+P_*(y_*),\qquad
 F_R(\lambda)=\psi(\lambda)e^{2iR\sqrt{E\lambda}}.
\]
Here and in the sequel, $\psi$ is a real-valued function in $C_c^\infty((1/2,2))$ supported in a sufficiently small neighborhood of $E$ with $\psi(E)>0$. This is possible since $P_*(y_*)$ can be taken arbitrarily small. Let $\chi$ be a smooth cut-off supported near $1$ and equal to $1$ in a neighborhood of $\{\sqrt{E/\lambda}:\lambda\in\supp\psi\}$. We claim that for any $N$, uniformly in $\lambda\in\R$,
\begin{align}
 F_R(\lambda)&=M_R(\lambda)+O_N(R^{-N}),\qquad
 M_R(\lambda)=\sqrt R\int e^{iR(t\lambda+E/t)}h_R(t)\,dt,\label{exacttime}\\
 h_R(t)&=\frac{\chi(t)\sqrt R}{\pi}\int_0^\infty
                  v\psi(v^2)e^{-iRt(v-\sqrt E/t)^2}\,dv .\notag
\end{align}
In fact, using the Fourier inversion formula w.r.t.\ $\lambda$ and writing the dual variable as $Rt$, we get
\[
 F_R(\lambda)=\frac{R}{2\pi}\int_{\R} e^{iRt\lambda}
 \int_0^\infty e^{iR(2\sqrt{E\lambda'}-t\lambda')}\psi(\lambda')\,d\lambda'\,dt .
\]
On the support of $(1-\chi(t))\psi(\lambda')$ we have $|\sqrt{E/\lambda'}-t|\gtrsim 1+|t|$. Hence repeated integration by parts w.r.t.\ $\lambda'$ gives the remainder in \eqref{exacttime}. For the other term, it suffices to make the change of variables $\lambda'=v^2$ and complete the square. Moreover, by the method of stationary phase, we have in $C^l$ for every fixed $l$,
\[
 h_R(t)=e^{-i\pi/4}\sqrt{E/\pi}\,\chi(t)t^{-3/2}\psi(E/t^2)+O_l(R^{-1}).
\]
In particular, the limit does not vanish in a neighborhood of $1$.

Let $H_R:=F_R(\mathcal A_h)(f_0\otimes v_h)$. We take the partial Fourier transform only w.r.t.\ the central variables of the quaternionic factors. In the integral expression for $M_R(\mathcal A_h)(f_0\otimes v_h)$, we replace $e^{ith\mathcal L_H}v_h$ on $U$ by the first term on the right-hand side of \eqref{packetform}, and denote the partial Fourier transform of the resulting function by $U_R^\circ$. By \eqref{exacttime}, Lemma~\ref{packet} and unitarity on the quaternionic factors, the $L^2$ norm of $\widehat H_R-U_R^\circ$ over $y\in U$ and all the other variables is bounded by
\[
 C_N R^{-N+D/2}+C_M R^{1/2-M}.
\]
In what follows, $M$ and $N$ are chosen sufficiently large depending on $D$ and $k$. As in \eqref{test}, we define $\widehat T_R:=a_R U_R^\circ$ on $U$ and extend it by zero elsewhere. Here $a_R$ is a cut-off in $(r,s,A,C,y)$ supported in a small neighborhood of $r_i=A_i=1/k$, $s_i=s_0$, $C_i=0$ and $y=y_*$. Recalling that $Rh^2=h$, we see that the phase $\Phi$ and the factor outside the integral in \eqref{phaseform} are now given respectively by
\begin{equation}\label{newphase}
 \Phi=t\sum_i r_i+\frac{E-P_*(y)}{t}
      -\frac14\sum_i A_i s_i\cot(ts_i),\qquad R^{1/2-k+D/2}.
\end{equation}
By the choice of $E$, at the above point with $t=1$ we have $\Phi_t=0$ and
\[
 \Phi_{tt}=2+\tfrac12s_0^2\csc^2s_0(1-s_0\cot s_0)\ge2 .
\]
Furthermore, the estimates for the Hessian w.r.t.\ $s$ and for the first derivatives $\Phi_{s_i}$ in \eqref{convex} remain valid. Therefore we can choose the support of $a_R$ so small that the critical point w.r.t.\ $t$ always lies in the neighborhood where both limiting amplitudes are nonzero.

\subsection{The strong type lower bound}
By \eqref{density}, the Jacobian corresponding to the change of central variables is comparable to $R^{-k}$. On the other hand, applying the method of stationary phase w.r.t.\ $t$ as in Section~\ref{counter}, we obtain $|\widehat T_R|\lesssim R^{-k+D/2}$ on the support of $a_R$, with the reverse inequality up to a constant in a smaller neighborhood. For fixed angles the volume in $(X_1,\ldots,X_k,y)$ is comparable to $R^{2k}$ in either neighborhood. This, together with the fact that the above $L^2$ error is $o(R^{(D-k)/2})$, yields as in \eqref{pair}
\begin{equation}\label{newpair}
 |\langle H_R,T_R\rangle|\gtrsim R^{D-k},\qquad
 \|T_R\|_2^2\sim R^{D-k}.
\end{equation}
To estimate $\|T_R\|_\infty$, we can repeat the proof of Proposition~\ref{sup}, with $w=s$ and $y$ regarded as a parameter. Indeed the argument for small central radii remains unchanged. In the remaining case, the angular integrations, the integration w.r.t.\ $s$ and finally that w.r.t.\ $t$ give respectively the factors $R^{-D_\Omega}$, $R^{-k/2}$ and $R^{-1}$. Consequently,
\begin{equation}\label{newinfty}
 \|T_R\|_\infty\lesssim
 R^{1/2-k+D/2-k-D_\Omega-k/2-1}=R^{D-k-\Gamma}.
\end{equation}
Combining \eqref{newpair} with \eqref{newinfty}, we get for $1\le p\le2$ that
\[
 \|T_R\|_{p'}\lesssim
 R^{D-k-\Gamma+(2\Gamma+k-D)/p'} .
\]
Hence \eqref{genstrong} follows from H\"older's inequality, the first estimate in \eqref{newpair} and the fact that $\|f_0\otimes v_h\|_p\lesssim R^{D/p'}$.

\subsection{The weak type lower bound}
We first show that $\|T_R\|_1\lesssim R^\Gamma$. To this end, for fixed $t$, we take a smooth partition of unity on the product of the spheres, subordinate to $O(R^{D_\Omega})$ caps of radius $R^{-1}$ with bounded overlap. As usual, the derivatives of order $l$ of the cut-offs are $O_l(R^l)$. On each cap, denoting by $(\omega_i^0,\theta_i^0)_{1\le i\le k}$ its center, we introduce the following linear coordinates in the frequency variables
\[
 \alpha_i=\omega_i^0\cdot u_i+\theta_i^0\cdot v_i,\quad
 \beta_i=R(\omega_i^0\cdot u_i-\theta_i^0\cdot v_i),\quad
 p_i=R(u_i^\perp,v_i^\perp).
\]
Here $u_i^\perp$ and $v_i^\perp$ denote the orthogonal projections onto $(\omega_i^0)^\perp$ and $(\theta_i^0)^\perp$, respectively. Notice that $(\alpha,\beta,p)$ varies in a fixed bounded set. By Taylor's formula, for any fixed $l$, we have
\[
 r_i=\alpha_i+O_{C^l}(R^{-2}),\qquad s_i=\beta_i+O_{C^l}(R^{-1}),
 \qquad (\omega_i,\theta_i)=(\omega_i^0,\theta_i^0)+O_{C^l}(R^{-1}).
\]
Hence the estimates following \eqref{phaseform} imply that all derivatives of the amplitude w.r.t.\ the new variables are uniformly bounded. Furthermore, the factor $e^{iRt\sum_i\alpha_i}$ only gives rise to a translation in the inverse Fourier transform. Omitting this factor, we see from \eqref{newphase} that, up to a term bounded in $C^l$, the part of the phase depending on the frequencies is $-\frac R4\sum_i A_i\beta_i\cot(t\beta_i)$.

It follows that, for fixed $X_i$, $y$ and $t$, the $L^1$ norm of the inverse Fourier transform w.r.t.\ the central frequencies, with the factor $R^{1/2-k+D/2}$ omitted, is $O(R^{k/2})$ on each cap. Indeed, this norm is invariant under a non-singular linear change of frequency variables. Denoting by $z'$ and $z''$ the dual variables of $(\alpha,p)$ and $\beta$, respectively, we obtain by Plancherel's formula and the above derivative estimates that the $L^2$ norm of this inverse transform multiplied by $(1+|z'|+|z''|/R)^N$ is bounded. It suffices then to use the Cauchy--Schwarz inequality, since the $L^2$ norm of the reciprocal weight is $O(R^{k/2})$ for $2N>\sum_i j_i$.

Observe also that $|P_i^0 X_i|\lesssim1$, where $P_i^0$ denotes the projection corresponding to $(\omega_i^0,\theta_i^0)$. In fact, $\|P_i-P_i^0\|\lesssim R^{-1}$ and $|X_i|\lesssim R$. Hence, for each cap, the volume of the union of the supports in $(X_1,\ldots,X_k,y)$ is $O(R^{2k})$. Integrating w.r.t.\ $t$ and summing up over all the caps, we get
\[
 \|T_R\|_1\lesssim R^{1/2-k+D/2}R^{D_\Omega+2k+k/2}=R^\Gamma .
\]

Next, let $S:=\{x:|X_i|\ge cR\text{ for every }i\}$, where $c>0$ is chosen so small that $T_R$ vanishes outside $S$ in the horizontal variables. We claim that
\begin{equation}\label{nearL2}
 \|\mathbf1_S H_R\|_2\lesssim R^{(D-k)/2}.
\end{equation}
In fact, let $H_\mu$ be the harmonic oscillator corresponding to the quaternionic factors. Recalling the invariance of $f_0$ in \eqref{mag}, we can write $F_R(H_\mu+h^2\cL_H)$ on these functions as the product of $e^{-H_\mu}\otimes I$ and a uniformly bounded operator on $L^2$, by the joint spectral theorem and the support condition on $\psi$. Moreover, for $\mu$ in the fixed compact support of $\widehat f_0$,
\[
 \|(1+|J_\mu x|)^N e^{-H_\mu}\|_{2\to2}\lesssim_N1,
 \qquad x=(X_1,\ldots,X_k).
\]
Indeed, this follows from Schur's test and the estimate $C\exp(-c|x-x'|^2-c|J_\mu(x+x')|^2)$ for the Mehler kernel at time $1$. On $S$ we have $|J_\mu x|\gtrsim R\sum_i|b_i|$. Thus, using the uniform boundedness of $\|\widehat f_0(\cdot,\mu)\|_2$ and integrating $(1+R\sum_i|b_i|)^{-2N}$ w.r.t.\ $b_1,\ldots,b_k$, we gain a factor $O(R^{-k})$ provided $2N>k$. This, together with $\|v_h\|_2^2\lesssim R^D$, proves \eqref{nearL2}.

Finally, setting $\mathcal E:=\{|H_R|>c_1R^{D-k-\Gamma}\}$, we have
\[
 \int_{\mathcal E^c}|H_RT_R|\le c_1R^{D-k-\Gamma}\|T_R\|_1\lesssim c_1R^{D-k}.
\]
Taking $c_1>0$ sufficiently small, we deduce from \eqref{newpair}, \eqref{newinfty} and \eqref{nearL2} that
\[
 R^{D-k}\lesssim \|\mathbf1_S H_R\|_2\|T_R\|_\infty|\mathcal E|^{1/2},
 \qquad |\mathcal E|\gtrsim R^{2\Gamma+k-D}.
\]
Consequently $\|H_R\|_{1,\infty}\gtrsim R^\Gamma$. Since $\|f_0\otimes v_h\|_1\lesssim1$, this establishes \eqref{genweak}. The estimate $\mathcal S_s(F_R)\lesssim_s R^s$ follows immediately by differentiation and interpolation. Taking $p=1$ in \eqref{genstrong} gives the required lower bound for $\varsigma_{\rm w}$ and completes the proof of Theorem~\ref{alllower}.

\section{Proof of Theorem~\ref{wavefour} and some of its consequences}\label{waveclass}
In this section, we restrict our attention first to a step-two Carnot group with $\dim V_1=4$ and $4\le m=\dim V_2\le6$. Recall that in the proof of \eqref{newinfty}, the factor $R^{-D_\Omega}$ comes from the integrations over the spheres. In the present situation the corresponding surface may have vanishing curvature in some directions. To overcome this difficulty, we shall make use of the restriction on $X$ in the definition of the test function. Let us first illustrate this point by considering the simplest case.

\subsection{An example with a four-dimensional second layer}
Recall that on $\G_4$ the second angular variable $\theta$ takes only two values, say $\pm\theta_0$. By the multiplicativity of the quaternionic norm we have, for any $X\ne0$,
\[
 2|P X|=|X|\,|\omega+X\theta X^{-1}|.
\]
In fact, this follows from $2PX=X-\omega X\theta$ by multiplying on the right successively by $X^{-1}$ and $X\theta X^{-1}$. Hence, if $|X|\sim R$ and $|PX|\lesssim1$, then $\omega$ belongs to a spherical cap of area $O(R^{-2})$ for each $\theta$. This gives exactly the desired factor in \eqref{newinfty} when $k=1$, $j_1=4$ and $H$ is trivial. For $m>4$ the number of angular variables is $m-2>2$, and we shall also have to take into account the oscillation of the exponential in these variables.

\subsection{A geometric lemma}
Identifying the first layer isometrically with $\HH$ and using the linear isomorphism $(u,v)\mapsto L_u+R_v$ onto $\mathfrak{so}(4)$, we can regard the dual of the second layer as an $m$-dimensional subspace $W$ of $\mathfrak{so}(4)$. We use the corresponding central coordinates and denote by $J_\mu$ the matrix associated with $\mu\in W$. Let
\[
 q(\mu)=|u|^2-|v|^2,\qquad r(\mu)=|u|+|v|,\qquad b(\mu)=|u|-|v|.
\]
Notice that $q$ is a non-degenerate quadratic form of signature $(3,3)$ on $\mathfrak{so}(4)$, and $\det J_\mu=q(\mu)^2$. For $\mu\ne0$ satisfying $q(\mu)=0$, $J_\mu$ has rank two. Furthermore, $r$, $b$ and the projection $P$ corresponding to $r$ in Section~\ref{counter} are smooth in a neighborhood of such a point, on both sides of the cone. We point out that the restriction of $q$ to $W$ may be degenerate. The following lemma is crucial for our purpose.

\begin{lemma}\label{incidence}
There exist a unit vector $X_0\in V_1$ and a regular point $w_0$ of $\{w\in W:q(w)=0,\ r(w)=1\}$ with $J_{w_0}X_0=0$ such that the following holds. Let $w=w(\vartheta)$ be a local parametrization of this surface near $w_0$, with $\vartheta\in\R^l$, $l=m-2$, and $e_0$ a unit normal in $W$ to the cone $q=0$ at $w_0$. Then, in a sufficiently small neighborhood of $\vartheta_0$, $w(\vartheta_0)=w_0$, the mapping
\[
  \vartheta\longmapsto
  \left(\nabla_\vartheta\langle e,w(\vartheta)\rangle,\ P(w(\vartheta))x\right)
\]
is bi-Lipschitz uniformly for all unit vectors $x$ and $e$ sufficiently close to $X_0$ and $\{\pm e_0\}$, respectively. In particular, for any $N>l$ and $A>0$, we have
\begin{equation}\label{incarea}
 \int_{\{|P(w)x|\le A/R\}}
 \left(1+R|\nabla_\vartheta\langle e,w(\vartheta)\rangle|\right)^{-N}\,d\vartheta
 \lesssim_{N,A} R^{-l}.
\end{equation}
\end{lemma}
\begin{proof}
Let $\mathcal D$ denote the radical of $q|_W$. Since $q$ is non-degenerate on the ambient space, we have $\dim\mathcal D\le6-m\le2$. Thus the union of the kernels of $J_D$, $0\ne D\in\mathcal D$, has dimension at most three. Indeed, it suffices to restrict $D$ to the unit sphere of $\mathcal D$ and to observe that each kernel has dimension two. Here we have used the usual dimension estimate for semialgebraic sets (cf. \cite{BCR}).

We claim that we can choose a unit vector $X_0$ outside the above union in such a way that the mapping $W\ni\mu\mapsto J_\mu X_0\in X_0^\perp$ is also surjective. In fact, if the latter property fails at $X\ne0$, there exists $0\ne Y\in X^\perp$ such that $X\wedge Y\in W^\perp$, where we have identified $\mathfrak{so}(4)$ with the space of bivectors. Notice that the set of unit simple bivectors in $W^\perp$ has dimension at most one and that $X$ belongs to the two-dimensional plane determined by the corresponding bivector. Hence the dimension of this exceptional set is again at most three, which proves the claim by homogeneity.

For such an $X_0$, the kernel of the mapping above has dimension $m-3\ge1$. We take a nonzero element $w_0$ in this kernel and normalize it by $r(w_0)=1$. Then $q(w_0)=0$ and $w_0\notin\mathcal D$, which implies that $d(q|_W)(w_0)\ne0$. Applying $dr$ and $dq$ to $w_0$ yields respectively $1$ and $0$. Hence $w_0$ is a regular point of the surface in the lemma. Incidentally, this also shows that $G$ is not a M\'etivier group.

It remains to verify the bi-Lipschitz property. Let $B$ be the symmetric bilinear form associated with $q|_W$, i.e., $B(w,w)=q(w)$, and $T$ the tangent space to the above surface at $w_0$. Differentiating $q(w(\vartheta))=0$ twice, we see that the Hessian of $\langle e_0,w(\vartheta)\rangle$ at $\vartheta_0$ is, in these coordinates, a nonzero multiple of $B|_{T\times T}$. Suppose that $v\in T$ belongs to the kernel of this Hessian. Then $B(v,\cdot)$ vanishes on $T+\R w_0=\ker B(w_0,\cdot)$, whence $v=cw_0+D$ for some $D\in\mathcal D$. On the other hand, differentiating $J_w=J_wP(w)$ along the surface and using $P(w_0)X_0=0$, we obtain
\[
 J_{w_0}(DP(w_0)[v])X_0=J_v X_0=J_D X_0 .
\]
If in addition $(DP(w_0)[v])X_0=0$, then $D=0$ by the choice of $X_0$, and consequently $c=0$ since $dr(v)=0$. In other words, the differential of the mapping in the lemma has rank $l$. The same holds with $-e_0$ in place of $e_0$.

For either sign we fix a non-singular minor of order $l$. Restricting ourselves to a sufficiently small convex neighborhood of $\vartheta_0$, we may assume that the corresponding matrix is uniformly close to its value at $(\vartheta_0,X_0,\pm e_0)$, also for the indicated $x$ and $e$. Integration along line segments gives the desired bi-Lipschitz property. As a consequence, for $D\ge1$, the set where $|P(w)x|\le A/R$ and $R|\nabla_\vartheta\langle e,w\rangle|\le D$ has diameter $O_A(D/R)$. Taking $D=2^j$, $j\ge0$, and summing up the resulting estimates, we get \eqref{incarea}.
\end{proof}

\subsection{Construction of the test function}
We keep the notation of Lemma~\ref{incidence}. For $w=w(\vartheta)$ close to $w_0$, we choose $n(\vartheta)\in W$ depending smoothly on $\vartheta$ such that
\[
 dr(n)=0,\qquad db(n)=1 .
\]
This is possible since $q=rb$ and $r=1$ on the surface. We introduce the following coordinates
\begin{equation}\label{linearcentral}
 \mu=\rho w(\vartheta)+(s/R)n(\vartheta),
 \qquad \rho\ \text{near }1,\quad s\ \text{near }s_0 .
\end{equation}
Indeed, by transversality $(\rho,s/R,\vartheta)$ gives a system of local coordinates. Hence $d\mu=R^{-1}J_R\,d\rho\,ds\,d\vartheta$, where $J_R$ is positive and smooth up to $1/R=0$. Furthermore, by homogeneity and Taylor's formula, we have in $C^l$ for each fixed $l$,
\begin{equation}\label{perturbW}
 r(\mu)=\rho+O(R^{-2}),\qquad Rb(\mu)=s+O(R^{-1}),\qquad
 P(\mu)=P(w(\vartheta))+O(R^{-1}).
\end{equation}

Let $f$ be the Schwartz function defined by \eqref{input} for a single quaternionic factor, with no additional factor. Here the cut-off in $\mu\in W$ is equal to $1$ near $w_0$ and supported in a fixed small neighborhood of $w_0$ where $u,v\ne0$ and $db|_W\ne0$. Recall that \eqref{input} is smooth even at $b=0$ and \eqref{prop} still holds. With $\psi$ real-valued and $P_*=0$ in \eqref{exacttime}, we set
\[
 H_R^\pm:=\psi(\cL)e^{\pm 2iR\sqrt{E\cL}}f,\qquad U_R^+:=M_R(\cL)f .
\]
As in \eqref{test}, let $\widehat T_R:=a_R\widehat U_R^+$, where $0\le a_R\le1$ is a smooth cut-off supported in a sufficiently small neighborhood of
\[
 \rho=1,\quad s=s_0,\quad \vartheta=\vartheta_0,\quad
 |X|^2/R^2=1,\quad |P(\mu)X|^2=0,\quad X/|X|=X_0,
\]
and equal to $1$ on a smaller neighborhood. We emphasize that the last restriction on $X/|X|$ will be used in applying \eqref{incarea}.

It follows from \eqref{phaseform} and \eqref{perturbW} that, in the integral expression for $\widehat T_R$, the factor outside the integral is $R^{-1/2}$ and the phase, divided by $R$, can be taken to be
\[
 t\rho+E/t-\tfrac14(|X|^2/R^2)s\cot(ts).
\]
In fact, substituting $r(\mu)$ and $Rb(\mu)$ for $\rho$ and $s$, respectively, changes the full phase by a bounded smooth term which has a smooth limit by Taylor's formula in $1/R$. We absorb the corresponding exponential into the amplitude. Observe also that, for fixed $X$ and $\vartheta$, all the derivatives of positive order of $P(\mu)X$ w.r.t.\ $\rho,s$ are bounded on $|X|\sim R$ by \eqref{perturbW}, while $P(\mu)X$ itself is bounded on the support of $a_R$. Therefore, after any given number of differentiations w.r.t.\ $t,\rho,s$ and $j$ differentiations w.r.t.\ $\vartheta$, the amplitude is $O(R^j)$ by the chain rule. The same estimates hold for the cut-offs in $\rho,s,\vartheta$ and $|P(\mu)X|^2$. Notice that the cut-off in $X/|X|$ is independent of these variables.

As in \eqref{newphase}, at the point specified above and $t=1$, the first and second derivatives of the phase divided by $R$ w.r.t.\ $t$ are respectively zero and at least two. Shrinking the neighborhoods if necessary, the unique critical point lies in the interior of the time cut-off. In the smaller neighborhood the modulus of the leading amplitude at this critical point is bounded from below by a positive constant, since $h_R$ has a nonzero limit there, the correction to the phase is real and the Gaussian exponents are bounded.

Hence by the method of stationary phase, $|\widehat T_R|\lesssim R^{-1}$, and $|\widehat T_R|\sim R^{-1}$ in the smaller neighborhood. For each admissible $\mu$ in the latter neighborhood, the volume in $X$ is comparable to $R^2$. Indeed, $P(\mu)X$ varies in a fixed disc, whereas $P^\perp(\mu)X$ varies in an annular sector of radius comparable to $R$ with opening bounded from below, by the continuity of $\ker P(\mu)$ at $w_0$. Moreover, by Plancherel's formula and $0\le a_R\le1$, we have $\langle U_R^+,T_R\rangle\ge\|T_R\|_2^2$. Combining these estimates with $\|U_R^+-H_R^+\|_2=O_N(R^{-N})$ (cf. \eqref{exacttime}), we get
\begin{equation}\label{fourpair}
 \|T_R\|_2^2\sim R^{-1},\qquad
 |\langle H_R^+,T_R\rangle|\gtrsim R^{-1}.
\end{equation}
\subsection{An estimate for the inverse Fourier transform}
For simplicity we write $A:=|X|^2/R^2$, $H(\vartheta):=\langle z,w(\vartheta)\rangle$ and $K(\vartheta):=\langle z,n(\vartheta)\rangle$. By the Fourier inversion formula w.r.t.\ the central variable, $T_R$ is given by an oscillatory integral multiplied by $R^{-3/2}$, with phase
\[
 R\left(t\rho+E/t-\tfrac A4s\cot(ts)\right)
       +\rho H(\vartheta)+(s/R)K(\vartheta).
\]
First, if $|z|\le cR^2$ with $c>0$ sufficiently small, it follows from \eqref{convex} that the absolute value of the derivative w.r.t.\ $s$ is bounded from below by a positive multiple of $R$. We obtain $O_N(R^{-N})$ for every $N$ by repeated integration by parts.

Next, suppose that $|z|\ge CR^2$ with $C$ sufficiently large. Since $w,\partial_{\vartheta_i}w,n$ form a basis, at least one of $|H|$, $|\partial_{\vartheta_i}H|$ and $|K|$ is comparable to $|z|$ at $\vartheta_0$, and hence throughout a sufficiently small fixed neighborhood. Accordingly, the absolute value of the derivative of the phase w.r.t.\ $\rho$, $\vartheta_i$ or $s$ is bounded from below by a positive multiple of $|z|$, $|z|$ or $|z|/R$, respectively. Higher derivatives w.r.t.\ the same variable are bounded from above by the corresponding quantities up to constants. Repeated integration by parts yields again $O_N(R^{-N})$, even taking into account the factor $O(R)$ for each angular differentiation of the amplitude.

Finally, let $cR^2\le|z|\le CR^2$. If $z/|z|$ lies outside the two neighborhoods of $\pm e_0$ in Lemma~\ref{incidence}, we can repeat the above argument w.r.t.\ $\rho$ or $\vartheta_i$, since $w_0$ and the $\partial_{\vartheta_i}w(\vartheta_0)$ span the tangent space to the cone at $w_0$.

We are left with the case where $z/|z|$ is close to $\pm e_0$. In order to keep track of the derivatives w.r.t.\ $\rho$ and $s$ in the integration by parts w.r.t.\ $\vartheta$, we set
\[
 G_z=R^{-1}\nabla_\vartheta H,\qquad
 \mathcal D_\vartheta=
 \frac{1-i\rho G_z\cdot R^{-1}\nabla_\vartheta}{1+\rho^2|G_z|^2}.
\]
Notice that $\mathcal D_\vartheta e^{i\rho H}=e^{i\rho H}$. We apply the formal transpose of $\mathcal D_\vartheta$ successively $N$ times to the product of the amplitude and $e^{isK/R}$, and then take out the latter factor. We claim that the new amplitude, together with its derivatives of any fixed order w.r.t.\ $\rho,s,t$, is $O_N((1+|G_z|)^{-N})$, with implicit constants depending also on the orders of differentiation.

Indeed, since $|z|\lesssim R^2$, the quantities $(R^{-1}\partial_\vartheta)^\alpha G_z$ for $|\alpha|\ge1$, as well as all the scaled angular derivatives of $\nabla_\vartheta K/R^2$, are bounded. Furthermore, $\rho$ varies in a compact subinterval of $(0,+\infty)$. Hence, writing the transpose in terms of $R^{-1}\partial_\vartheta$, we see that its coefficients and their derivatives w.r.t.\ $\rho$ and $R^{-1}\partial_\vartheta$ are $O((1+|G_z|)^{-1})$. Conjugating $R^{-1}\nabla_\vartheta$ by $e^{isK/R}$ only adds the multiplication operator $is\nabla_\vartheta K/R^2$. Consequently, we gain a factor $(1+|G_z|)^{-1}$ at each integration by parts, also after the indicated differentiations. This proves our claim. Moreover, on the support we still have $|P(w)X|\lesssim1$ by \eqref{perturbW}.

Now, for fixed $\vartheta$, integrating w.r.t.\ $\rho$ gives the additional factor $(1+|Rt+H|)^{-2}$, also after differentiation w.r.t.\ $s$, provided we keep $e^{isK/R}$ in the phase. By the second derivative estimate w.r.t.\ $s$ we gain $R^{-1/2}$ uniformly in the linear term, and the integration w.r.t.\ $t$ gives $R^{-1}$. Since $|G_z|\sim R|\nabla_\vartheta\langle z/|z|,w\rangle|$, applying Lemma~\ref{incidence} with $x=X/|X|$ and combining all the estimates above, we obtain
\begin{equation}\label{fourtest}
 \|T_R\|_\infty\lesssim R^{-3/2}R^{-1/2}R^{-1}R^{-(m-2)}=R^{-(m+1)}.
\end{equation}

\subsection{Lower bounds for the cosine and sine propagators}
We first show that the contribution from the opposite sign is negligible, namely,
\begin{equation}\label{opposite}
 \langle H_R^-,T_R\rangle=O_N(R^{-N})\quad\text{for every }N.
\end{equation}
In fact, by \eqref{exacttime} we can replace the multiplier in $H_R^-$ by $\overline{M_R}$ up to an admissible error. Applying Plancherel's formula, we introduce the two time variables $t,t'$ close to $1$. Observe that $p_{1-iRt}^b$ is replaced by $p_{1+iRt}^b$ in \eqref{prop} for $H_R^-$, and that the complex conjugate of the test function also has a negative sign in the phase. Thus, after absorbing the correction terms in \eqref{perturbW} into the amplitudes as above, the derivative of the total phase w.r.t.\ $\rho$ is $-R(t+t')$. All derivatives of the amplitudes w.r.t.\ $\rho$ are uniformly bounded on the support of the test function, by the same Mehler expansion and its complex conjugate. Since the remaining factors and volumes grow at most polynomially in $R$, repeated integration by parts w.r.t.\ $\rho$ yields \eqref{opposite}.

In particular, \eqref{fourpair} still holds if we replace $H_R^+$ by $(H_R^++H_R^-)/2$ or $(H_R^+-H_R^-)/(2i)$. Moreover, it follows from \eqref{fourpair} and \eqref{fourtest} that, for $1\le p\le2$,
\[
 \|T_R\|_{p'}\lesssim R^{-(m+1)+(2m+1)/p'} .
\]
Hence, using H\"older's inequality and duality, we obtain for $B=\exp(i\,\cdot)$, $\cos$ or $\sin$ that
\begin{equation}\label{fourlower}
 \|\psi(\cL) B(2R\sqrt{E\cL})\|_{p\to p}
 \gtrsim_p R^{(2m+1)|1/p-1/2|-1/2},\qquad 1\le p\le\infty .
\end{equation}
Here for the exponential we have also used complex conjugation. Of course, the same lower bounds for the cosine and sine hold up to a constant if we restrict ourselves to real-valued initial data, by considering the real and imaginary parts separately.

\subsection{The fixed-time estimates and the multiplier thresholds}
Recall that $\Delta_p=|1/p-1/2|$. Fix $t_0\ne0$ and set $A:=2R\sqrt E/|t_0|$. By dilation, \eqref{fourlower} holds as well for
$\psi(\cL/A^2) B(t_0\sqrt{\cL})$, where for $t_0<0$ we use complex conjugation or parity. Taking $f=\psi(\cL/A^2)v$ in \eqref{cosC} and $g=\sqrt\cL\,\psi(\cL/A^2)v$ in \eqref{sinC}, we see that the respective right-hand sides are bounded by $C_s A^s\|v\|_p$. Indeed, after dilation and division by $A^s$, the corresponding multipliers are respectively
\[
 (A^{-2}+\lambda)^{s/2}\psi(\lambda),\qquad
 \sqrt\lambda\,(A^{-2}+\lambda)^{(s-1)/2}\psi(\lambda).
\]
For $A\ge1$ these form bounded families in $C_c^\infty$ on a fixed annulus. Hence the $L^1$ norms of the corresponding kernels are uniformly bounded. Notice that also for $p=\infty$ it suffices to consider $v\in C_c^\infty$, as is seen by approximating the phase of the integrable kernel on compact sets. Thus either of \eqref{cosC} and \eqref{sinC} implies $s\ge (2m+1)\Delta_p-1/2$.

Conversely, we shall show that \eqref{cosC} and \eqref{sinC} hold whenever $s>2m\Delta_p$. To this end, we compose each propagator with the inverse of the corresponding Sobolev operator and use a smooth dyadic partition of unity in $\sqrt\lambda$. The low frequency multipliers are smooth at $0$, including the factor $\sin(t_0\sqrt\lambda)/\sqrt\lambda$. On $\sqrt\lambda\sim A\ge1$, after rescaling and taking out the factor $A^{-s}$, we obtain a sum of terms of the form $e^{\pm it_0 A\sqrt\lambda}$ multiplied by uniformly smooth functions supported on a fixed annulus. By differentiation, Sobolev interpolation and Theorem~\ref{thm}, the corresponding operator norms on $L^1$ and $L^\infty$ are $O_\epsilon(A^{m+\epsilon})$ for any $\epsilon>0$. On the other hand, the $L^2$ norms are bounded by the spectral theorem. Hence it suffices to choose $\epsilon$ so small that $2(m+\epsilon)\Delta_p<s$ and sum up the estimates obtained by interpolation.

In particular, for $p=1,\infty$ the infima in \eqref{cosC} and \eqref{sinC} are both equal to $m$, and for $p=2$ we can take $s=0$ directly. For the other values of $p$ the preceding two bounds do not coincide. We point out that the necessary order $(2m+1)\Delta_p-1/2$ is larger than $(d-1)\Delta_p$ precisely when $\Delta_p>1/(2(m-2))$.

As for the multiplier thresholds, it follows from \eqref{fourlower} and \eqref{weighted} that $\varsigma_{\rm w}=m$, since $s_{\rm prod}=m$ for a single factor. Furthermore, by Section~\ref{finalsec}, $\varsigma_{\rm w}\le\varsigma_{\rm mult}\le m$. We have also $\varsigma\le m$. If the weak type estimate were valid for some $s<m$, then, as in Section~\ref{counter}, interpolation with the $L^2$ estimate would contradict \eqref{fourlower} for $p'>2+1/(m-s)$. This proves the three equalities in Theorem~\ref{wavefour}. For the remaining assertions we refer to \eqref{ordinarywave} for the necessary order $(d-1)\Delta_p$, to Corollary~\ref{flatwave} below for the optimal uniform order when $m=4$, and to Proposition~\ref{waveend} for the two endpoints $p=1,\infty$.

\paragraph{Uniformity of the estimates.}
We make a further observation concerning \eqref{fourlower}. Up to an isometric identification of the first layer and a linear change of coordinates on the second one, the parameter $W$ belongs to the compact Grassmannian $\operatorname{Gr}(m,6)$. We claim that for fixed $t_0$ the lower bound can be taken uniformly in $W$. In fact, for $X_0$ as in Lemma~\ref{incidence}, the mapping $\mu\mapsto J_\mu X_0$ remains surjective onto $X_0^\perp$ for all subspaces sufficiently close to $W$. Projecting $w_0$ onto the varying kernel and normalizing by $r=1$, we obtain a smooth choice of the base point. By the implicit function theorem the parametrization $w$ and the vector field $n$ in \eqref{linearcentral} can be chosen smoothly as well. In a smaller closed neighborhood, the nonzero singular values and the absolute values of the determinants used above have positive lower bounds, and the functions $f$ are uniformly bounded in the Schwartz space in local orthonormal coordinates. Since $s_0$, $E$ and the scalar phase are common to all these choices, it suffices to take a finite covering and choose $\psi$ supported sufficiently close to $E$ for every member of this covering. The uniformity in the upper bounds follows from Theorem~\ref{thm} and the uniform estimates for the kernels of smooth multipliers.

\subsection{An extension to direct products}
Combining the preceding argument with Lemma~\ref{packet}, we get the following extension of Theorem~\ref{alllower} to the two initial data. We emphasize that, regardless of the number of factors, there is only one time variable in \eqref{exacttime}.

\begin{proposition}\label{dataproduct}
Let $G$ and $\Gamma$ be as in Theorem~\ref{alllower}, where each $\G_{j_i}$ may be replaced by an arbitrary step-two Carnot group with layer dimensions $(4,j_i)$ endowed with any horizontal scalar product. We keep the product metric and take $H$ to be a step-two Carnot group or a Euclidean space, possibly trivial. If \eqref{cosC} or \eqref{sinC} holds for some $t_0\ne0$, then
\begin{equation}\label{databound}
 s\ge (2\Gamma+k)\Delta_p-k/2 .
\end{equation}
More precisely, \eqref{genweak} and \eqref{genstrong} hold for the exponential, cosine and sine with the same cut-off $\psi$ and the same $a_0$. Furthermore, $\varsigma,\varsigma_{\rm w},\varsigma_{\rm mult}\ge\Gamma$. In the cases of Corollary~\ref{exactwave} and Theorem~\ref{powerfront}, with the above replacements allowed, the infimum of $s$ at $p=1,\infty$ is $\Gamma$ for either initial datum. Here we take $k=1$ in Corollary~\ref{exactwave} and count precisely the $k$ copies of $\G_6$ outside $H$ in Theorem~\ref{powerfront}.
\end{proposition}
\begin{proof}
As in Section~\ref{anylower}, we put $D=\dim H$, $h=R^{-1}$ and take $v_h$ as in Lemma~\ref{packet}. In each of the first $k$ factors we use the coordinates \eqref{linearcentral} near $\rho=1/k$, together with the corresponding $X_0$ and the restriction on $X/|X|$ in the proof of \eqref{fourpair}. Notice that \eqref{perturbW} remains valid with implicit constants depending on $k$. We choose the fixed functions in \eqref{input} with cut-offs equal to $1$ near the new base points. In the definition of the test function of Section~\ref{anylower}, we replace $r_i$ by $\rho_i$ in the main phase. Even after multiplication by $R$, the resulting correction terms have bounded derivatives w.r.t.\ all radial and transverse variables. Moreover, as in the proof of \eqref{fourpair}, the volume in each $X_i$ is still comparable to $R^2$. This gives \eqref{newpair}.

We next apply the argument leading to \eqref{fourtest} to each of the first $k$ factors. If for some $i$ the central variable lies outside the intermediate region close to the normals, we get rapid decay. Otherwise, integration by parts w.r.t.\ the angular variables gives the product of the angular weights, with the same bounds for the radial and transverse derivatives. We then integrate w.r.t.\ the radial variables, keeping one of the resulting weights for the integration in $t$, and apply Lemma~\ref{convexlemma} in the $k$ transverse variables. Finally, \eqref{incarea} gives $R^{-(j_i-2)}$ in the $i$-th factor, hence $R^{-D_\Omega}$ in all. This proves \eqref{newinfty} uniformly for $y\in U$.

To separate the two signs, we choose $\psi$ real-valued. In the pairing with the opposite sign, we keep $e^{-ith\mathcal L_H}v_h$ unchanged. Its $L^2$ norm is $O(R^{D/2})$ for every $t$ and it is independent of the radial variables. As in the proof of \eqref{opposite}, the derivative of the phase w.r.t.\ $\rho_1$ is $-R(t+t')$. Repeated integration by parts w.r.t.\ $\rho_1$, followed by the Cauchy--Schwarz inequality in $U$, gives $O_N(R^{-N})$ for every $N$. The error coming from the cut-off in \eqref{exacttime} satisfies the same estimate by unitarity. Hence, using \eqref{newpair} and \eqref{newinfty} as before, we obtain \eqref{genstrong} for all three multipliers.

To prove \eqref{genweak}, observe first that the proof of \eqref{nearL2} applies to each of the three multipliers. Indeed, the central Fourier transform of each of the first $k$ functions is supported in a fixed compact neighborhood away from $0$ where $db_i\ne0$. Thus $b_i$ can be taken as one of the coordinates with bounded volume density, so that the integral of $(1+R\sum_i|b_i|)^{-2N}$ over these supports is $O(R^{-k})$ for $2N>k$.

We are left with the estimate for $\|T_R\|_1$. As before we take caps of radius $R^{-1}$ in the angular variables $\vartheta$. Writing $w_c=w(\vartheta_c)$ at the center of a cap in a given factor, we use the linear coordinates
\[
 \mu=\alpha w_c+R^{-1}\big(\beta n_c+\textstyle\sum_i p_i\partial_i w_c\big),
 \qquad n_c=n(\vartheta_c).
\]
Notice that these coordinates remain bounded on the cap and $\alpha$ is bounded away from zero. Since $dr$ vanishes on $n_c$ and on each $\partial_iw_c$, while $db$ vanishes on the latter vectors, Taylor's formula yields
\[
 r(\mu)=\alpha+O_{C^j}(R^{-2}),\qquad Rb(\mu)=\beta+O_{C^j}(R^{-1}).
\]
Similarly, applying the inverse mapping in \eqref{linearcentral} with coordinates $(\rho,s/R,\vartheta)$, we get $\vartheta-\vartheta_c=O_{C^j}(R^{-1})$ and bounded derivatives of $\rho,s$. It follows that the cut-offs on the caps have bounded derivatives in the new variables. Moreover, $|P(w_c)X|\lesssim1$ and $P(\mu)-P(w_c)=O_{C^j}(R^{-1})$, which give the required estimates for the horizontal cut-off and the Gaussian factors. Hence, after taking out $e^{iRt\sum_i\alpha_i}$, up to a bounded smooth correction the only oscillation in the frequency variables occurs in the $\beta_i$ at scale $R$. Applying the weighted Plancherel estimate of Section~\ref{anylower}, we get $\|T_R\|_1\lesssim R^\Gamma$. Together with \eqref{nearL2}, this proves \eqref{genweak} as before.

Finally, for $1\le p\le2$ the exponent in \eqref{genstrong} is precisely $(2\Gamma+k)\Delta_p-k/2$. By duality and the dilation argument following \eqref{fourlower}, we obtain \eqref{databound} for all $p$. In particular, taking $p=1$ for the exponential and recalling \eqref{comparewave}, we get $\varsigma_{\rm mult}\ge\varsigma_{\rm w}\ge\Gamma$. Also, a weak type estimate of order $s<\Gamma$ would, by interpolation with the $L^2$ estimate, contradict \eqref{genstrong} for $p'>2+k/(\Gamma-s)$. In the last two cases of the proposition, \eqref{weighted} holds for every order larger than $\Gamma$ by Theorem~\ref{thm} or Corollary~\ref{powerexact}. The same dyadic summation as for \eqref{cosC} and \eqref{sinC} completes the proof.
\end{proof}

We point out that the choice of the factor $H$ is relevant to the lower bound. For instance, on the product of two groups with layer dimensions $(4,4)$, taking $k=2$ gives $\Gamma=15/2$, whereas taking the second group as $H$ gives the optimal value $\Gamma=8$.

More generally, let $G$ be the product of a group with layer dimensions $(4,4)$ and a group $H$ as in Corollary~\ref{exactwave}. Then both the multiplier and the wave thresholds are $d/2$, $d=\dim G$, and for each of the two initial data we necessarily have
\[
 s\ge (d+1)\Delta_p-1/2.
\]
Notice that the difference between this lower bound and $(d-1)\Delta_p$ is $2\Delta_p-1/2$, which is independent of $\dim H$.

\subsection{The case where the Pfaffian is a product of two linear forms}
Under the following additional assumption, we can further localize the function $f$ itself in one central frequency variable. In this way we shall improve the exponent in \eqref{genstrong} by $1/p'$ for $1\le p\le2$.

\begin{corollary}\label{flatwave}
Let $G_0$ be a step-two Carnot group with layer dimensions $(4,4)$ whose Pfaffian on the dual of the second layer is a product of two independent real linear forms. We endow $G_0$ with an arbitrary horizontal scalar product and $G=G_0\times H$ with the product metric, where $H$ is as in Corollary~\ref{exactwave}, possibly trivial. Then for any $t_0\ne0$ and $1\le p\le\infty$, the infimum of $s$ in each of \eqref{cosC} and \eqref{sinC} is
\[
 d\Delta_p,\qquad d=\dim G .
\]
The same conclusion holds for \eqref{wavedef} with $\|\cdot\|_{1\to1}$ replaced by $\|\cdot\|_{p\to p}$. In particular, in each of the three estimates the optimal uniform infimum over all groups with layer dimensions $(4,4)$ and all horizontal scalar products is $8\Delta_p$.
\end{corollary}
\begin{proof}
First observe that the assumption is independent of the choice of the horizontal metric, since a change of basis multiplies the Pfaffian by a nonzero constant. For example, with respect to the bases $X_1,\ldots,X_4$ and $Z_1,\ldots,Z_4$ of the two layers, consider the group with the following nonzero brackets up to skew-symmetry
\[
 [X_1,X_4]=Z_1,\qquad [X_2,X_3]=Z_2,\qquad
 [X_2,X_4]=Z_3,\qquad [X_3,X_4]=Z_4.
\]
Then the Pfaffian is $\mu_1\mu_2$ in the dual coordinates. More generally, our assumption is equivalent to $\dim\mathcal D=2$ in the notation of Lemma~\ref{incidence}. Indeed, in this case the existence of a regular null vector implies that the induced binary quadratic form on $W/\mathcal D$ is indefinite.

We now use the proof of Proposition~\ref{dataproduct} with $k=1$ and $\Gamma=d/2$. As $w_0$ is a regular point of the cone, by taking the neighborhood sufficiently small we may assume that precisely one of the two linear factors of the Pfaffian, say $\lambda$, vanishes identically on $w(\vartheta)$. Hence, by \eqref{linearcentral}, on the support of the partial Fourier transform of the test function we have
\[
 R\lambda(\mu)=s\lambda(n(\vartheta)),\qquad |R\lambda(\mu)|\le C .
\]
Let $\chi\in C_c^\infty(\R)$ be real-valued and equal to $1$ on $[-C,C]$. We replace $f$ on the first factor by $f_R$ defined by $\widehat f_R(X,\mu)=\chi(R\lambda(\mu))\widehat f(X,\mu)$. Notice that the corresponding central Fourier multiplier is self-adjoint, commutes with the spectral calculus and leaves the test function invariant. Consequently the pairings for all three multipliers remain unchanged.

On the other hand, choosing the central coordinates in such a way that $\lambda(\mu)$ is dual to $u$, we see that $f_R$ is the convolution of $f$ with $R^{-1}\check\chi(\cdot/R)$ w.r.t.\ $u$. Since $f$ is a Schwartz function, Young's inequality gives
\[
 \|f_R\|_p\lesssim R^{-1/p'}
       \left\|\int_{\R}|f(\cdot,u)|\,du\right\|_{L^p}
 \lesssim_p R^{-1/p'} .
\]
Therefore, for $1\le p\le2$ we gain $1/p'$ in the exponent in \eqref{genstrong}, namely,
\[
 \Gamma-\frac{2\Gamma+1}{p'}+\frac1{p'}
 =2\Gamma\Delta_p=d\Delta_p .
\]
By duality and dilation, we get the required lower bounds for all $p$. The upper bounds for every $s>d\Delta_p$ follow from Theorem~\ref{thm}, interpolation with the $L^2$ estimate and dyadic summation as in the proof of Theorem~\ref{wavefour}. Taking $H$ trivial and using the above example for the lower bound gives the last assertion.
\end{proof}

\section{The heat kernel at complex time on \texorpdfstring{$N_{4,2}$}{N(4,2)}}\label{heatpower}
In this section we shall prove Theorem~\ref{powerfront}. To begin with, we denote by $h_\zeta$ the convolution kernel associated to $e^{-\zeta\cL}$, $\Re\zeta>0$, and set
\[
 \|K\|_{1,\alpha}:=\int_G (1+|g|)^\alpha |K(g)|\,dg .
\]
Recall that the sub-Laplacian on a direct product endowed with the product metric is the sum of the sub-Laplacians on the corresponding factors. Hence, for each fixed $\zeta$, the heat kernel on the product is simply the product of the heat kernels evaluated at the same time $\zeta$. It is precisely this observation which allows us to improve the upper bound in Theorem~\ref{thm} for $\G_6^k$, $k\ge2$.

More precisely, we have the following estimates for the free step-two Carnot group $\G_6$ with $4$ generators.

\begin{proposition}\label{heatfixed}
Let $R=2+|t|$. Then it holds on $\G_6$ for any $t\in\R$ and $0\le\alpha\le1$ that
\[
 R^{11/2}\log R\lesssim \|h_{1-it}\|_1
 \le\|h_{1-it}\|_{1,\alpha}
 \lesssim R^{11/2+\alpha}\log R .
\]
\end{proposition}
\begin{proof}
We use the same notation as in Section~\ref{counter}. Namely, we write $X\in\R^4$, $z=(z^+,z^-)\in\R^6$ and $\mu=(u,v)$ for the horizontal variable, the central variable and its dual variable, respectively. Recall that the partial Fourier transform of the heat kernel w.r.t.\ $z$ is given by
\[
 \widehat h_{1-it}(X,\mu)=e^{itH_\mu}e^{-H_\mu}\delta_0(X),\qquad
 H_\mu=-\Delta_X+|J_\mu X|^2/4 .
\]
We set $r=|u|+|v|$ and $b=|u|-|v|$. Provided that $u,v\ne0$, we denote by $P$ and $P^\perp$ the orthogonal projections onto the two planes corresponding to the frequencies $r$ and $|b|$, respectively.
   
Notice that the main difficulty arises when $|u|$ is close to $|v|$. In fact, in the upper estimate we shall decompose the kernel w.r.t.\ the eigenvalues of the oscillator on the first plane only. In order to show the necessity of the logarithmic term, we shall see later that, for a suitable range of these eigenvalues, the corresponding contributions can be separated in the $z$ variable.

\paragraph{A consequence of the Plancherel formula.}
For the convenience of the reader, we first give a simple estimate which will be used repeatedly in the sequel. Suppose that
$\widehat K(X,M\xi)=e^{iM\xi\cdot z_0}a(X,\xi)$, where $M$ is invertible. With respect to a fixed orthonormal basis of $\R^4$, we assume that for some integer $N>6$ and some positive constants $A,L_j,D_l$ we have
\[
 \|a\|_2\le A,\qquad
 \|X_j^N a\|_2\le A L_j^N,\qquad
 \|\partial_{\xi_l}^N a\|_2\le A D_l^N .
\]
Here the $L^2$-norms are taken w.r.t.\ $(X,\xi)$. Then
\begin{equation}\label{heatbox}
 \|K\|_{1,\alpha}\lesssim_N A
 \left(\prod_j L_j\prod_l D_l\right)^{1/2}
 \left(1+\max_j L_j+|z_0|^{1/2}
             +\|M^{-T}\operatorname{diag}(D_l)\|^{1/2}\right)^\alpha .
\end{equation}
Indeed, setting $y=M^T(z+z_0)$ in the Fourier inversion formula, we see that the two factors $|\det M|$ and $|\det M|^{-1}$ cancel each other in the $L^1$-norm. Now we put
\[
 W=1+\sum_j|X_j|/L_j+\sum_l |y_l|/D_l .
\]
It follows from the Plancherel formula and our assumption that the $L^2$-norm of the inverse Fourier transform of $a$ w.r.t.\ $\xi$, multiplied by $W^N$, is bounded by $C_N A$. Since $|(X,z)|\lesssim |X|+|z|^{1/2}$, \eqref{heatbox} follows from the Cauchy--Schwarz inequality and the integrability of $W^{2(\alpha-N)}$ on $\R^{10}$.

\paragraph{The estimates away from the cone and for small $|\mu|$.}
By means of a smooth partition of unity, we first consider separately the regions $|\mu|\lesssim R^{-1}$ and $\rho/2\le|\mu|\le2\rho$, with $\rho=2^j/R$, $j\ge0$. For the former, we take in \eqref{heatbox}
\[
 \mu=\xi/R,\qquad L_j=D_l=R,\qquad A\lesssim1,\qquad z_0=0 .
\]
For the latter, we choose a smooth homogeneous cut-off function supported in $|b|\le r/8$ and equal to $1$ in a neighborhood of the cone $b=0$ on the unit sphere. We consider first the part corresponding to the complementary cut-off function. In this case $|b|\gtrsim\rho$, and we can take
\[
 \mu=\rho\xi,\qquad L_j=\rho^{-1},\qquad D_l=R,\qquad A\lesssim e^{-c\rho},\qquad z_0=0 .
\]

Let us give some details, in particular for $\rho$ sufficiently large. Recall that, under conjugation by the oscillator evolution, the position at time $s$, $|s|\le |t|$, is a linear combination of $X$ and $-i\nabla_X$ with coefficient matrices $\cos(sB)$ and $\pm2\sin(sB)/B$, where $B=(J_\mu^*J_\mu)^{1/2}$. These two matrices are bounded by $O(R)$ (resp.\ $O(1+\rho^{-1})$) in the first (resp.\ second) case. On the other hand, the derivatives of order $1$ and $2$ of the potential w.r.t.\ $\xi$ are quadratic forms with coefficients of order $O(R^{-2})$ (resp.\ $O(\rho^2)$), and all its higher order derivatives vanish. After conjugation, the corresponding coefficients are therefore $O(1)$ (resp.\ $O((1+\rho)^2)$). As in the proof of Lemma~\ref{evol}, by applying Duhamel's formula successively, we obtain at most $N$ such factors, integrated over simplexes of volume $O_N(R^N)$.

It remains to estimate the Schwartz seminorms of $e^{-H_\mu}\delta_0$ and its derivatives w.r.t.\ $\xi$. Clearly they are uniformly bounded for bounded $\mu$. In the second case, if $\rho\ge1$, they are in fact $O(e^{-c\rho})$. To see this, notice that in Mehler's formula we have $B=\rho B_0(\xi)$ with $B_0$ smooth and $cI\le B_0\le CI$. Moreover,
\[
 B/\sinh B=2B e^{-B}(I-e^{-2B})^{-1},\qquad
 B\coth B=B(I+e^{-2B})(I-e^{-2B})^{-1}.
\]
Consequently, even after differentiation, all the polynomial factors in $\rho$ can be absorbed by the factor $e^{-\operatorname{tr}B/2}$ coming from the square root of the determinant, up to decreasing $c$ if necessary. This also allows us to take $L_j=\rho^{-1}$ when $\rho\ge1$. Combining the above estimates with \eqref{heatbox}, we obtain that the sum of the corresponding weighted $L^1$-norms is
\[
 \lesssim R^{5+\alpha}
    +R^{3+\alpha}\sum_{\rho\ge R^{-1}}\rho^{-2}e^{-c\rho}
 \lesssim R^{5+\alpha}.
\]
Here and in the sequel all the summations in the scale parameters are dyadic.

\paragraph{The decomposition near the cone $b=0$.}
We are left with the case where $r\sim\rho$ and $|u|,|v|\sim\rho$. We further decompose this region according to $|b|\sim\beta$, $R^{-1}\le\beta\le\rho$, with the convention that for $\beta=R^{-1}$ we take $|b|\lesssim R^{-1}$. Setting $\delta=\beta/\rho$, we cover $S^2\times S^2$ by $O(\delta^{-4})$ caps of radius $c_0\delta$ with bounded overlap, where $c_0>0$ is a sufficiently small constant. We use a smooth partition of unity subordinate to this covering for $(u/|u|,v/|v|)$. On each cap with center $(\omega_0,\theta_0)$, we introduce the following linear coordinates $\xi=(a,c,p,q)$
\begin{equation}\label{heatlin}
 u=\tfrac12(\rho a+\beta c)\omega_0+\beta p,\qquad
 v=\tfrac12(\rho a-\beta c)\theta_0+\beta q,\qquad
 p\perp\omega_0,\quad q\perp\theta_0 .
\end{equation}
It is easy to see that $\xi$ varies in a bounded set. Moreover, by Taylor's formula applied to $|u|$ and $|v|$, we have
\begin{equation}\label{heatcoords}
 r=\rho a+O_{C^\infty}(\rho\delta^2),\qquad
 b=\beta c+O_{C^\infty}(\beta\delta).
\end{equation}
Here $O_{C^\infty}$ means that the estimate holds also for the derivatives of any fixed order w.r.t.\ $\xi$. Similarly, $u/|u|-\omega_0$ and $v/|v|-\theta_0$ are both $O_{C^\infty}(\delta)$. In particular, the derivatives of the above cut-off functions w.r.t.\ $\xi$ are uniformly bounded. By using finitely many local charts we may fix a smooth orthonormal basis adapted to the two planes, which differs from the corresponding one at $(\omega_0,\theta_0)$ by $O_{C^\infty}(\delta)$. In what follows we denote by $(W,Y)$ the coordinates of $X$ w.r.t.\ this basis, where $W$ corresponds to the frequency $r$.

\paragraph{Estimates on the two planes.}
Recall that $p_\zeta^b$ denotes the two-dimensional heat kernel given by \eqref{mehler2}. Then $\widehat h_{1-it}(X,\mu)=p_{1-it}^r(W)p_{1-it}^b(Y)$. For the first term on the right-hand side, setting $n=2\ell+1$, we have
\[
 \Phi_\ell^r(W)=\frac{r}{2\pi}e^{-r|W|^2/4}L_\ell(r|W|^2/2),
 \qquad
 p_{1-it}^r(W)=\sum_{\ell=0}^\infty e^{-(1-it)nr}\Phi_\ell^r(W).
\]
where $L_\ell$ denotes the Laguerre polynomial of degree $\ell$ and type $0$. Indeed, the second equality follows immediately by taking $w=e^{-2(1-it)r}$ in the generating function
$\sum_{\ell\ge0}L_\ell(x)w^\ell=(1-w)^{-1}\exp(-xw/(1-w))$.
Moreover, it follows from the differential equation and the orthogonality relations for the Laguerre polynomials that $\Phi_\ell^r$ is an eigenfunction of the oscillator with eigenvalue $nr$ and $\|\Phi_\ell^r\|_2=(r/(2\pi))^{1/2}$.

Let $A_1$ be any fixed ordered product of the components of $\rho W$ and $\nabla_W$, including the identity operator. We claim that
\begin{equation}\label{heatlevel}
 \|A_1\partial_r^j(e^{-nr}\Phi_\ell^r)\|_2
 \lesssim_{A_1,j}\sqrt{\rho}\,e^{-c n\rho}\rho^{-2j}.
\end{equation}
In fact, recall that the operators $\partial_{W_i}+rW_i/2$ and $-\partial_{W_i}+rW_i/2$ change the energy by $-r$ and $r$, respectively. By integration by parts, the square of the $L^2$-norm of either operator applied to a normalized eigenfunction of energy $E$ is bounded by $E+r$. Hence an ordered product of $m$ components of $\rho W$ and $\nabla_W$, restricted to the eigenspace of energy $nr$, has norm bounded by $C_m[\rho(n+m)]^{m/2}$. Notice also that
\[
 r\partial_r\Phi_\ell^r=(1+W\cdot\nabla_W/2)\Phi_\ell^r .
\]
By this identity, for $\rho\le1$, each differentiation w.r.t.\ $r$ introduces at most a factor $\rho^{-2}$ times a polynomial in $1+n\rho$. The same estimate holds when the derivative falls on $e^{-nr}$, after factoring out $e^{-nr}$. For $\rho\ge1$, we observe that all the additional powers of $\rho$ can be bounded by the corresponding powers of $n\rho$. Thus \eqref{heatlevel} follows by absorbing the polynomial factors in the exponential.

As for the second plane, we shall use directly the following estimate for any fixed ordered product $A_2$ of the components of $\beta Y$ and $\nabla_Y$. For some $M_0$ depending only on $A_2$ and $j$, we have
\begin{equation}\label{heatlow}
 \|A_2\partial_b^j p_{1-it}^b\|_2
 \lesssim_{A_2,j}(1+\beta)^{M_0}(R/\beta)^j .
\end{equation}
Indeed, arguing as above, the coefficients of the conjugated position $Y(s)$ and gradient are $O((1+\beta)/\beta)$ and $O(1+\beta)$, respectively. Here for $\beta=R^{-1}$ we have used the estimate $|\sin(bs)/b|\le |s|\le R$, which holds also at $b=0$ by continuity. Furthermore, the first and second derivatives of the potential w.r.t.\ $b$ are $b|Y|^2/2$ and $|Y|^2/2$, respectively. It follows that the coefficients of the conjugated derivative of order $l$ are bounded by $C(1+\beta)^2\beta^{-l}$ for $l=1,2$. Since the Schwartz seminorms of $p_1^b$ and its derivatives are uniformly bounded by \eqref{mehler2}, another application of Duhamel's formula yields \eqref{heatlow}. In fact, a term involving $p\le j$ insertions is integrated over a simplex of volume $O_j(R^p)$.

\paragraph{Proof of the upper bound.}
We are now in a position to apply \eqref{heatbox} to each term of the Laguerre expansion. For this purpose, we first take out the factor $e^{itn\rho a}$, which amounts to a translation in the central variable with $|z_0|\lesssim Rn$. For the remaining term, including the cut-off functions, we can take in \eqref{heatbox}
\begin{equation}\label{heatlengths}
 \begin{split}
 (L_j)&=(\rho^{-1},\rho^{-1},\beta^{-1},\beta^{-1}),\\
 D_c&=R,\qquad D_a=D_{p_i}=D_{q_i}=R\delta,\qquad
 A=C_N\sqrt\rho\,e^{-c n\rho}.
 \end{split}
\end{equation}
To verify this, we take as horizontal axes the orthonormal basis at the center of the cap. Then the absolute value of each of the first two coordinates is bounded by $C(|W|+\delta|Y|)$. Since $\delta/\beta=1/\rho$, the estimates for the horizontal moments follow from \eqref{heatlevel} and \eqref{heatlow}. For the derivatives w.r.t.\ $\xi$, we distinguish the following three cases according to the chain rule.
\begin{itemize}
\item By \eqref{heatcoords}, each derivative of $r$ of positive order is $O(\rho)$. Hence it follows from \eqref{heatlevel} that each differentiation of $e^{-nr}\Phi_\ell^r$ through $r$ gives at most a factor $O(\rho^{-1})$. Moreover, the derivatives of any positive order of the remaining phase $tn(r-\rho a)$ are $O(Rn\rho\delta^2)$.
\item Similarly, the derivatives of $b$ of positive order w.r.t.\ $c$ are $O(\beta)$, whereas those w.r.t.\ each of the other variables are $O(\beta\delta)$. In view of \eqref{heatlow}, the corresponding factors are bounded by $R$ and $R\delta$, respectively, up to a polynomial in $1+\rho$.
\item The differentiation of the orthonormal basis gives rise to a linear vector field in $(W,Y)$ whose coefficient matrix, together with its derivatives of any fixed order, is $O(\delta)$. In the $L^2$-estimate a product of $m$ such vector fields introduces at most a factor $C_m(\delta/\beta)^m$ up to a polynomial in $1+\rho$. Indeed, each coordinate of $(W,Y)$ is a linear combination of the components of $(\rho W,\beta Y)$ with coefficients $O(\beta^{-1})$, and the derivatives w.r.t.\ $(W,Y)$ already occur in \eqref{heatlevel} and \eqref{heatlow}. As the order of the factors in $A_1$ and $A_2$ is arbitrary, the same argument applies when there are also derivatives w.r.t.\ $r$ and $b$.
\end{itemize}
Combining the above estimates with the fact that $1/\rho\le R\delta$, we obtain \eqref{heatlengths}. More precisely, differentiating $N$ times in any one of the directions, we get at most $N$ factors as above, each bounded by the corresponding $D_l$ times a polynomial in $1+n\rho$. Notice that, in the case where $R\delta<1$, we still have $(R\delta)^{-1}\le\rho$. Thus, even if there are fewer than $N$ factors, we can bound the product by $D_l^N$ times a polynomial in $1+n\rho$. It remains to recall that the support in $\xi$ has bounded volume and that the polynomial factors can be absorbed in the exponential by decreasing $c$.

On the other hand, by \eqref{heatlin}, the lengths in the central variable corresponding to $a$, $c$ and $(p,q)$ are bounded, respectively, by constant multiples of
\[
 R\delta/\rho,\qquad R/\beta,\qquad R\delta/\beta=R/\rho .
\]
All of them are $O(R^2)$. Since $Rn\le R^2 n\rho$, the last factor in \eqref{heatbox} is bounded by $C R^\alpha(1+n\rho)^{\alpha/2}$. Now, using the simple estimate
\[
 \sum_{\ell\ge0}\sqrt\rho\,e^{-c(2\ell+1)\rho}\lesssim\rho^{-1/2}e^{-c'\rho},
\]
we obtain, after summation in $\ell$ and over all the caps, that for each pair $(\rho,\beta)$ the corresponding weighted $L^1$-norm is bounded by
\[
 C R^\alpha\delta^{-4}(\rho\beta)^{-1}
       R^{1/2}(R\delta)^{5/2}\rho^{-1/2} e^{-c'\rho}
 = C R^{3+\alpha}\beta^{-5/2}e^{-c'\rho}.
\]
Finally, summing first in $\beta$ and then in $\rho$, we get the factors $O(R^{5/2})$ and $O(\log R)$, respectively. This proves the desired upper bound. Notice that the above series converges absolutely in the weighted $L^1$-space, and is identified with the corresponding part of the heat kernel by taking the partial Fourier transform w.r.t.\ $z$.

\paragraph{Proof of the lower bound.}
To simplify the notation we write $R=t$ in the proof of the lower bound, where $t>0$ is sufficiently large. The preceding proof suggests that, in order to obtain the logarithmic term, we should consider simultaneously several values of $r$ with $|b|\sim R^{-1}$. More precisely, for each positive odd integer $n$ such that
\[
 R^{1/10}\le n\le R^{1/8},
\]
we shall construct a test function $V_n$ supported, after partial Fourier transformation, where $r\sim n^{-1}$. The lower restriction on $n$ allows us to replace any error of order $O_N(n^{-N})$ for all $N$ by $O_N(R^{-N})$ for all $N$.

We set $W=PX$, $Y=P^\perp X$, $a=nr$ and $s=Rb$. Let $s_0>0$ be a sufficiently small constant and $\chi_1(a),\chi_2(s),\chi_3(|Y|^2/R^2)$ be nonnegative smooth cut-off functions supported in small neighborhoods of $1,s_0,1$, respectively, and equal to $1$ in smaller neighborhoods of the corresponding points. Moreover, let $\kappa$ be a nonnegative smooth function of integral $1$ supported in a sufficiently small neighborhood of $\pi/2$. We put
\begin{align*}
 D_n^r(W)&=\int \kappa(\tau)e^{-in\tau}p^r_{1-i\tau/r}(W)\,d\tau,\\
 \widehat V_n(X,\mu)&=\chi_1(a)\chi_2(s)\chi_3(|Y|^2/R^2)
      e^{iRnr}D_n^r(W)p_{1-iR}^b(Y).
\end{align*}
Notice that in the Laguerre expansion of $D_n^r$ the coefficient corresponding to $m$ contains the Fourier transform of $\kappa$ evaluated at $n-m$, which is rapidly decreasing in $|m-n|$. We first calculate the scalar product of $h_{1-iR}$ and $V_n$, before introducing a further cut-off function in $W$.

By the orthogonality of the Laguerre functions, the integration w.r.t.\ $W$ in the Plancherel formula gives
\[
 \frac r{2\pi}\sum_{\substack{m\ge1\\m\ {\rm odd}}}
 e^{-2mr} e^{iR(m-n)r}\,
 \overline{\int\kappa(\tau)e^{i(m-n)\tau}\,d\tau}.
\]
Moreover, by \eqref{mehler2}, the integral of $\chi_3 |p_{1-iR}^b|^2$ w.r.t.\ $Y$ is comparable to $1$ uniformly for $s$ in the support of $\chi_2$. In polar coordinates the measure $d\mu$ is $n^{-5}R^{-1}$ times a uniformly smooth density in $a,s$ and the angular variables, bounded below by a positive constant. Thus the term with $m=n$ gives a lower bound of order $n^{-6}R^{-1}$. As for $m\ne n$, we integrate by parts w.r.t.\ $a$. Each integration by parts gives a factor $O(n/(R|m-n|))$, in view of the uniform boundedness of $(m/n)^j e^{-2ma/n}$ for any fixed $j$. Consequently the sum of these terms is $O_N(R^{-N})$ for all $N$.

We next show that the above estimate remains valid if we insert in $\widehat V_n$ a nonnegative smooth cut-off function of $C=|W|^2/n^2$, compactly supported in $(0,\infty)$ and equal to $1$ in a neighborhood of the set
\[
 \{C>0:\ aC\csc^2\tau/4=1,\ a\in\supp\chi_1,\ \tau\in\supp\kappa\}.
\]
Indeed, it follows from \eqref{mehler2} that the oscillatory integral defining $D_n^r$ has a factor $n^{-1}$ and phase
\[
 n(-\tau-aC\cot\tau/4).
\]
Expanding $\coth(a/n-i\tau)$ by Taylor's formula, we see that the first term of its real part gives $-a^2 C\csc^2\tau/4$ in the exponent. Hence the remaining amplitude, together with its derivatives of any fixed order w.r.t.\ $a,\tau,C$, is bounded by $C_j e^{-cC}$ for some $c>0$. On the support of the complementary cut-off function the absolute value of the derivative of the phase w.r.t.\ $\tau$ is bounded below by a positive constant times $n(1+C)$. Integrating by parts successively w.r.t.\ $\tau$ and using the fact that $\|p^r_{1-iR}\|_2=\|p_1^r\|_2\lesssim1$, we obtain an error of order $O_N(R^{-N})$ for all $N$. We still use $V_n$ to denote the resulting test function. In conclusion, we have proved that
\begin{equation}\label{logpair}
 \Re\langle h_{1-iR},V_n\rangle\gtrsim n^{-6}R^{-1}.
\end{equation}

\paragraph{Localization of $V_n$ in the central variable.}
In order to sum the estimates in \eqref{logpair}, it remains to study the size of $V_n$ and its dependence on $n$. For this purpose we set
\[
 A=|X|^2/R^2,\qquad Z^\pm=z^\pm/R^2,\qquad U=\omega\cdot Z^+,\qquad V=\theta\cdot Z^- ,
\]
where $\omega=u/|u|$ and $\theta=v/|v|$. Notice that $A$ is close to $1$ on the support of the amplitude. By the Fourier inversion formula, $V_n$ is given by an oscillatory integral with a factor $n^{-6}R^{-2}$ and phase
\begin{equation}\label{logphase}
 a\left(R+\frac{R^2}{2n}(U+V)\right)
 +R\left(\frac{s}{2}(U-V)-\frac A4s\cot s\right)
 +n\left(-\tau-\frac{a C}{4}\cot\tau\right).
\end{equation}
Here we have replaced $|Y|^2$ by $|X|^2$ in the phase coming from $p_{1-iR}^b$. Since $|W|^2=n^2 C$, the error is a smooth function of order $O(n^2/R)$ which can be included in the amplitude. The derivatives of the amplitude w.r.t.\ $a,s,\tau$ and the angular variables rescaled by $n/R$ are uniformly bounded. For the last assertion it suffices to recall the identity
\[
 C=\frac A4\left|\frac Rn(\omega+X\theta X^{-1})\right|^2
\]
together with the restriction on $C$.

Let us explain in detail how to localize $V_n$. To begin with, we fix the angular variables. Since $(-s\cot s)'>0$ near $s_0$, by integration by parts w.r.t.\ $s$ we obtain an error of order $O_N(R^{-N})$ for all $N$ unless $(U-V)/2$ belongs to a fixed compact subinterval of $(-\infty,0)$. Similarly, integrating by parts w.r.t.\ $a$, we may assume that
\[
 |R+R^2(U+V)/(2n)|\le C_1n
\]
for some sufficiently large constant $C_1$. Notice that at this stage no further angular cut-off function has been introduced. In particular, if the above two restrictions hold simultaneously for some $(\omega,\theta)$, then both $|Z^+|$ and $|Z^-|$ are bounded below by a positive constant.

We claim that it suffices to consider the case where $\omega$ and $\theta$ are within a distance $Mn/R$ of one of the poles of their respective spheres with axes $Z^+$ and $Z^-$, where $M$ is sufficiently large. Indeed, in the remaining region we use a partition of unity with bounded overlap on angular balls of radius $cn/R$. Suppose for instance that $\omega$ is away from both poles. In the rescaled variables the norm of the gradient of the term containing $U$ in \eqref{logphase} is comparable to $R|Z^+|$ times the sine of the angle between $\omega$ and $Z^+$. This dominates the contribution of order $O(n)$ from the last term of \eqref{logphase}, since the sine is bounded below by a constant times $Mn/R$. By the same observation, the higher order derivatives of the phase in these variables are bounded by a constant times the norm of the gradient. Thus, integrating by parts successively in the rescaled angular variables, we get arbitrary decay in $n$ and hence in $R$. The argument for $\theta$ is similar.

For simplicity, in the rest of the proof we use $u,v$ to denote the signed values of $|Z^+|,|Z^-|$ at a given pair of poles. By the above two restrictions at fixed angles, $U,V$ have to be bounded somewhere in the corresponding neighborhoods for the integral to contribute. This implies the boundedness of $u,v$ as well. It follows from Taylor's formula that $U-u,V-v=O(n^2/R^2)$ in these neighborhoods. Inserting this into the two restrictions, we obtain
\[
 u<0<v,\quad |u|,|v|\sim1,\qquad
 |d_n|\lesssim1,\qquad d_n=\frac1n\left(R+\frac{R^2}{2n}(u+v)\right).
\]
More precisely, if one of the above conditions fails with suitably enlarged constants, the integral over the corresponding pair of neighborhoods is $O_N(R^{-N})$ for all $N$. The key point is that
\[
 |n+R(u+v)/2|\lesssim n^2/R=o(1).
\]
In other words, for each fixed $z$ and each choice of signs, at most one $n$ can satisfy the above restrictions.

\paragraph{Estimate of $V_n$ near the poles.}
We denote the poles under consideration by $\omega_0,\theta_0$ and fix isometric inclusions $B_+,B_-$ of $\R^2$ into the corresponding tangent planes. By orthogonal projection onto these planes, we introduce the local coordinates $(n/R)w_\pm$, where $w=(w_+,w_-)$ varies in a fixed bounded subset of $\R^4$. We set $O_X\theta=X\theta X^{-1}$ and
\[
 V_0=(R/n)(\omega_0+O_X\theta_0),\qquad
 C_0(w)=\tfrac A4|V_0+B_+w_++O_X B_-w_-|^2 .
\]
Recall that $C$ is bounded from above and below by positive constants. Hence, whenever the support of the amplitude in these coordinates is nonempty, $V_0$ is bounded, $C=C_0+O_{C^j}(n/R)$ for any fixed $j$, and $C_0$ is bounded below by a positive constant on the support. Moreover, up to a smooth error with uniformly bounded derivatives, the phase in \eqref{logphase} can be written as
\[
 R\left(s(u-v)/2-As\cot s/4\right)+n\big(a(d_n+F(w,\tau))-\tau\big),
\]
where
\[
 F(w,\tau)=-\tfrac14\big(u|w_+|^2+v|w_-|^2+C_0(w)\cot\tau\big).
\]
Indeed, by Taylor's formula the error is $O_{C^j}(n^2/R+n^3/R^2)$ in the above variables. Now the second derivative test applied to the integral w.r.t.\ $s$ yields a factor $R^{-1/2}$. Since the term multiplied by $R$ is independent of $(w,a,\tau)$, the same estimate holds for the derivatives w.r.t.\ these variables of the resulting amplitude.

We next apply the method of stationary phase w.r.t.\ $(w,a,\tau)$. To this end, notice that $F_{ww}$ is uniformly invertible provided that $\supp\kappa$ is sufficiently close to $\pi/2$. This follows from the boundedness of the Hessian of $C_0$ and the fact that the positive lower bounds for $|u|$ and $|v|$ can be fixed in advance by the restriction obtained from integration w.r.t.\ $s$. At any critical point of $a(d_n+F(w,\tau))-\tau$ we have $F_w=0$ and $aF_\tau=1$. Thus, expanding the determinant of the Hessian along the row corresponding to $a$, we get
\[
 -F_\tau^2\,\det(a F_{ww}),
\]
which is bounded away from zero. Hence the stationary phase estimate in these six variables gives a factor $n^{-3}$, uniformly by compactness of the parameters and integration by parts away from the critical points. Recalling that the change of the angular variables gives a factor $(n/R)^4$, we obtain
\[
 |V_n(X,z)|\lesssim n^{-6}R^{-2}(n/R)^4R^{-1/2}n^{-3}
 =n^{-5}R^{-13/2}
\]
and, as we have seen above, the left-hand side is $O_N(R^{-N})$ for all $N$ unless the separation condition holds. Consequently,
\[
 \Big\|\sum_n n^5 V_n\Big\|_\infty\lesssim R^{-13/2}.
\]
Combining this with \eqref{logpair}, we obtain
\[
 \|h_{1-iR}\|_1\gtrsim R^{11/2}\sum_n n^{-1}\gtrsim R^{11/2}\log R ,
\]
where both sums are taken over the positive odd integers in the indicated range. The case of negative $t$ follows by complex conjugation. Finally, for bounded $t$ it suffices to recall that the integral of $h_{1-it}$ is equal to $1$. This completes the proof.
\end{proof}

As an application of Proposition~\ref{heatfixed}, we have the following slightly more general version of Theorem~\ref{powerfront}.

\begin{corollary}\label{powerexact}
Let $G=\G_6^k\times H$ be endowed with the product metric, where $k\ge1$ and $H$ is a step-two Carnot group or a Euclidean space, possibly trivial. Suppose that \eqref{weighted} holds on $H$ for any order greater than $u$, with $u=0$ if $H$ is trivial. Then \eqref{weighted} holds on $G$ for any
\[
 s>(11k+1)/2+u .
\]
In particular, if $u=\dim H/2$, we have
\[
 \varsigma(\cL_G)=\varsigma_{\rm w}(\cL_G)
 =\varsigma_{\rm mult}(\cL_G)=\frac{11k+1+\dim H}{2}
 =\frac d2+\frac{k+1}{2}.
\]
\end{corollary}
\begin{proof}
We first show that, for any $v>u$ and $\alpha>0$ sufficiently small,
\[
 \|h_{1-it}^H\|_{1,\alpha}\lesssim R^v,\qquad R=2+|t|.
\]
Indeed, let $\chi$ be a smooth function with compact support, equal to $1$ in a neighborhood of the origin. For the part corresponding to $\chi(R\lambda)$, we get an upper bound of order $O(R^{\alpha/2})$ by dilation and the uniform boundedness of the Schwartz seminorms of the kernels associated to a bounded family of smooth multipliers with support in a fixed compact set (cf.\ \cite{H}). Here the uniformity follows also from the closed graph theorem, since convergence in the space of test functions implies convergence of the corresponding operators in the operator norm on $L^2$.

For the remaining part, we use a smooth dyadic partition of unity at scales $a=2^j/R$, $j\ge0$. After rescaling to a fixed annulus, we see by differentiation and interpolation that the $H^v$-norm of the product of the cut-off function and $e^{-(1-it)a\lambda}$ is $O(e^{-ca}(Ra)^v)$. Hence, using the scaling property and \eqref{weighted}, we obtain the desired estimate by observing that the sum of the corresponding weighted $L^1$-norms is bounded by
\[
 C\sum_{a\ge R^{-1}}\max(1,a^{-\alpha/2})e^{-ca}(Ra)^v
 \lesssim R^v,\qquad \alpha<2v .
\]
Clearly, when $H$ is trivial, the norm is equal to $1$.

Now let $F$ be supported in a fixed compact subinterval of $(0,\infty)$ and put $B(\lambda)=e^\lambda F(\lambda)$. It follows from the Fourier inversion formula and the observation at the beginning of this section that
\[
 K_F=(2\pi)^{-1}\int_{\R}\widehat B(t)\,
       (h_{1-it}^{\G_6})^{\otimes k}\otimes h_{1-it}^{H}\,dt .
\]
Since the weight on the product is bounded by the product of the corresponding weights, we may apply Proposition~\ref{heatfixed} to each copy of $\G_6$. More precisely, choosing first $v>u$ and then $\alpha>0$ sufficiently small such that $11k/2+k\alpha+v+1/2<s$, we obtain by the Cauchy--Schwarz inequality w.r.t.\ $t$ that
\[
 \|K_F\|_{1,\alpha}\lesssim
 \int |\widehat B(t)|R^{11k/2+k\alpha+v}(\log R)^k\,dt
 \lesssim_s\|F\|_{H^s}.
\]
Arguing as in Section~\ref{sum}, we get the corresponding weak type $(1,1)$ estimate. Applying the above estimate to the spectrally localized half-wave, and using the comparison in Section~\ref{finalsec}, we obtain the same upper bound for $\varsigma_{\rm w}$ and $\varsigma_{\rm mult}$. In the case where $u=\dim H/2$, the reverse inequalities follow from Theorem~\ref{alllower} and the fact that $\varsigma_{\rm w}\le\varsigma_{\rm mult}$. Finally, applying Theorem~\ref{thm} to the factors of $H$ in Theorem~\ref{powerfront}, we conclude the proof of the latter theorem as well.
\end{proof}

\section{Direct products of \texorpdfstring{$\G_5$ and $\G_6$}{G5 and G6}}\label{mixedsection}

In this section we shall determine the three indices in the presence of one or several copies of $\G_5$. Recall that in Section~\ref{anylower} we have chosen the first frequency to be of order $1$ and the second one of order $R^{-1}$. In the case of $\G_5$, it turns out that we have also to take into account the part where \emph{both} frequencies tend to $0$, more precisely, where they are of orders $R^{-1/2}$ and $R^{-1}$, respectively. This will explain the occurrence of $19/4$ in the following theorem.

\begin{theorem}\label{mixedsharp}
Let $a\ge1$ and $b\ge0$ be integers and let $H$ be as in Corollary~\ref{exactwave}. Then, for $G=\G_5^a\times\G_6^b\times H$ endowed with the product metric, we have
\[
 \varsigma(\cL_G)=\varsigma_{\rm mult}(\cL_G)=\varsigma_{\rm w}(\cL_G)
 =\frac{\dim H}{2}+\frac{19a}{4}
 +\begin{cases}
 1/4,& b=0,\\
 11b/2+1/2,& b\ge1 .
 \end{cases}
\]
Moreover, the corresponding lower bounds hold for any step-two Carnot group $H$ or any Euclidean space $H$ (possibly trivial). Here and in the sequel, $\G_5$ is endowed with the particular metric in \eqref{quat}.
\end{theorem}

\subsection{Proof of the upper bounds}
We first establish the following counterpart of Proposition~\ref{heatfixed} on $\G_5$
\begin{equation}\label{fiveheat}
 \|h_{1-it}^{\G_5}\|_{1,\alpha}
 \lesssim R^{19/4+\alpha},\qquad
 R=2+|t|,\quad 0\le\alpha\le1 .
\end{equation}
For our purpose, it will be convenient to consider at the same time the case where $t$ varies in an interval of length $\sqrt R$ with center $t_0=O(R)$. In this case $R$ is fixed, $|t|\lesssim R$, and we shall require that the translations in \eqref{heatbox} be independent of $t$ in the interval. We shall see below why this additional requirement is useful.

We continue to use the notation in the proof of Proposition~\ref{heatfixed}. Notice that the second sphere is now $S^1$, so that we have $O(\delta^{-3})$ caps, with three angular variables in \eqref{heatlin}. Arguing as in that proposition, with five central variables, we see that the contribution of the ball about the origin and that of the annuli away from the cone, where $J_\mu$ is of full rank, are both $O(R^{9/2+\alpha})$.

It remains to consider a neighborhood of the cone. We keep the horizontal lengths in \eqref{heatlengths} and take $D_c=R$, with length $R\delta$ for each of the three angular variables. For the sake of brevity, we omit for the moment the common factor $O(R^\alpha)$ due to the weight, as well as factors decreasing exponentially in $\rho$. We distinguish the following two cases.
\begin{itemize}
\item In the case $\rho\le R^{-1/2}$, we take $D_a=R$ in \eqref{heatlin} and treat all the levels of the first oscillator together. The normalized $L^2$ norm is bounded. As for the derivatives, it suffices to use \eqref{heatlow} also in the first plane, with $\beta$ replaced by $\rho$. Indeed, the derivatives of $r$ w.r.t.\ $a$ are $O(\rho)$, and those w.r.t.\ $c,p,q$ are $O(\rho\delta^2)$. The estimates resulting from the change of frame are the same as before. Hence, for the given $\rho$ and $\beta$, we obtain the upper bound
\[
 C\delta^{-3}(\rho\beta)^{-1}R(R\delta)^{3/2}
 = C R^{5/2}\rho^{1/2}\beta^{-5/2}\lesssim R^{19/4}.
\]
\item In the case $\rho>R^{-1/2}$, we separate the levels of the first oscillator. For the level indexed by $n$ we take out the factor $e^{it_0 n\rho a}$, which amounts to a translation, and put $D_a=\sqrt R+R\delta$. Indeed, in comparison with \eqref{heatlengths}, the only additional term in the phase is $(t-t_0)n\rho a$, whose derivative w.r.t.\ $a$ is $O(\sqrt R\,n\rho)$. It follows from the weighted Plancherel estimates, after summation w.r.t.\ the levels, that the contribution in this case is bounded by
\[
 C\delta^{-3}(\rho\beta)^{-1}R^{1/2}(R\delta)^{3/2}
       \rho^{-1/2}D_a^{1/2}
 = C R^2\beta^{-5/2}D_a^{1/2}\lesssim R^{19/4}.
\]
Here we have used $D_a\lesssim\sqrt R(1+R\beta)$ and $R\beta\ge1$. Notice also that $D_a/\rho=O(R^2)$, which allows us to use the same weight as before.
\end{itemize}
Let us return to \eqref{fiveheat}. For fixed $t$ we can choose $t_0=t$, and hence $D_a=R\delta$ in the second case. The last upper bound then becomes $CR^{5/2}\beta^{-2}\rho^{-1/2}$. Thus the summation w.r.t.\ $\rho$ amounts to summing two geometric series, with terms proportional to $\rho^{1/2}$ for $\rho\le R^{-1/2}$ and to $\rho^{-1/2}$ for $\rho>R^{-1/2}$. Summing further over $\beta\ge R^{-1}$ and taking into account the weight $O(R^\alpha)$, we obtain \eqref{fiveheat}. In particular, there is no logarithmic factor in this estimate. When $t$ varies in the above interval, we keep $D_a=\sqrt R+R\delta$ in the second case and allow a logarithmic factor in the summation w.r.t.\ $\rho$.

If $b\ge1$, by using \eqref{fiveheat} for each copy of $\G_5$ in the proof of Corollary~\ref{powerexact}, we obtain the desired weighted estimate.

We are left with the case $b=0$. Observe that a direct application of the Cauchy--Schwarz inequality to the integral w.r.t.\ time, as in Corollary~\ref{powerexact}, would give $1/2$ in place of $1/4$ in Theorem~\ref{mixedsharp}. To overcome this difficulty we proceed as follows.

With the notation of Section~\ref{sum}, we divide the support of the Fourier transform of $P_Ru$ into intervals of length $\sqrt R$ with disjoint interiors. Let $t_\nu$ be their centers and $u_\nu$ the functions obtained by restricting the Fourier transform to the corresponding intervals and taking the inverse Fourier transform. Setting $B_\nu=\|u_\nu\|_2$, we have
\[
 \sum_\nu B_\nu^2=B_R^2,\qquad
 \int|\widehat{\chi u_\nu}(t)|
 (1+|t-t_\nu|/\sqrt R)^N\,dt\lesssim_N R^{1/4} B_\nu .
\]
Indeed, the first equality follows from Plancherel's formula, and for the second estimate it suffices to apply the Cauchy--Schwarz inequality on each interval before taking the convolution with $\widehat\chi$. For $e^{-\lambda}\chi u_\nu$ we use in each copy of $\G_5$ the above decomposition with $t_0=t_\nu$, and in $H$ the one in Section~\ref{sum}. By the spectral support of the multiplier, only bounded frequencies occur and, whenever the levels are separated, $n\rho\lesssim1$.

Let us explain in some detail how to estimate the $L^2$ norm on each of the resulting sets. We denote by $\mathcal P$ its support in the central frequency variables before the change of coordinates, and by $\Pi$ the product of the projections on the chosen levels of the first oscillators, with the identity in the remaining factors. We claim that
\[
 \big\|\mathbf1_{\mathcal P}\Pi\widehat K_{e^{-\lambda}\chi u_\nu}\big\|_2
 \lesssim |\mathcal P|^{1/2} B_\nu\prod_{\rm separated}\sqrt{\rho_i}.
\]
As before, we may enlarge the supports to sectors of comparable volume. Recall that the dilations used in the proof of Lemma~\ref{mass} intertwine the projections corresponding to the same level. Moreover, by the formula for the norm of the Laguerre function in Proposition~\ref{heatfixed}, the spectral mass at the origin on each such level in the first plane is $r_i/(2\pi)$. For the remaining oscillators the spectral mass on a bounded interval is uniformly bounded. Applying the proof of Lemma~\ref{mass} to the image of the product of these measures under the sum map, we obtain the desired estimate, since $\mathcal P^*$ is contained in sectors of comparable volume. Notice that, on the rotation-invariant kernel, the orthogonal spectral projections of the first oscillators give precisely the terms considered above.

As for the normalized pure moments of order $N$, it follows from the estimate for $\widehat{\chi u_\nu}$ and the preceding derivative estimates that the same bound holds with an additional factor $O_N(R^{1/4})$. In fact, when $t$ lies outside the interval, the conjugation formulas and the expression of the remaining linear term in the phase show that the derivative bounds increase at most by a fixed power of $1+|t-t_\nu|/\sqrt R$. Here the moments in the central variables are taken after the translations.

We point out that in the coordinates of \eqref{heatbox} the factor $|\mathcal P|^{1/2}$ for the corresponding variables cancels, up to a multiplicative constant, the Jacobian factor $|\det M|^{-1/2}$. This follows from \eqref{heatlin}, even for the smallest $\beta$. Consequently, by interpolation as in \eqref{onepatch}, we can make the extra power of $R$ arbitrarily small by taking $N$ sufficiently large and $\alpha$ sufficiently small. Since the contribution of $H$ is bounded by $R^{\dim H/2+\varepsilon}$ up to a constant by Section~\ref{sum}, we get, for any $\varepsilon>0$ and some $\alpha>0$,
\[
 \|K_{e^{-\lambda}\chi u_\nu}\|_{1,\alpha}
 \lesssim_\varepsilon R^{19a/4+\dim H/2+\varepsilon} B_\nu.
\]
Finally, since the number of intervals is $O(\sqrt R)$, an application of the Cauchy--Schwarz inequality in $\nu$ yields the factor $R^{1/4}$. The upper bounds now follow by summing w.r.t.\ $R$ and using \eqref{comparewave}.

\subsection{An oscillatory integral associated with \texorpdfstring{$\G_5$}{G5}}
In order to show the sharpness of the upper bounds, we shall first consider a single copy of $\G_5$. In what follows, $R=L^2$ with $L$ sufficiently large, and $t$ varies in a fixed small neighborhood of $1$. In view of the two geometric series in the proof of \eqref{fiveheat}, it is natural to introduce the following change of variables
\[
 r=\lambda/L,\qquad b'=s/L^2,\qquad x=X/L^2,\qquad
 A=|x|^2,\qquad C=L^2|P x|^2.
\]
Here $b'$ is the signed second frequency and $\lambda$ a radial variable. For $x\ne0$ let $O_x\theta=x\theta x^{-1}$, and let $\theta'$ be a unit tangent vector to the circle at $\theta$. Introducing $V$ as below, we see from the expression of $P$ in Section~\ref{counter} that
\[
 V=L(\omega+O_x\theta),\qquad C=A|V|^2/4.
\]
We fix two sufficiently small positive constants $s_0$ and $\epsilon_0$. Let $c_L$ be a product of smooth cut-offs localizing $\lambda,s,|x|,|V|$ and $V\cdot O_x\theta'$ near $1,s_0,\epsilon_0,1$ and $0$, respectively. We include in $c_L$ a smooth $\pi$-periodic cut-off localizing $\tau=Lt\lambda\bmod\pi$ near $\pi/2$. All these functions take values in $[0,1]$ and are equal to $1$ on smaller neighborhoods, which in the indicated variables may be chosen independently of $L$.

For later use, we observe that, for fixed angles, the set of the above $X$'s has volume $O(L^6)$, and the volume is comparable to $L^6$ even if we use the smaller neighborhoods for the horizontal variables. Indeed, by differentiating the quaternionic conjugation, we see that the mapping $x/|x|\mapsto O_x\theta$ from $S^3$ to $S^2$ is a submersion. Near $-\omega$ the two local coordinates on $S^2$ vary on the scale $L^{-1}$, whereas the coordinate along the fiber can vary in a small fixed interval. At the midpoint of the latter interval we choose the direction of the rescaled displacement perpendicular to $O_x\theta'$. It then suffices to take a sector of fixed positive opening about this direction and to shorten the fixed interval if necessary. All the choices can be made uniformly on a small neighborhood of the given angles, to which we shall restrict ourselves in the sequel.

\begin{lemma}\label{shrinksup}
Let $W=PX$, $Y=P^\perp X$ and put
\[
 U_t(X,\mu)=p_{1-iL^2t}^{r}(W)\,p_{1-iL^2t}^{b'}(Y).
\]
Then, with $c_L$ as above, we have uniformly in $X,z$ and $t$
\[
 \left|\int e^{iz\cdot\mu} c_L U_t(X,\mu)\,d\mu\right|
 \lesssim L^{-31/2}.
\]
\end{lemma}
\begin{proof}
We first write $Lt\lambda=\pi j+\tau$, $0\le\tau<\pi$. In the above polar coordinates the density is $L^{-6}$ times a smooth positive bounded function, and the two factors in front of the exponentials in Mehler's formula give, up to a smooth factor, $(-1)^jL^{-3}$. Setting $Z^\pm=z^\pm/L^4$, $U=\omega\cdot Z^+$ and $V_1=\theta\cdot Z^-$, we get from \eqref{mehler2} the following expression for the phase
\begin{equation}\label{shrinkphase}
 L^3\lambda (U+V_1)/2+
 L^2\big(s(U-V_1)/2-As\cot(ts)/4\big)
 -L\lambda C\cot(\tau)/4 .
\end{equation}
The amplitude left over is a uniformly smooth function of $\lambda,s,\tau,V,x$, the angles and $L^{-1}$ on the support of $c_L$. Indeed, $|W|^2=L^2 C$ and $|Y|^2=L^4 A-L^2C$. Expanding the first hyperbolic cotangent at $-i\tau$, we obtain $-\lambda^2 C\csc^2\tau/4$ as the leading real term in the exponent, with a smooth bounded remainder. In the second plane we use the expansion w.r.t.\ $L^{-2}$ as before. The estimates hold also for the derivatives, since both sines are bounded away from zero.

We now determine the region where the integral may have a non-negligible contribution. For fixed angles, since $(-s\cot(ts))'>0$ on the support, repeated integration by parts w.r.t.\ $s$ gives $O_N(L^{-N})$ for any $N$ unless $(U-V_1)/2$ belongs to a fixed compact subinterval of $(-\infty,0)$. Similarly, on each period we use $\lambda=(\pi j+\tau)/(Lt)$ and integrate by parts w.r.t.\ $\tau$. By \eqref{shrinkphase} the derivative of the phase w.r.t.\ $\tau$, divided by $L$, equals
\[
 L(U+V_1)/(2t)+\lambda C\csc^2\tau/4+O(L^{-1}).
\]
and the higher derivatives divided by $L$ are bounded. Thus we may also assume that $L(U+V_1)/2$ belongs to a fixed compact subinterval of $(-\infty,0)$. Notice that there are $O(L)$ periods and that the Jacobian on each of them is $O(L^{-1})$. In particular, if either $|Z^+|$ or $|Z^-|$ is sufficiently small, the two conditions cannot hold simultaneously, and the desired estimate follows. Up to now the argument applies for each fixed pair of angles and no additional angular cut-off is needed.

Suppose henceforth that both radii are bounded from below by a positive constant. We claim that, modulo an error $O_N(L^{-N})$ for any $N$, it suffices to restrict each angular variable to an $M/L$-neighborhood of one of the two poles determined by $Z^\pm$, where $M$ is a sufficiently large constant.

Indeed, writing $\sigma$ for the sine of the angle with the corresponding axis, we see from \eqref{shrinkphase} that the angular gradient of the terms linear in the height has length comparable to $L^3|Z^\pm|\sigma$. On the other hand, the gradient of the last term is $O(L^2)$ and its derivatives of order $l$ are $O_l(L^{l+1})$ on the support. We use a smooth partition of unity with bounded overlap on angular balls of radius $c/L$. In coordinates rescaled by $L$, outside the above neighborhoods the gradient of the phase has length at least $cL^2|Z^\pm|\sigma\gtrsim L$, all higher derivatives being bounded by a constant times the same quantity. Since the rescaled derivatives of the amplitudes are bounded, repeated integration by parts implies our claim, uniformly also for arbitrarily large radii.

On each of the remaining pairs of neighborhoods, we denote by $u,v$ the signed radii at the poles and set $d_0=L(u+v)/2$, $e_0=(u-v)/2$. We may suppose that $d_0,e_0$ belong to fixed compact subintervals of $(-\infty,0)$. To see this, notice that if the two preceding conditions hold at some pair of angles, then $U,V_1$ are bounded, and hence so are $u,v$, since the angles are within $O(L^{-1})$ of their poles. Replacing $U,V_1$ by $u,v$ in the conditions introduces errors of orders $O(L^{-1})$ and $O(L^{-2})$, respectively, in $d_0$ and $e_0$. If the enlarged intervals do not contain $d_0,e_0$, the preceding argument with the angles fixed applies throughout the corresponding neighborhoods. In particular, it remains to consider $u<0<v$.

Let $\omega_0,\theta_0$ denote the two poles under consideration. By orthogonal projection onto the tangent planes at $\omega_0,\theta_0$, respectively, we introduce local coordinates $w_+/L,w_-/L$, where $w=(w_+,w_-)\in\R^2\times\R$ varies in a bounded set. Denoting by $B_+,B_-$ the associated isometric inclusions into the tangent planes, we put
\[
 V_0=L(\omega_0+O_x\theta_0),\qquad
 C_0(w)=\tfrac A4|V_0+B_+w_++O_x B_-w_-|^2,\qquad
 g(w)=-\tfrac14(u|w_+|^2+v|w_-|^2).
\]
Whenever the support under consideration is nonempty, $V_0$ is bounded and $C=C_0(w)+O_{C^\infty}(L^{-1})$. Setting $\lambda_j=\pi j/(Lt)$, by Taylor's formula we can rewrite \eqref{shrinkphase}, up to a smooth bounded term, as
\[
 L^2\big(\lambda_j d_0+s e_0-As\cot(ts)/4\big)
 + L\big(d_0\tau/t+\lambda_j F(w,\tau)\big),
 \qquad F(w,\tau)=g(w)-C_0(w)\cot\tau/4 .
\]
We point out that the remainder as well as the amplitude has bounded derivatives even w.r.t.\ $\lambda_j$, considered as a continuous parameter in a fixed compact interval. The change of angular variables gives the factor $L^{-3}$, and the substitution of $\tau$ for $\lambda$ gives $(Lt)^{-1}$ on each period.

Let us show that the Hessian matrix of $F$ w.r.t.\ $(w,\tau)$ is uniformly invertible. At $\tau=\pi/2$, the $ww$ block of $F''$ is $g''=\operatorname{diag}(-u/2,-u/2,-v/2)$ and its Schur complement is
\[
 -\tfrac1{16}(\nabla C_0)^T(g'')^{-1}\nabla C_0 .
\]
The absolute value of this quantity is bounded from below by a positive constant. In fact, since $|V|$ is close to $1$ and $V\cdot\omega=|V|^2/(2L)$, the norm of the first two components of $\nabla C_0$ is comparable to $A$. The last component can be made arbitrarily small compared with $A$ by our choice of the cut-off in $V\cdot O_x\theta'$. Recalling that $|u|/v$ tends uniformly to $1$, we obtain the assertion at $\pi/2$. Now the compact intervals for $u,v$ can be chosen in advance for a fixed neighborhood of $\pi/2$. Hence, by taking a smaller neighborhood if necessary, we get the uniform invertibility of both the block and its Schur complement. Moreover, $F_\tau=C_0\csc^2\tau/4$ is bounded from below by a positive constant.

We are now in a position to apply the method of stationary phase. First, the second derivative estimate in $s$ gives $O(L^{-1})$. The same estimate holds for any fixed number of derivatives of the resulting amplitude w.r.t.\ $w,\tau,\lambda_j$, since the part of the phase depending on $s$ is independent of these variables. Next, applying stationary phase in the four variables $(w,\tau)$ with large parameter $L$, and taking out the factor $L^{-1}$ just obtained, we get a finite sum of terms of the form $L^{-2}$ times
\[
 e^{iL G(\lambda_j)} B(\lambda_j)
\]
with a remainder $O(L^{-3})$. Here $G(\lambda)$ denotes the critical value of $d_0\tau/t+\lambda F(w,\tau)$ and $B$ has compact support and uniformly bounded derivatives on the corresponding parameter neighborhood. Indeed, near each critical point we apply the implicit function theorem, and away from these neighborhoods we integrate by parts. By compactness of the parameter set a finite number of neighborhoods suffices.

It remains to study the dependence of the critical value on $\lambda$. At the critical point $F_w=0$. Denoting by $S$ the above Schur complement, we obtain by differentiation
\[
 G''(\lambda)=-F_\tau^2/(\lambda S).
\]
Consequently $|G''|$ is bounded from below by a positive constant independent of the parameters.

Finally, the product of $(-1)^j$ and $e^{iL^2\lambda_j d_0}$ can be written as $e^{i\eta j}$, where we may take $|\eta|\le\pi$. We have uniformly in $\eta$
\[
 L^{-1}\left|\sum_j e^{i\eta j+iL G(\lambda_j)}B(\lambda_j)\right|
 \lesssim L^{-1/2}.
\]
Indeed, by the Poisson summation formula we are led to integrals with phase $L(G(\lambda)+t(\eta-2\pi m)\lambda/\pi)$. For bounded $m$ we use the second derivative estimate just proved. For $|m|$ sufficiently large, two integrations by parts suffice, since $G'$ and the higher derivatives of $G$ are bounded. The remainders in the stationary phase expansion can be summed in absolute value in the normalized sum. Collecting the above estimates we get $O(L^{-9-3-1-2-1/2})$, which completes the proof.
\end{proof}

As a by-product of Lemma~\ref{shrinksup} and \eqref{fiveheat}, we obtain the precise estimate
\begin{equation}\label{exactheatfive}
 \|h_{1-it}^{\G_5}\|_1\sim(2+|t|)^{19/4}.
\end{equation}
Indeed, by complex conjugation and the fact that the integral of the heat kernel is $1$, it remains to establish the lower bound for large positive times. Taking $t=1$ in Lemma~\ref{shrinksup}, we pair $h_{1-iL^2}^{\G_5}$ with the inverse partial Fourier transform of $c_L U_t$. By Plancherel's formula the pairing is bounded from below by a positive constant times $L^{-6}$. To see this, recall that on the smaller neighborhoods the horizontal volume is comparable to $L^6$, the frequency volume to $L^{-6}$, and $|U_t|\sim L^{-3}$. In estimating the frequency volume, we have used the fact that the periodic cut-off leaves a fixed positive proportion of the $\lambda$ interval, as one sees by counting the complete periods. It follows from the lemma that the $L^1$ norm of the heat kernel is bounded from below by a constant times $L^{19/2}$, as desired.

In particular, for $a,b\ge0$ with $a+b>0$, using the product formula for the heat kernel, we deduce from \eqref{exactheatfive} and Proposition~\ref{heatfixed} that on $\G_5^a\times\G_6^b$
\[
  \|h_{1-it}\|_1\sim R^{19a/4+11b/2}(\log R)^b,\qquad R=2+|t| .
\]
Notice that each copy of the free group gives rise to one logarithmic factor. It is also interesting to compare the power of $R$ in this estimate at a fixed complex time with the corresponding index in \eqref{mixedfront}, where the integration w.r.t.\ time has to be taken into account.

\subsection{Proof of the lower bounds in Theorem~\ref{mixedsharp}}
We shall combine the two choices of frequencies made in Section~\ref{anylower} and Lemma~\ref{shrinksup}, respectively. The main point here is that the time variable is the same for all the factors.

More precisely, in $k\ge1$ factors $\G_{j_i}$, $j_i=5,6$, we choose the frequencies as in Section~\ref{anylower}, and in $l\ge1$ further copies of $\G_5$ we use the frequencies of Lemma~\ref{shrinksup}. The case $l=0$ has already been treated in Theorem~\ref{alllower}. For convenience, we shall call the first $k$ factors the ordinary ones. Let $D=\dim H$ and set
\[
 \Gamma_0=\sum_{i=1}^k j_i-(k-1)/2+D/2,\qquad
 \Gamma_*=\Gamma_0+19l/4.
\]
We claim that each of the three indices is bounded from below by $\Gamma_*$. This will give the desired conclusion. In fact, when $b\ge1$ we take the $b$ copies of $\G_6$ as the ordinary factors and put $l=a$. When $b=0$ we take one copy of $\G_5$ as the ordinary factor and put $l=a-1$.

As before, we put $R=L^2$ and $h=R^{-1}$. We use the function of Lemma~\ref{packet} on $H$, the fixed functions in \eqref{input} on the ordinary factors, and the heat kernel at time $1$ on each of the $l$ further factors. On the latter, the partial Fourier transform of the solution of the Schr\"odinger equation is precisely $U_t$ in Lemma~\ref{shrinksup}.

We shall use the multiplier in \eqref{exacttime}. Let us specify the choice of $E$. In each of the $k+l$ factors we write $A_i=|X_i|^2/R^2$ and denote by $s_i$ the rescaled second frequency. In the $l$ further factors we use also the notation $\lambda_i,C_i,\tau_i$ of Lemma~\ref{shrinksup}. We define $E$ by the formula
\begin{equation}\label{diagenergy}
 E=P_*(y_*)+1+
 \sum_{\rm all}\frac{A_i s_i^2}{4\sin^2 s_i}
 +\sum_{\rm further}\frac{\lambda_i^2 C_i}{4\sin^2\tau_i}
\end{equation}
where the right-hand side is evaluated at $s_i=s_0$ for all $i$, $A_i=1/k$ in the ordinary factors, and $A_i=\epsilon_0^2$, $\lambda_i=1$, $C_i=\epsilon_0^2/4$, $\tau_i=\pi/2$ in the remaining ones. Clearly, by choosing $\epsilon_0,s_0,P_*(y_*)$ sufficiently small, we have $1/2<E<2$.

For the sake of brevity, let $\mathfrak U_t$ denote the product of $e^{iRE/t}h_R(t)$, the $k$ factors in \eqref{prop}, the $l$ factors $U_t$ and the function $R^{D/2}e^{-iRP_*(y)/t}c_h(t,y)$ in the neighborhood of $y_*$. By \eqref{exacttime} and Lemma~\ref{packet}, the partial Fourier transform of the resulting function in this neighborhood is given by $\sqrt R\int\mathfrak U_t\,dt$ up to an error of order $O(R^{-M})$ in $L^2$, where $M$ can be taken arbitrarily large by choosing the order of approximation in the lemma in advance. We define the test function $T$ by
\[
 \widehat T=\sqrt R\int a_t\,\mathfrak U_t\,dt ,
\]
where $0\le a_t\le1$ is a product of the cut-offs in \eqref{newphase} near $r_i=A_i=1/k$, $s_i=s_0$, $|P_iX_i|^2=0$ in the ordinary factors, a cut-off near $y_*$, one near $t=1$ and the $l$ cut-offs of Lemma~\ref{shrinksup}. Each of these functions is chosen to be $1$ on a smaller neighborhood. In the first ordinary factor, we further restrict the angles and $X_1/|X_1|$ to the neighborhood in Lemma~\ref{incidence}. Indeed, for $\G_j$, the choice $w=(\omega,\theta)/2$ and $n=(\omega,-\theta)/2$ in \eqref{linearcentral} gives precisely our polar coordinates. This last restriction preserves the preceding estimates for the horizontal volume and will be useful in the proof of Proposition~\ref{waveend} below. We extend the function by zero outside the neighborhood of $y_*$.

It follows from Lemma~\ref{shrinksup} that for fixed $t$ the contribution of the $l$ further factors to the $L^\infty$ estimate is bounded by $C L^{-31l/2}$. Recall that in the proof of \eqref{newinfty} we have taken absolute values in the integral w.r.t.\ $t$ after inverting the partial Fourier transform. In particular, the integration w.r.t.\ the first radial variable still gives the factor $(1+|Rt+c_1|)^{-2}$. We obtain
\begin{equation}\label{mixedsup}
 \|T\|_\infty\lesssim R^{D-k-\Gamma_0} L^{-31l/2}.
\end{equation}

There is, however, a difficulty in estimating the pairing, since the cut-offs introduced in Lemma~\ref{shrinksup} depend on $t$. To overcome it, we shall integrate first w.r.t.\ the radial variable $r_1$. More precisely, denoting by $\mathcal H_R$ the exact output of the multiplier, we claim that
\begin{equation}\label{mixedpair}
 |\langle\mathcal H_R,T\rangle|\gtrsim M_R^*,\qquad
 \|T\|_2^2\lesssim M_R^*,\qquad
 M_R^*=R^{D-k}L^{-6l}.
\end{equation}
We first replace the partial Fourier transform of $\mathcal H_R$ by the approximation given above. Denoting by $t'$ the time variable in the definition of $T$, we make the change of variables $t=t'+v/R$ in the other integral. The Jacobian $R^{-1}$ cancels the product of the two factors $\sqrt R$. On the support of the test function in the horizontal and frequency variables, $|\mathfrak U_t|$ is bounded by a constant times
\[
 B_*=R^{D/2-k}L^{-3l}
\]
uniformly even when $\tau_i(t)$ approaches a pole. In fact, in each of the $l$ further factors, $C_i$ is bounded from below by a positive constant. Hence, by considering the real part of the hyperbolic cotangent in Mehler's formula, we see that the absolute value of the kernel in the first plane is bounded by
\[
 \frac{C L^{-1}}{\sqrt{\sin^2(Lt\lambda_i)+L^{-2}}}
 \exp\left(-\frac{c}{\sin^2(Lt\lambda_i)+L^{-2}}\right),
\]
which is $O(L^{-1})$. The other estimates follow directly from the corresponding formulas.

After taking out the factor $e^{iv r_1}$ in $\mathfrak U_t\overline{\mathfrak U_{t'}}$, the derivatives w.r.t.\ $r_1$ of the remaining expression up to order $N$ are $O_N(B_*^2)$, and the same is true in the presence of the cut-offs. Thus, by integration by parts w.r.t.\ $r_1$, we obtain the bound $C_N B_*^2(1+|v|)^{-N}$. Moreover, the volume of the support in the remaining space and frequency variables is $O(R^k)$. Indeed, each ordinary factor gives $O(R)$ and each further factor gives $O(L^6L^{-6})$. Since $M_R^*=B_*^2R^k$, this proves the second estimate in \eqref{mixedpair} and allows us to restrict $v$ to a sufficiently large bounded interval, with an error arbitrarily small compared with $M_R^*$.

For bounded $v$, whenever the cut-off at $t'$ is nonzero, $t$ and $t'$ correspond to the same period in each of the $l$ further factors, away from the poles. We claim that, on dividing by $B_*^2$, the difference between $\mathfrak U_t\overline{\mathfrak U_{t'}}$ and
\[
 |\mathfrak U_{t'}|^2 e^{iv(r_1-\Lambda)},\quad
 \Lambda=\frac{E-P_*(y)}{(t')^2}-\sum_{2\le i\le k}r_i
 -\sum_{\rm all}\frac{A_i s_i^2}{4\sin^2(t's_i)}
 -\sum_{\rm further}\frac{\lambda_i^2 C_i}{4\sin^2\tau_i(t')}
\]
tends uniformly to zero. Indeed, the second derivatives w.r.t.\ time of the phases in the ordinary factors are $O(R)$, and those of the phases in the first planes in \eqref{shrinkphase} are $O(L^3)$. Thus, for the increment $v/R$, the remainders in Taylor's formula are $O_v(L^{-1})$. Furthermore the time derivatives of the normalized amplitudes, including the terms coming from the periodic variables, are $O(L)$, and the signs corresponding to the same period cancel each other. This proves our claim. The above approximation satisfies the same integrable estimate in $v$ after the integration w.r.t.\ $r_1$. Consequently, by first truncating the integral in $v$ and then letting the truncation radius tend to infinity, we see that the error in the pairing is $o(M_R^*)$.

Now the point is that $\Lambda$ is independent of $r_1$. Hence by Fourier inversion w.r.t.\ $v$ we obtain, up to a positive constant, the value of the nonnegative function $a_{t'}|\mathfrak U_{t'}|^2$ multiplied by the polar density at $r_1=\Lambda$. By our choice of $E$ in \eqref{diagenergy}, if the remaining neighborhoods are sufficiently small, the cut-off in $r_1$ is equal to $1$ at this point. On the smaller neighborhoods we have $|\mathfrak U_{t'}|\gtrsim B_*$, and the volume in the remaining variables is comparable to $R^k$, uniformly for $t'$ in a fixed smaller interval. Indeed, for each such $t'$ the periodic cut-off retains a fixed positive proportion of each of the independent $\lambda_i$ intervals. It follows that the pairing with the approximate solution is bounded from below by a positive constant times $M_R^*$. By the second estimate in \eqref{mixedpair}, the error due to the $L^2$ approximation is negligible. This completes the proof of \eqref{mixedpair}.

Combining \eqref{mixedsup} with \eqref{mixedpair}, and dividing by the $L^p$ norm of the initial function, we get
\[
 \|F_R(\cL_G)\|_{p\to p}
 \gtrsim_p R^{\,\Gamma_*-(2\Gamma_*+k+3l)/p'},\qquad 1\le p\le2 .
\]
Here we have used the fact that the $L^p$ norm of the initial function is $O(R^{D/p'})$, since the functions on the further factors are fixed. Moreover, as in Section~\ref{anylower}, we have used dilation to replace $h^2\cL_H$ by $\cL_H$. Taking $p=1$ gives the lower bound for the wave equation. In view of \eqref{comparewave}, it remains to apply the interpolation argument following Proposition~\ref{sup}, with $p'>2+(k+3l)/(\Gamma_*-s)$ for any given $s<\Gamma_*$. We obtain the two lower bounds for the spectral multipliers, which completes the proof of Theorem~\ref{mixedsharp}.

\subsection{Weak type estimates and the two initial data}
We end this section with two consequences of the above proof. With the same notation and with $\psi$ real-valued, we have, for each of $B=\exp(i\,\cdot),\cos,\sin$,
\[
 \big\|\psi(\cL_G)B(2R\sqrt{E\cL_G})\big\|_{1\to1,\infty}\gtrsim R^{\Gamma_*}.
\]
Moreover, for either of the two estimates for the Cauchy problem at a fixed nonzero time, it is necessary that
\[
 s\ge (2\Gamma_*+k+3l)\Delta_p-(k+3l)/2 .
\]
In particular, for $H$ as in Corollary~\ref{exactwave} and $k,l$ chosen as in the proof of Theorem~\ref{mixedsharp}, the infimum of $s$ for either initial datum is $\Gamma_*$ when $p=1$ or $\infty$.

Indeed, as in Proposition~\ref{dataproduct}, integration by parts w.r.t.\ $r_1$ shows that the contribution of the term with the opposite sign of the phase is negligible in the pairing. Notice that the further factors are independent of $r_1$ and that the estimates obtained from Mehler's formula remain valid upon replacing $t$ by $-t$. It follows that the same $L^p$ lower bound holds for the cosine and the sine. The assertion concerning the initial data now follows as in Section~\ref{waveclass}.

Let us prove the weak type estimate. In each of the $l$ further factors, we multiply the partial Fourier transform of the initial function by $\zeta(L\mu)$, where $\zeta$ is smooth, compactly supported and equal to $1$ on the rescaled support of the test function. By dilation in the central variables, the $L^1$ norm remains bounded, and clearly the pairing is unchanged. We still denote by $\mathcal H_R$ the function obtained by applying any one of the three multipliers to this modified initial function. Let $S$ be the set given by $|X_i|\gtrsim R$ in each of the $k+l$ factors. We have
\[
 \|\mathbf1_S\mathcal H_R\|_2^2\lesssim M_R^*,\qquad \|T\|_1\lesssim R^{\Gamma_*}.
\]
For the first estimate, it suffices to repeat the proof of \eqref{nearL2}. Indeed, in each further factor, by passing to polar coordinates we see that the integral of $(1+R|b'|)^{-N}$ over $r\lesssim L^{-1}$ is bounded by $CL^{-4}/R=CL^{-6}$.

For the second one, at fixed $t$ we proceed as in the proof of \eqref{genweak} for the ordinary factors and $H$. In each further factor, the first case in the proof of \eqref{fiveheat}, with $\rho=L^{-1}$ and $\beta=L^{-2}$, gives an $L^1$ bound of order $O(L^{19/2})$. To justify the use of the additional cut-offs, notice that in the coordinates of \eqref{heatlin} the derivatives of $V$ are bounded, since the angular deviations have $C^N$ norm $O(L^{-1})$. Each differentiation of the periodic cut-off gives at most a factor $O(L)$, which is admissible for all the lengths in the frequency variables. Here the cut-offs themselves impose the indicated scales, and the preceding estimates of the pure moments still hold.

Finally, for $c>0$ sufficiently small, the part of the pairing where $|\mathcal H_R|\le c M_R^* R^{-\Gamma_*}$ is negligible by the $L^1$ estimate of $T$. On the complementary set, it follows from \eqref{mixedsup} and the Cauchy--Schwarz inequality that the measure of the set is bounded from below by a positive constant times $R^{2\Gamma_*}/M_R^*$. This yields the required weak type estimate.

\section{On the critical orders}\label{critsec}

As we have seen, the estimates for oscillatory multipliers give lower bounds for the indices introduced in Sections~\ref{intro} and~\ref{results}. It is natural to ask whether the corresponding estimates still hold at the critical orders. We first consider the spectral multiplier theorem. To this end, let us put $D_s=(1-\partial_\lambda^2)^{s/2}$ and
\[
 \mathcal B_s(F)=\sup_{a>0}\|D_s(\eta F(a\,\cdot))\|_\infty .
\]

\begin{theorem}\label{weakcrit}
Let $G$ be a step-two Carnot group and $\sigma=d/2$. Then the following assertions hold. For the products in Proposition~\ref{dataproduct} and Theorem~\ref{mixedsharp}, they hold also with $\sigma=\Gamma$ and $\sigma=\sigma(a,b)+\dim H/2$, respectively.
\begin{enumerate}
 \item[(i)] There exists a bounded function $F\in C^\infty(\R)$ vanishing in a neighborhood of $0$ such that
 \[
  \mathcal S_\sigma(F)+\mathcal B_\sigma(F)<+\infty,
 \]
 while $F(\cL)$ is not of weak type $(1,1)$. Moreover, even for $F\in C_c^\infty((0,+\infty))$, the weak type $(1,1)$ norm of $F(\cL)$ cannot be controlled by the sum of the above two quantities.
 \item[(ii)] There exists a compact interval $I\subset(0,+\infty)$ such that neither of the estimates
 \[
  \|F(\cL)\|_{1\to1}\lesssim\|F\|_{H^\sigma(\R)},\qquad
  \|F(\cL)\|_{1\to1}\lesssim\|D_\sigma F\|_\infty
 \]
 holds for all $F\in C_c^\infty(\R)$ supported in $I$.
\end{enumerate}
\end{theorem}

\subsection{Reduction to an estimate on annuli}

The main point in the proof of Theorem~\ref{weakcrit} is to find a family of smooth functions $B_R$, supported in a fixed compact subinterval of $(0,+\infty)$, such that, for all sufficiently large dyadic numbers $R$,
\begin{align}
 \|\partial_\lambda^l B_R\|_\infty &\lesssim_l R^{l-\sigma}
 \quad(l\ge0), \qquad \sigma>0,\label{critbounds}\\
 \int_{cR\le |g|\le CR}|K_{B_R}(g)|\,dg &\gtrsim 1
 \qquad (0<c<C<\infty).\label{critmass}
\end{align}
Here $c$ and $C$ are independent of $R$. We postpone the construction of $B_R$ to Subsection~\ref{checkshell}.

Notice that, by \eqref{critbounds}, interpolation and the integral representation of $D_\sigma$ in Section~\ref{finalsec}, we have $\|B_R\|_{H^\sigma}+\|D_\sigma B_R\|_\infty\lesssim1$. The same estimates hold for $\eta B_R(a\,\cdot)$ uniformly for $a$ in a compact subinterval of $(0,+\infty)$. Moreover, choosing $\varphi\in C_c^\infty((0,+\infty))$ equal to $1$ on the supports of all the $B_R$, we get
\[
 \|K_{B_R}\|_2=\|B_R(\cL)K_\varphi\|_2\leq\|B_R\|_\infty\|K_\varphi\|_2\lesssim R^{-\sigma}.
\]

\paragraph{Proof of (ii) under the assumptions \eqref{critbounds} and \eqref{critmass}.}
Recall that $\|F(\cL)\|_{1\to1}=\|K_F\|_1$ for $F\in C_c^\infty(\R)$, as is easily seen by considering an approximation of the identity. Let $R_1,\ldots,R_N$ be such that the annuli $S_{R_i}:=\{g:cR_i\leq|g|\leq CR_i\}$ are pairwise disjoint. Let $\epsilon_1,\ldots,\epsilon_N$ be independent random variables taking the values $\pm1$ with equal probability. By \eqref{critmass} and the elementary inequality $|a+b|+|a-b|\geq2|b|$, we have
\[
 \mathbb E\Big\|\sum_{i=1}^N\epsilon_iK_{B_{R_i}}\Big\|_1
 \geq\sum_{i=1}^N\int_{S_{R_i}}|K_{B_{R_i}}(g)|\,dg\gtrsim N.
\]
On the other hand,
\[
 \mathbb E\Big\|\sum_{i=1}^N\epsilon_i B_{R_i}\Big\|_{H^\sigma}^2
 =\sum_{i=1}^N\|B_{R_i}\|_{H^\sigma}^2\lesssim N.
\]
Letting $N\to+\infty$, we obtain the desired contradiction for the first estimate in (ii).

To deal with the second estimate, we need a slightly different argument. Let $\chi\in C_c^\infty((0,+\infty))$ be equal to $1$ on the supports of the $B_R$ and choose $I$ containing $\supp\chi$. We first observe that
\begin{equation}\label{besselcut}
 \|D_\sigma(\chi D_{-\sigma}u)\|_\infty\lesssim_\chi\|u\|_\infty
 \qquad (u\in\mathcal S(\R)).
\end{equation}
Indeed, replacing $\chi$ by $e^{i\xi\lambda}$, we get, up to the same modulation, the Fourier multiplier
\[
 m_\xi(\tau)=\left(\frac{\langle\tau+\xi\rangle}{\langle\tau\rangle}\right)^\sigma,\qquad
 \langle\tau\rangle=(1+\tau^2)^{1/2}.
\]
It is easy to see that $\|m_\xi-1\|_{H^1}$ grows at most polynomially in $\langle\xi\rangle$. In fact, for $|\tau|\leq2\langle\xi\rangle$ this follows by direct differentiation, and for $|\tau|>2\langle\xi\rangle$ both $m_\xi-1$ and its derivative are $O_\sigma(|\xi|/|\tau|)$ by the mean value theorem. Hence, by the Cauchy--Schwarz inequality and Plancherel's formula, the inverse Fourier transform of $m_\xi-1$ belongs to $L^1$ with the same polynomial bound. Integrating w.r.t.\ $\xi$ against $\widehat\chi(\xi)/(2\pi)$ yields \eqref{besselcut}.

Suppose that the second estimate in (ii) were true. By \eqref{besselcut}, the mapping $u\mapsto K_{\chi D_{-\sigma}u}$ would extend to a bounded linear operator $\mathcal T:C_0(\R)\to L^1(G)$. For each $i$, we choose $\phi_i$ supported in $S_{R_i}$ such that $|\phi_i|\leq1$ and $|\langle K_{B_{R_i}},\phi_i\rangle|\gtrsim1$. Then $\mu_i:=\mathcal T^*\phi_i$ is a finite complex measure on $\R$. Testing it against $D_\sigma B_{R_i}$, we get $\|\mu_i\|\gtrsim1$. Since the supports of the $\phi_i$ are pairwise disjoint, we have $\|\sum_i\epsilon_i\mu_i\|\leq\|\mathcal T\|$ for every choice of the signs. However, setting $\nu=\sum_i|\mu_i|$ and $f_i=d\mu_i/d\nu$, we obtain by Khintchine's inequality and the triangle inequality in $\ell^2$ that
\[
 \mathbb E\Big\|\sum_i\epsilon_i\mu_i\Big\|
 \gtrsim\int\Big(\sum_i|f_i|^2\Big)^{1/2}d\nu
 \ge\Big(\sum_i\|\mu_i\|^2\Big)^{1/2}\gtrsim\sqrt N .
\]
This is a contradiction, which proves (ii).

\subsection{Proof of the weak type assertion}

For the proof of (i), we have to choose simultaneously the dilations of the multipliers and the annuli in the space variable. We first take $0<a<\min(2\sigma,Q)$ and $b>Q$. On $S_R$ the contribution to \eqref{critmass} of the part where $|K_{B_R}|<R^{-b}$ is $O(R^{Q-b})$, while that of the part where $|K_{B_R}|>R^{-a}$ is $O(R^{a-2\sigma})$ by the above $L^2$ estimate. Thus
\begin{equation}\label{windowmass}
 \int_{S_R\cap\{R^{-b}\le |K_{B_R}|\le R^{-a}\}} |K_{B_R}|\,dg\gtrsim 1 .
\end{equation}
For $R=2^j$ and $l\in\mathbb Z$ with $aj-2\le l\le bj+2$, we set
\[
 w_{j,l}=2^{-l}|\{g\in S_{2^j}:|K_{B_{2^j}}(g)|>2^{-l}\}|.
\]
It follows from \eqref{windowmass} that $\sum_l w_{j,l}\gtrsim1$ for all sufficiently large $j$. Put $A_l=2^{l/Q}$ and $s_{j,l}=j-l/Q$. Notice that the convolution kernel of $B_{2^j}(\cL/A_l^2)$ is $2^lK_{B_{2^j}}(\delta_{A_l}g)$. Consequently $w_{j,l}$ is precisely the measure of the set in $S_{2^{s_{j,l}}}$ on which the absolute value of this kernel is larger than $1$.

We fix $M>0$ large enough so that, for $|l-l'|>M$, no dilate of $\supp\eta$ meets both of the corresponding spectral supports, and for $|s_{j,l}-s_{j',l'}|>M$, the corresponding annuli are disjoint. Let $\mathcal P$ be a finite set of pairs $(j,l)$ with the $l$'s separated by more than $M$. We consider
\begin{equation}\label{critsign}
 F=\sum_{(j,l)\in\mathcal P}\epsilon_{j,l}\,B_{2^j}(\,\cdot\,/A_l^2).
\end{equation}
Here the $\epsilon_{j,l}$ are independent random signs as above. Observe that $\mathcal S_\sigma(F)+\mathcal B_\sigma(F)\lesssim1$ independently of $\mathcal P$ and of the signs. To choose $\mathcal P$, we distinguish two cases.

\medskip
\noindent{\em Case 1.} Suppose that for some $T>0$ the sum of $w_{j,l}$ over $|s_{j,l}|\leq T$ does not tend to $0$ as $j\to+\infty$. Since for each $j$ there are at most $2QT+2$ such integers $l$, we can choose as many pairs as we wish with the required separation and $w_{j,l}\geq c_2>0$.

For $N$ such pairs, all the sets just described are contained in a fixed ball of measure $V$. The sum of their characteristic functions is bounded by $N$ and its integral is at least $c_2N$. Hence it is at least $c_2N/(2V)$ on a set of measure at least $c_2/2$. At any point $g$ of this latter set we have
\[
 \mathbb E|K_F(g)|^2\geq c_2N/(2V),\qquad
 \mathbb E|K_F(g)|^4\leq3\big(\mathbb E|K_F(g)|^2\big)^2.
\]
By the Cauchy--Schwarz inequality, the probability that $|K_F(g)|>c_3\sqrt N$ is bounded from below by a positive constant for $c_3>0$ small enough. Integrating w.r.t.\ $g$, we obtain $\|K_F\|_{1,\infty}\gtrsim\sqrt N$ for some choice of the signs.

\medskip
\noindent{\em Case 2.} Suppose now that for any $T>0$ the above sum tends to $0$. Thus, for $j$ sufficiently large depending on $T$, we have $\sum_{|s_{j,l}|>T}w_{j,l}\gtrsim1$, with an implicit constant independent of $T$. Consider these pairs for $J\leq j<2J$. We join two distinct pairs if either $|l-l'|\leq M$ or $|s_{j,l}-s_{j',l'}|\leq M$. For each given $j'$ there are at most $C_{M,Q}$ integers $l'$ for which $(j',l')$ is joined to a given $(j,l)$. It follows that we can divide the pairs into $O(J)$ classes so that no two pairs in the same class are joined. Indeed, it suffices to assign a class to each pair successively, avoiding those already assigned to its neighbors.

As the sum of the $w_{j,l}$ is $\gtrsim J$, there is a class for which the sum is $\gtrsim1$. We repeat this procedure, taking $T$ larger than all the preceding $|s_{j,l}|$ by more than $M$ and $J$ so large that $aJ-2$ exceeds each of the preceding $l$'s by more than $M$. In this way all the chosen annuli are disjoint and the required separation in $l$ holds.

Taking for $\mathcal P$ the union of the first $N$ classes so obtained, we observe that, at each point where one of the kernels has modulus larger than $1$, at least one of the two choices of the corresponding sign gives $|K_F|>1$. Hence
\[
 \mathbb E\,|\{g:|K_F(g)|>1\}|\ge \tfrac12\sum_{\mathcal P}w_{j,l}\gtrsim N .
\]
In both cases, applying $F(\cL)$ to a smooth approximation of the identity and using Fatou's lemma, we see that the weak type $(1,1)$ norms of the operators are unbounded.

It remains to construct a single multiplier as in (i). For this purpose we use the countable family of pairs obtained above, taking an increasing subsequence of $j$'s in Case~1. Replacing the signs in \eqref{critsign} by the coefficients of an arbitrary $c\in\ell^\infty$, we get a function $F_c$ which is smooth and vanishes near $0$, since the supports tend to infinity. Furthermore,
\[
 \|F_c\|_\infty+\mathcal S_\sigma(F_c)+\mathcal B_\sigma(F_c)\lesssim\|c\|_\infty.
\]
If all the operators $F_c(\cL)$ were of weak type $(1,1)$, then $\ell^\infty$ would be the union of the closed sets
\[
 \{c:\|F_c(\cL)f\|_{1,\infty}\le n\|f\|_1
                 \text{ for all }f\in L^1\cap L^2\},\qquad n=1,2,\ldots,
\]
Indeed, the closedness follows from the $L^2$ continuity for each fixed $f$ and Fatou's lemma applied to a subsequence converging a.e. By Baire's theorem, one of these sets contains a ball. Taking differences and using the quasi-triangle inequality in $L^{1,\infty}$, we would get a uniform estimate on the unit ball of $\ell^\infty$, which contradicts what we have just proved for finite sums.

\subsection{The lower bound for the integral of the kernel on an annulus}\label{checkshell}

\paragraph{The case where $\sigma=d/2$.}
We apply Lemma~\ref{packet} with $H=G$, $D=d$ and $h=R^{-1}$. In its proof we can choose $\eta_*$ such that $P(0,\eta_*)>0$ and $y_*\ne o$. Indeed, the set of regular points is open and $P(0,\eta)=0$ defines a proper subspace. Moreover, by the inverse function theorem, we can vary the endpoint in an open set. Taking $\supp b$ sufficiently small, we choose $\psi\in C_c^\infty((0,+\infty))$ equal to $1$ on $P(0,\supp b)$ and put
\[
 B_R(\lambda)=R^{-d/2}\psi(\lambda)e^{iR\lambda}.
\]
Clearly \eqref{critbounds} holds. We claim that
\[
 \|(1-\psi(h^2\cL))v_h\|_2=o(h^{-d/2}).
\]
To see this, we make the change of variables $y=h\xi$ in the exponential coordinates. Notice that here we use the usual Euclidean dilation. After the corresponding unitary transformation, $h^2\cL$ converges on $C_c^\infty(\R^d)$ to the constant coefficient operator with symbol $P(0,\eta)$. In fact the coefficients of the vector fields in the new expression are evaluated at $h\xi$. Moreover, $C_c^\infty(\R^d)$ is a core for the limit operator. This follows by approximation in $L^2((1+P(0,\eta)^2)d\eta)$ on the Fourier transform side, followed by multiplication by smooth cut-off functions in the space variable.

Consequently the resolvents at $-1$ converge strongly, first on the image of this core under the limit operator plus the identity, and then by density on $L^2$. Approximating $\psi(\lambda)$ by polynomials in $(1+\lambda)^{-1}$, we get the same conclusion for $\psi$. On the other hand, $h^dv_h(h\xi)$ converges in $L^2(d\xi)$ to the inverse Fourier transform of $b$. This proves our claim by the choice of $\psi$.

Since $Rh^2=h$, it follows from \eqref{packetform} at $t=1$ and the unitarity of $e^{ih\cL}$ that
\[
 \|\mathbf1_U B_R(h^2\cL)v_h\|_1\gtrsim 1
\]
for a sufficiently small relatively compact neighborhood $U$ of $y_*$. Indeed, after multiplication by $h^{d/2}$, the leading term is bounded away from $0$ on $U$ and the error tends to $0$ in $L^2(U)$. In the definition of $v_h$ we may take $\chi_0$ supported in a neighborhood $U_0$ of $o$ so small that $U_0^{-1}U\subset\{g:c\leq|g|\leq C\}$. As $\|v_h\|_1\lesssim1$, we obtain
\[
 1\lesssim\int_{U_0^{-1}U} h^{-Q}|K_{B_R}(\delta_{1/h}g)|\,dg .
\]
This is precisely the estimate we need.

\paragraph{The case of direct products.}
We take $\sigma=\Gamma$ in Proposition~\ref{dataproduct} and $\sigma=\Gamma_*$ in the proof of Theorem~\ref{mixedsharp}, with $k,l$ chosen there. In both cases we put
\[
 B_R(\lambda)=R^{-\sigma}\psi(\lambda)e^{ia_0R\sqrt\lambda},\qquad \lambda>0,
\]
and extend $B_R$ by $0$ on $(-\infty,0]$. Again \eqref{critbounds} is obvious. By \eqref{newpair} and \eqref{newinfty}, or by \eqref{mixedsup} and \eqref{mixedpair}, we have
\[
 \|\mathbf1_{\{|X_1|\sim R\}}B_R(\mathcal A_h)(f_0\otimes v_h)\|_1\gtrsim1 ,
\]
where $X_1$ is the horizontal variable of the first factor and $f_0$ includes the heat kernels at time $1$ when $l>0$. Indeed, it suffices to divide the lower bound for the pairing by the uniform norm of the test function, taking into account its support in $X_1$.

By means of the dilation on $H$, this gives the same inequality for $B_R(\cL)$ applied to $f_0\otimes[h^{Q_H}v_h(\delta_h^H\cdot)]$, where $Q_H$ and $\delta_h^H$ denote respectively the homogeneous dimension and the dilation of $H$. This function has bounded $L^1$ norm, and the integral of its absolute value over $|X_1|>\epsilon R$ is $O_{\epsilon,N}(R^{-N})$ for every $\epsilon>0$ and $N>0$. Since $\|K_{B_R}\|_1$ grows at most polynomially in $R$ by Theorem~\ref{thm}, we can restrict the initial function to $|X_1|\leq\epsilon R$ for $\epsilon$ sufficiently small. By the additivity of $X_1$ under the group law we get, with slightly different implicit constants,
\[
 \int_{|X_1|\sim R}|K_{B_R}(g)|\,dg\gtrsim1.
\]

As $|X_1|\leq|g|$, it remains to show that for $C$ sufficiently large,
\begin{equation}\label{tailwave}
 \int_{|g|>CR}|K_{B_R}(g)|\,dg=O_N(R^{-N}),\qquad N>0.
\end{equation}
For completeness, we give the details. Recall first that the propagation speed of $\cos(\tau\sqrt{\cL})$ w.r.t.\ the Carnot--Carath\'eodory distance is at most $1$. Indeed, let $\nabla_{\!G}$ denote the closed horizontal gradient on $G$ and consider the self-adjoint operator
\[
 \mathcal D=
 \begin{pmatrix}0&\nabla_{\!G}^*\\\nabla_{\!G}&0\end{pmatrix}
 \quad\mbox{on}\quad L^2(G)\oplus L^2(G;\mathbb C^n).
\]
For any bounded real-valued $1$-Lipschitz function $f$, the horizontal product rule gives $\|[\mathcal D,f]\|_{2\to2}\leq1$. Here one can first smooth $f$ by averaging its left translates. Differentiating the squared norm of $e^{af}e^{i\tau\mathcal D}e^{-af}u$ w.r.t.\ $\tau$ and using this bound, we obtain
\[
 \|e^{af}e^{i\tau\mathcal D}e^{-af}\|_{2\to2}\leq e^{a|\tau|},\qquad a>0.
\]
If $\operatorname{dist}(E,E')\geq r$, we take $f(g)=\min\{r,\operatorname{dist}(g,E')\}$ and let $a\to+\infty$. We get $\mathbf1_E e^{i\tau\mathcal D}\mathbf1_{E'}=0$ for $|\tau|<r$. The assertion follows by taking the first diagonal entry, since $\nabla_{\!G}^*\nabla_{\!G}=\cL$.

Now $b_R(u):=B_R(u^2)$ is even and vanishes near $0$. By integration by parts on each half-line, $|\widehat b_R(\tau)|\lesssim_M (1+|\tau|)^{-M}$ for $|\tau|\geq(1+|a_0|)R$ and any $M>0$. Hence, by Fourier inversion and the preceding observation,
\begin{equation}\label{offdiag}
 \|\mathbf1_E B_R(\cL)\mathbf1_{E'}\|_{2\to2}\lesssim_N r^{-N},
 \qquad \operatorname{dist}(E,E')\geq r\geq(1+|a_0|)R .
\end{equation}
We apply \eqref{offdiag} with $E=\{g:|g|>2r\}$ and $E'=\{g:|g|\leq r\}$. Recalling that $K_{B_R}=B_R(\cL)K_\varphi$ and that $K_\varphi$ is a Schwartz function, we obtain
\[
 \|\mathbf1_E K_{B_R}\|_2
 \lesssim_N r^{-N}\|K_\varphi\|_2+\|B_R\|_\infty\|\mathbf1_{G\setminus E'}K_\varphi\|_2
 \lesssim_N r^{-N}.
\]
Finally, applying the Cauchy--Schwarz inequality on $\{g:2r<|g|\leq4r\}$ and summing over the dyadic values of $r$, we get \eqref{tailwave}. This completes the proof of Theorem~\ref{weakcrit}.\hfill$\square$

\subsection{The two initial data at the critical order}

We now return to the Cauchy problem \eqref{cauchy}. We shall show that for $p=1$ and $p=\infty$ the inequality obtained in \eqref{databound} is strict.

\begin{proposition}\label{waveend}
Let $G$ and $\Gamma$ be as in Proposition~\ref{dataproduct}. If one of the estimates \eqref{cosC} and \eqref{sinC} holds for $p=1$ or $\infty$, then $s>\Gamma$. In particular, when $n=4$ and $4\leq m\leq6$, each of the two estimates holds for $p=1$ or $\infty$ if and only if $s>m$.
\end{proposition}

\begin{proof}
Write $G=G_0\times H$, where $G_0$ is the product of the first $k$ factors. We use the fixed function $f_0$ on $G_0$ and the test function $T_R$ of Proposition~\ref{dataproduct}, with the coordinates \eqref{linearcentral} in each of these factors. Let $D=\dim H$, $h=R^{-1}$ and $A=2R\sqrt E/|t_0|$. For $B=\cos$ or $\sin$, we set
\[
 V_R=\psi(\mathcal A_h)B(2R\sqrt{E\mathcal A_h})(f_0\otimes v_h),
 \qquad W_R=R^{\Gamma+k-D}T_R .
\]
By \eqref{newpair} and \eqref{newinfty}, taking into account the separation of the two signs of the phase, we have
\begin{equation}\label{endpair}
 \|W_R\|_\infty\lesssim1,\qquad
 |\langle V_R,W_R\rangle|\gtrsim R^\Gamma.
\end{equation}

\noindent{\em Step 1.} Let $\delta_a^0$ denote the dilation on $G_0$. We claim that, for any fixed $u,v\in G_0$,
\begin{equation}\label{endvanish}
 \sup_{y\in H}|W_R(u\,\delta_A^0 v,y)|\longrightarrow0 .
\end{equation}
To prove this, it suffices to consider the first factor. In the exponential coordinates, the corresponding component of $u\,\delta_A^0v$ is given by
\[
 X_R=x+RX,\qquad z_R=z+\tfrac R2[x,X]+R^2 Z
\]
for some fixed $x,X,z,Z$, where the constant $A/R$ has been absorbed into $X$ and $Z$. Recall that on the support of the amplitude we have $|X_R|\sim R$ and $|P(w)X_R|\lesssim1$. Thus we can assume that $X\ne0$ and $|P(w)X|\lesssim_x R^{-1}$. In particular,
\begin{equation}\label{endbracket}
 |\langle [x,X],w\rangle|=|\langle J_w x,X\rangle|\lesssim_{x} R^{-1}
\end{equation}
since $J_w=J_wP(w)$ is skew-symmetric.

Let us return to the proof of \eqref{fourtest}. We have rapid decay unless $|z_R|\sim R^2$ and the direction of $z_R$ is close to one of the two normals. In this latter case, we set $H_R^0=\langle z_R,w(\vartheta)\rangle$ and $G_R^0=R^{-1}\nabla_\vartheta H_R^0$. Integrating by parts first w.r.t.\ $\vartheta$ by means of $\mathcal D_\vartheta$ and then w.r.t.\ the radial variable, we get for the radial integral the bound
\[
 C_N(1+|G_R^0|)^{-N}(1+|Rt+H_R^0|)^{-N}
\]
The new amplitude is still supported where $|P(w)X_R|\lesssim1$. All the remaining integrations are over bounded sets, with a factor growing at most polynomially in $R$, uniformly w.r.t.\ $y$ and the other space variables.

Fix $0<\epsilon<1/2$. Suppose that both $|G_R^0|$ and $|Rt+H_R^0|$ are bounded by $R^\epsilon$ along a sequence tending to infinity on the above support. Passing to a subsequence, we may assume that $\vartheta\to\vartheta_*$. Putting $w_*=w(\vartheta_*)$, we obtain
\[
 P(w_*)X=0,\qquad
 \langle Z,w_*\rangle=0,\qquad
 \nabla_\vartheta\langle Z,w\rangle(\vartheta_*)=0 .
\]
Notice that $Z\ne0$ since $|z_R|\sim R^2$. Moreover $|\nabla_\vartheta\langle Z,w\rangle|\lesssim R^{-1+\epsilon}$. Applying Lemma~\ref{incidence} with the fixed directions of $Z$ and $X$, we get $|\vartheta-\vartheta_*|\lesssim R^{-1+\epsilon}$, as the cut-off functions are supported strictly inside the neighborhoods in that lemma. It follows from Taylor's formula that $\langle Z,w\rangle=O(R^{-2+2\epsilon})$. Together with \eqref{endbracket}, this implies $H_R^0=O(1+R^{2\epsilon})$, which contradicts $|Rt+H_R^0|\leq R^\epsilon$ since $t$ is close to $1$. This proves \eqref{endvanish} by taking $N$ sufficiently large.

\medskip
\noindent{\em Step 2.} By \eqref{databound}, it remains to exclude $s=\Gamma$. By parity we may assume that $t_0>0$. Put
\[
 \begin{aligned}
 m_{\cos}(\lambda)&=(1+\lambda)^{-\Gamma/2}\cos(t_0\sqrt\lambda),\\
 m_{\sin}(\lambda)&=\frac{\sin(t_0\sqrt\lambda)}{\sqrt\lambda}
                       (1+\lambda)^{-(\Gamma-1)/2}.
 \end{aligned}
\]
Suppose that the corresponding estimate holds at $s=\Gamma$. Then $m_B(\cL)$ is bounded on $L^1(G)$. Indeed, for a Schwartz function, we apply the estimate to the corresponding inverse Sobolev power of $\chi(\cL/M)$ acting on this function, where $\chi\in C_c^\infty(\R)$ is equal to $1$ near $0$. The initial datum so obtained belongs to the Schwartz class by \cite{H}, and the kernels of $\chi(\cL/M)$ have uniformly bounded $L^1$ norms by homogeneity. Letting $M\to+\infty$ in $L^2$ and using Fatou's lemma along a subsequence, we obtain the assertion for $p=1$ and the analogous $L^\infty$ estimate for $p=\infty$. In the latter case, we conclude by self-adjointness and duality against compactly supported smooth functions.

Hence there exists a finite measure $\kappa$ such that $m_B(\cL)f=f*\kappa$. In fact, we can take a weak$^*$ limit of the images of a smooth approximation of the identity and use left invariance. By homogeneity the kernel of $m_B(A^2\mathcal A_h)$ is $(\delta_A^0\times\delta_{Ah}^H)_*\kappa$. Let
\[
 b_R(\lambda)=R^{-\Gamma}\psi(\lambda)
 \begin{cases}
 (1+A^2\lambda)^{\Gamma/2},& B=\cos,\\
 A\sqrt\lambda\,(1+A^2\lambda)^{(\Gamma-1)/2},& B=\sin .
 \end{cases}
\]
Since the $b_R$ are supported in a fixed compact subinterval of $(0,+\infty)$ and their derivatives of any given order are uniformly bounded, the convolution kernels $K_R$ of $b_R(\cL)$ form a bounded family in the Schwartz space by \cite{H} and the closed graph theorem. Identifying $K_R$ with the measure $K_R(g)\,dg$, we see that the kernel of $b_R(\mathcal A_h)$ is $(\mathrm{id}\times\delta_h^H)_*K_R$. Thus
\[
 R^{-\Gamma} V_R
 =(f_0\otimes v_h)*(\mathrm{id}\times\delta_h^H)_*K_R
       *(\delta_A^0\times\delta_{Ah}^H)_*\kappa .
\]
Let $J$ be a common integrable majorant of the $G_0$ marginals of $|K_R|$, and $\nu$ the $G_0$ marginal of $|\kappa|$. Since $\|v_h\|_1\lesssim1$, we get
\[
 R^{-\Gamma}|\langle V_R,W_R\rangle|
 \lesssim\int_{G_0}\!\!\int_{G_0} (|f_0|*J)(u)
        \sup_{y\in H}|W_R(u\,\delta_A^0 v,y)|\,du\,d\nu(v).
\]
By \eqref{endvanish} and the dominated convergence theorem, the right-hand side tends to $0$. This contradicts \eqref{endpair} and finishes the proof.
\end{proof}

\begin{remark}
The same conclusion holds with $\Gamma_*$ in place of $\Gamma$ for the products in Theorem~\ref{mixedsharp}. Indeed, we take the heat kernel at time $1$ as initial function on each of the $l$ further copies of $\G_5$ and use the test function in \eqref{mixedpair}, with the first ordinary factor localized as in \eqref{linearcentral}. Putting $W_R=R^{\Gamma_*+k+3l-D}T$, we obtain \eqref{endpair} with $\Gamma_*$ by \eqref{mixedsup}, \eqref{mixedpair} and the separation of the two signs. In Step~1 we have used integration by parts only in the first ordinary factor. Since the other integrals grow at most polynomially in $R$ by the estimates preceding \eqref{mixedpair}, we still have \eqref{endvanish}. Step~2 applies without any further change. For $H$ as in Corollary~\ref{exactwave}, the sufficiency of $s>\Gamma_*$ follows by the dyadic summation in Section~\ref{waveclass}.

We emphasize that the above argument concerns the two estimates for the Cauchy problem. Whether \eqref{wavedef} itself holds at the infimum is a separate question.
\end{remark}

\section{Some consequences and further remarks}\label{finalsec}

\subsection{Other indices in the spectral multiplier theorem}

Following \cite{MM}, let us denote by $\varsigma_-$ the infimum of $s$ for which the local $L^\infty_s$ condition implies the $L^p$ multiplier estimate for every $1<p<\infty$, and by $\varsigma_+$ the infimum of $s$ in the strong $L^1$ estimate with the $H^s$ norm of the multiplier supported in $[-1,1]$, uniformly w.r.t.\ spectral dilations. Recall that $\varsigma_-\leq\varsigma\leq\varsigma_+$. We claim that the three indices coincide in Theorem~\ref{main}~(i), for the examples in the table following \eqref{quat}, as well as in Corollary~\ref{exactwave} and Theorems~\ref{powerfront} and \ref{mixedsharp} with $H$ as in that corollary.

Let us first consider the lower bound. For $s>0$ we fix an integer $j>s/2$ and write $D=1-\partial_\lambda^2$. By taking the Fourier transform and making a change of variables, we have
\[
 D^{s/2}h=c_{j,s}\int_0^\infty (I-e^{-tD})^j h\,\frac{dt}{t^{1+s/2}}
\]
for $h\in C_c^\infty(\R)$ with a suitable constant $c_{j,s}$. Taking $h=\eta F_R(a\,\cdot)$, by \eqref{symb} and the contraction property of $e^{-tD}$ on $L^\infty$, we get
\[
 \|(I-e^{-tD})^j h\|_\infty
 \lesssim\min\{\|h\|_\infty,t^j\|D^j h\|_\infty\}\lesssim\min\{1,t^jR^{2j}\}.
\]
Here we have used the integral representation of the iterated difference. It follows that $\mathcal B_s(F_R)\lesssim_s R^s$. Letting $p\to1^+$ in \eqref{stronglow}, we obtain $\varsigma_-\geq\gamma$. The same argument applies to \eqref{genstrong} and the lower bound in Section~\ref{mixedsection}. For the bound $\varsigma_-\geq d/2$ in general we refer to \cite{MM,MMNG}.

To prove the reverse inequality, suppose that \eqref{weighted} holds for all $s>u$, where $u\geq1$. Let $F\in H^s(\R)$, $s>u$, be supported in $[-1,1]$. We set $G_0=F-F(0)\chi$, where $\chi\in C_c^\infty(\R)$ is equal to $1$ near $0$. By the argument using the free step-two Carnot group in Section~\ref{sum}, the $L^1$ norm of $K_\chi$ is uniformly bounded. For a fixed $\psi\in C_c^\infty((0,+\infty))$ and $0<a\leq1$, we have
\[
 \|\psi G_0(a\,\cdot)\|_{H^s}\lesssim a^{1/2}\|G_0\|_{H^s}.
\]
Indeed, since $G_0(0)=0$, the estimate for the $L^2$ norm follows from the fundamental theorem of calculus. For an integer $1\leq l\leq s$, the $L^2$ norm of the $l$th derivative of $G_0(a\,\cdot)$ is bounded by $a^{l-1/2}\|G_0^{(l)}\|_2$. When $s=l+\theta$ with $0<\theta<1$, the fractional seminorm of order $\theta$ of the $l$th derivative scales by $a^{s-1/2}$. For the lower order derivatives it suffices to use the local $H^1$ estimates on a fixed interval containing $\supp\psi$ in its interior, and then extend by $0$ after multiplication by $\psi$. Thus the desired estimate follows since $s>1$. Taking a dyadic partition of unity, we obtain $\varsigma_+\leq u$ by \eqref{weighted} and homogeneity. We conclude by taking $u=s_{\rm prod}$ or by using the improved bounds of Sections~\ref{heatpower} and \ref{mixedsection}.

\subsection{Comparison with the index for the wave equation}

Suppose that \eqref{weighted} holds on a step-two Carnot group for every $s>u$. We have
\begin{equation}\label{comparewave}
 \varsigma_{\rm w}\le\varsigma_{\rm mult}\le u.
\end{equation}
In fact, applying the above integral formula to $h(\lambda)=\theta(\lambda)e^{it\sqrt\lambda}$ extended by $0$ and splitting the integral at $(1+|t|)^{-2}$, we obtain $\|D_s h\|_\infty\lesssim_{\theta,s}(1+|t|)^s$ for $s>0$, since $\|h^{(l)}\|_\infty\lesssim_{\theta,l}(1+|t|)^l$. For $s=0$ the conclusion is obvious. Thus any $s$ for which \eqref{mmdef} holds is admissible in \eqref{wavedef}.

As for the second inequality, it suffices to observe that
\[
 \|F\|_{H^{s'}}\lesssim_{s,s',I}\|(1-\partial^2)^{s/2}F\|_\infty
 \quad (s>s'>0,\ \supp F\subset I).
\]
Indeed, the convolution kernel of the inverse Bessel potential localized at frequency $2^l$ has $L^1$ norm $O(2^{-ls})$ by rescaling. This gives the required $L^2$ bound on a fixed enlargement of $I$. Outside this interval, by the rapid decay of the kernel of the dyadic projection, the $L^2$ norm of the projection of $F$ is $O_N(2^{-lN})\|F\|_\infty$ for any $N>0$. Moreover, $\|F\|_\infty\lesssim\|D_sF\|_\infty$. Summing the squares with weights $2^{2ls'}$ and including the term corresponding to low frequencies, we get the above estimate. We then apply \eqref{weighted} with $u<s'<s$ and use homogeneity. This proves \eqref{comparewave} and, in particular, completes the verification of the equality involving $\varsigma_{\rm mult}$ in \eqref{sharpm}.

\subsection{Estimates for a fixed exponent \texorpdfstring{$p$}{p}}

Let us first point out that, by \cite[Theorem~1.1(ii)]{MMNG}, the necessary condition
\begin{equation}\label{ordinarywave}
 s\ge(d-1)\Delta_p
\end{equation}
holds for each of the estimates \eqref{cosC} and \eqref{sinC} on every step-two Carnot group. In fact, as in the proof of Theorem~\ref{wavefour}, either estimate implies the corresponding bound $O(T^s)$ for $\theta(\cL)B(T\sqrt\cL)$ for any smooth annular cut-off function $\theta$ and all sufficiently large $T$. For the cosine, this gives the hypothesis of \cite{MMNG} by dilation. For the sine, it suffices to use the identity
\[
 \cos(Tu)=\frac{\sin((T+c)u)-\cos(cu)\sin(Tu)}{\sin(cu)}
\]
with $c>0$ sufficiently small depending on the support under consideration. All the smooth factors can be absorbed into the cut-off function. Similarly one can express the sine in terms of two cosines. In particular, $s<0$ is impossible by $\sin^2+\cos^2=1$ with two nested cut-off functions. This explains the first term in the necessary condition of Theorem~\ref{wavefour}.

For the spectral multipliers, let $1<p<\infty$ and denote by $\beta_p$ the infimum of $s\geq0$ such that
\[
 \|F(\cL)\|_{p\to p}\lesssim \mathcal B_s(F).
\]
We claim that, if \eqref{weakmain} holds for all orders larger than $u$, then
\[
 d\Delta_p\le\beta_p\le 2u\Delta_p .
\]
In particular $\beta_p=d\Delta_p$ uniformly for the groups in Theorem~\ref{thm} with $m_i\leq4$ for each $i$. The lower bound follows from \cite[Theorem~1.1(i)]{MMNG}. To prove the upper bound, let $\sum_{j\in\mathbb Z}\psi(2^{-j}\lambda)=1$ for $\lambda>0$, with $\psi\in C_c^\infty((0,+\infty))$, and take $\chi\in C_c^\infty((0,+\infty))$ equal to $1$ on $\supp\psi$. Setting $f_j=\psi F(2^j\cdot)$, we have $\|D_s f_j\|_\infty\lesssim\mathcal B_s(F)$. Indeed, we may write $\psi$ as a finite sum of $\xi_i(\lambda)\eta(a_i\lambda)$ with smooth annular $\xi_i$ and fixed $a_i>0$, and apply \eqref{besselcut} to each term. Notice also that a fixed dilation is bounded on $L^\infty_s$, since the corresponding quotient of the Bessel symbols, after subtracting its limit at infinity, belongs to $H^1$ as in the proof of \eqref{besselcut}.

Let $P_R$ be the inhomogeneous dyadic Fourier projections as in Section~\ref{sum}. We put
\[
 F_R(\lambda)=\sum_j(\chi P_Rf_j)(2^{-j}\lambda).
\]
By a change of variables, the kernel of the localized inverse Bessel potential has $L^1$ norm $O(R^{-s})$, with an additional factor $R^l$ for $l$ derivatives. By the finite overlap of the supports and interpolation on a fixed compact set, we get
\[
 \|F_R\|_\infty\lesssim R^{-s}\mathcal B_s(F),\qquad
 \mathcal S_v(F_R)\lesssim_v R^{v-s}\mathcal B_s(F).
\]
Interpolating the weak type $(1,1)$ estimate of order $v>u$ with the $L^2$ estimate and using duality, we obtain
\[
 \|F_R(\cL)\|_{p\to p}\lesssim_{p,v} R^{2v\Delta_p-s}\mathcal B_s(F).
\]
For $s>2v\Delta_p$ we sum over $R$ and then let $v\to u^+$. Here we have used the absolute continuity of the spectral resolution to identify the sum. For $p=2$, it suffices to take $s=0$.

\subsection{A remark on the rank of \texorpdfstring{$J_\mu$}{J}}

Let us return to the proof of Theorem~\ref{thm} for a single group. With the normalization in \eqref{first}, suppose that at least $k$ rotation frequencies, counted once for each two-dimensional plane, have a common positive lower bound on the unit sphere. Then we may use $2k$ horizontal coordinates instead of two in \eqref{plane}. Indeed, each unit vector in the sum of these planes has a preimage of bounded norm under $J_{\omega_0}^T$. Thus we can replace the factor $\delta$ in \eqref{capcost} by $\delta^k$ and obtain
\[
 \varsigma(\cL)\leq\max\left\{\frac d2,\frac Q2-k-1\right\},
\]
uniformly for a fixed positive lower bound. In particular, by compactness, a sufficient condition for $\varsigma(\cL)=d/2$ on a fixed group is
\[
 \min_{\mu\ne0}\operatorname{rank}J_\mu\geq m-2 .
\]

It is worthwhile to compare the group $\G_5\times\R^2$ with the step-two Carnot group whose first layer has a basis $X_0,\ldots,X_5$ and whose only non-vanishing brackets, up to skew-symmetry, are $[X_0,X_j]=Z_j$, $1\leq j\leq5$, where the $Z_j$ form a basis of the second layer. Both groups have $(n,m)=(6,5)$ and $\min_{\mu\ne0}\operatorname{rank}J_\mu=2$. However, for the first group $\varsigma=6$ by Theorems~\ref{lower} and \ref{thm}, while for the second one, which is a Heisenberg--Reiter group with parameters $(1,5)$, $\varsigma=11/2$ by \cite{Martini,MM}. Notice that in the second example $\operatorname{rank}J_\mu=2$ for every $\mu\neq0$, whereas in the first example the rank is $4$ off the cone and $2$ on the cone away from the origin.

\subsection{Further questions}

For the convenience of the reader, we summarize the results for the two initial data in \eqref{cauchy}. In the third row, the interval contains the infimum of the admissible orders. In the last row we take the scalar products in \eqref{quat} without additional factors.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Group & Infimum for $1<p<\infty$ & Range for $p=1,\infty$\\
\midrule
All $(4,4)$, uniformly & $8\Delta_p$ & $s>4$\\
Split Pfaffian in Corollary~\ref{flatwave} & $d\Delta_p$ & $s>d/2$\\
Fixed $(4,m)$, $4\le m\le6$ & $[L_m(p),\,2m\Delta_p]$ & $s>m$\\
$\G_5^a\times\G_6^b$ & See \eqref{interiorrange} & $s>\sigma(a,b)$\\
\bottomrule
\end{tabular}
\end{center}
Here $L_m(p)=\max\{(m+3)\Delta_p,(2m+1)\Delta_p-1/2\}$. In the last row, let $\sigma=\sigma(a,b)$ and take $(k,l)=(b,a)$ if $b>0$, and $(k,l)=(1,a-1)$ otherwise. Denoting the infimum in question by $s_p$, we have
\begin{equation}\label{interiorrange}
 \max\{(d-1)\Delta_p,(2\sigma+k+3l)\Delta_p-(k+3l)/2\}
 \leq s_p\leq 2\sigma\Delta_p .
\end{equation}
This follows from Section~\ref{mixedsection}, Proposition~\ref{dataproduct} for $l=0$, \eqref{ordinarywave} and interpolation. For $p=2$, the order $0$ is admissible in all cases. It would be interesting to determine $s_p$ for each fixed group when the above lower and upper bounds differ.

The preceding examples lead to the following questions. How can one characterize, in terms of the Lie bracket, the step-two Carnot groups for which $\varsigma=d/2$? Among the groups for which $\varsigma_{\rm mult}=d/2$, when does one have $\varsigma_{\rm w}=(d-1)/2$? Finally, recall that the equality $\varsigma=5$ holds for any group with $(n,m)=(4,5)$ and any scalar product on its first layer. In the proof of \eqref{mixedfront}, however, we have made essential use of the two spheres in the description of $\G_5$. It is natural to ask to what extent the same formula holds for products of arbitrary groups with these layer dimensions.

\section*{Acknowledgements}
S.-C. Mao is supported by the China Postdoctoral Science
Foundation (Grant No.~2026M793367). Y. Zhang has received funding from
the European Research Council under the European Union's Horizon 2020
research and innovation programme (grant agreement GEOSUB, No.~945655).

\section*{Declaration of generative AI use}
This work was carried out under the authors' direction, with assistance from OpenAI's ChatGPT in exploring possible approaches, developing and refining mathematical arguments, and preparing and revising the manuscript. We intend to make a more fully developed version available as our understanding of the underlying mathematics deepens.

\small
\clearpage
\addctmk{References}

\bigskip
\noindent\begin{minipage}{\linewidth}
\textsc{Sheng-Chen Mao}\\
School of Mathematics and Statistics, Lanzhou University,\\
No. 222 Tianshui South Road, Lanzhou 730000, P.R. China\\
\href{mailto:maoshengchen@lzu.edu.cn}{\nolinkurl{maoshengchen@lzu.edu.cn}}

\medskip
\textsc{Ye Zhang}\\
SISSA,\\
Via Bonomea 265, 34136 Trieste, Italy \\
\href{mailto:yezhang@sissa.it}{\nolinkurl{yezhang@sissa.it}}
\end{minipage}
\end{document}